\documentclass[12pt,letterpaper]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,booktabs,graphicx,tikz}
\usepackage[T1]{fontenc}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage{microtype}
\usepackage[colorlinks=true,allcolors=blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Zhenyu Sun},
  pdftitle={Logical exclusivity and state extension in partial Boolean algebras}}
\definecolor{deep}{HTML}{172F51}
\definecolor{jade}{HTML}{00695F}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\PA}{\mathsf{pBA}}
\newcommand{\EP}{\mathsf{epBA}}
\newcommand{\two}{\mathbf 2}
\newcommand{\co}{\mathrel{\odot}}
\newcommand{\B}{\mathcal B}
\newcommand{\CC}{\mathbb C}
\newcommand{\im}{\operatorname{im}}
\newcommand{\bn}[1]{\overline{#1}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathsf T}
\DeclareMathOperator{\St}{St}
\DeclareMathOperator{\cone}{cone}
\newcommand{\Dens}{\mathcal S_8}
\DeclareMathOperator{\tr}{tr}

\title{Logical exclusivity and state extension\\in partial Boolean algebras}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Two events may refine opposite outcomes of a test without themselves
admitting a joint test. We ask which states survive when one freely
adjoins all the joint tests required by such pairs. On a twelve-event partial Boolean algebra every state
obeys probabilistic exclusivity although logical exclusivity fails.
On twenty events a faithful state obeys the same inequalities yet has
no extension. These are the minimum sizes of counterexamples to the
two conjectures of Abramsky and Barbosa. We characterize logical
exclusivity by local states and state extension by finite additive
identities. Even when the extendible states form a rational
line segment, no finite list of such identities need suffice.

Successive restrictions of state spaces to the original events
can realize any finite decreasing sequence of rational polytopes
in a cube. A single algebra of
$6\,464$ events exhibits strict loss at every step, although it admits
an injective morphism to rational projections on $\R^8$ and every original state
satisfies probabilistic exclusivity. We compute the images by bounding
one probability against an orbit of planes. Each strict loss has a
rational witness assigning at least $1/16$ to every nonzero original
event. The limiting image has a finite semidefinite representation,
yet one rational inequality valid on it fails at every finite stage.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:start}

Suppose that in one experiment we refine the positive outcome of a
binary test $t$, and in another we refine its negative outcome. Let
$a$ be one of the pieces in the first refinement and $b$ one of the
pieces in the second. Any probability assignment $\nu$ common to the
two experiments satisfies
\begin{equation}\label{eq:first}
       \nu(a)+\nu(b)\le \nu(t)+\nu(\bar t)=1 .
\end{equation}
The calculation involves two separate additions. Neither experiment need contain a single outcome representing
the disjunction of $a$ and $b$.

If we could perform the joint test, we could use its outcomes in
further experiments. For example, suppose a third test $z$ is already
compatible with $a$ and with $b$. Once $a$ and $b$ are jointly
testable and disjoint, additivity within the positive outcome of $z$
requires
\begin{equation}\label{eq:opening-slice}
   \nu(a\wedge z)+\nu(b\wedge z)\le \nu(z).
\end{equation}
To obtain this inequality by repeating \eqref{eq:first} inside $z$
we would need to test $t$ together with $z$. The data need not
provide that test. In Section~\ref{sec:squares} the pair is denoted by $a,\bar c$
and its witness by $b$. Both terms on the left are $7/20$,
while the right side is $10/20$. Every
original exclusivity inequality holds in this example.

The distinction between \eqref{eq:first} and \eqref{eq:opening-slice}
accounts for a loss of states when we add joint tests. It also
suggests why the process can continue. An outcome created in one
round can play the role of $t$ in the next. We shall compute how
much this process can change the probabilities of the original events,
even when those events remain distinct throughout.

\subsection{Two converses concerning exclusivity}

We use partial Boolean algebras in the sense of Kochen and Specker
\cite{ks}, with the conventions of Abramsky and Barbosa \cite{ab}.
A partial Boolean algebra (pBA) has bounds $0,1$, a complement
$a\mapsto\bar a$ and a reflexive symmetric relation of compatibility
$a\co b$. The meet and join of $a,b$ are defined precisely when
$a\co b$. Every pairwise compatible family is contained in a Boolean
subalgebra. A maximal Boolean subalgebra is called a \emph{block}.
We allow the one-element algebra. A morphism preserves the bounds,
complements, compatibility and all defined Boolean operations.
Write $\PA$ for this category.

For compatible events write $a\le b$ if $a\wedge b=a$, and call
them disjoint if $a\wedge b=0$. The relation $\le$ need not be
transitive. We define
\emph{exclusivity} by
\[
 a\perp b\quad\Longleftrightarrow\quad
 \text{there is a witness }t\text{ with }a\le t
                  \text{ and } b\le\bar t .
\]
The logical exclusivity principle (LEP) requires $a\perp b$ to imply
$a\co b$. In that case $a,b,t$ lie in one Boolean algebra and $a,b$
are disjoint. Equivalently, LEP says that $\le$ is transitive.
Indeed, if $a\le b\le c$ then $b$ witnesses $a\perp\bar c$, so LEP
puts all three events in one block. In the other direction transitivity
applied to $a\le t\le\bar b$ gives $a\le\bar b$.

A state is a map $\nu:A\to[0,1]$ which is a finitely additive
probability on each block. A state is \emph{faithful} if it is positive on every
nonzero event and \emph{rational} if all its values are rational. A character is a morphism to the two-element algebra
$\two$, or equivalently a state taking only the values zero and one.
Write $\St(A)$ for the state space with the topology of pointwise
convergence. It is a closed convex subset of the compact cube
$[0,1]^A$, possibly empty. A state satisfies the probabilistic
exclusivity principle (PEP) if
\[
             \sum_{a\in S}\nu(a)\le1
\]
for every finite set $S$ of pairwise exclusive events. This also bounds
the supremum of the finite subsums for an infinite family. Write
$\St_{\mathrm{PEP}}(A)$ for these states. We say that $A$ satisfies
PEP if every state of $A$ does.

Abramsky and Barbosa's free construction \cite[Theorem~1]{ab}
provides a morphism
\[
             \eta_A:A\longrightarrow \T A=A[\perp].
\]
It makes the images of all exclusive pairs in $A$ compatible. We call a morphism with this property \emph{admissible}.
Every admissible morphism $A\to D$ factors uniquely through $\eta_A$.
The target $D$ may be any pBA. It need not satisfy LEP, even for
pairs of events produced by the construction.

LEP implies PEP, and the restriction of any state on $\T A$ satisfies
PEP on $A$ \cite[Proposition~24 and Theorem~25]{ab}. In the second
assertion the images of a finite exclusive family are jointly
compatible and pairwise disjoint. A repeated image has to be zero.
Abramsky and Barbosa proposed the following converses
\cite[\S7]{ab}.
\begin{description}
\item[Conjecture 30.] If every state of $A$ satisfies PEP, then $A$
satisfies LEP.
\item[Conjecture 31.] If a state $\nu$ of $A$ satisfies PEP, then
$\nu=\widehat\nu\circ\eta_A$ for some state $\widehat\nu$ of $\T A$.
\end{description}
The least counterexamples have respectively twelve and twenty
elements, including $0$ and $1$ (Theorems~\ref{thm:twelve},
\ref{thm:twenty} and~\ref{thm:min}). The twelve-element pasting
occurs already in \cite{liu1,liu2}. It explains what is lost in
the first converse. With only $a,b$ present, a local character can
assign one to both. Including their witness $t$ rules out this
character by \eqref{eq:first}. Theorem~\ref{th:loc} recovers LEP by
allowing all local characters on the pair.

\subsection{One finite algebra and infinitely many losses}

Let $\mathcal F_j=\T^j A$, with $\mathcal F_0=A$. To compare states
on different algebras we always keep the same coordinates. Put
\[
 K^j(A)=\im\bigl(\St(\mathcal F_j)\longrightarrow\St(A)\bigr),
 \qquad K^\infty(A)=\bigcap_{j\ge0}K^j(A),
\]
using restriction along the composite from $A$. Thus
\[
 \St(A)=K^0(A)\supseteq\St_{\mathrm{PEP}}(A)
             \supseteq K^1(A)\supseteq K^2(A)\supseteq\cdots .
\]
Each image is compact and convex. The universal map from $A$ to
an algebra satisfying LEP is its reflection $A\to X(A)$
\cite[Theorem~26]{ab}. In Section~\ref{sec:iteration} we identify the
reflection with the colimit of this sequence of algebras and its state
image with $K^\infty(A)$.

If $\eta_A$ identifies two events, their probabilities must coincide
in every extending state. How much can be lost if even the reflection
keeps all original events distinct? Write
\[
 \Dens=\{\rho\in\operatorname{Sym}_8(\R):\rho\succeq0,\ \tr\rho=1\}.
\]

\begin{theorem}\label{th:main}
There is a pBA $A^+$ with $6\,464$ events and forty blocks, each
with at most eight atoms, with the following properties.
\begin{enumerate}
\item There is an injective morphism from $A^+$ to the orthogonal
projections on $\R^8$ with rational entries. The canonical maps from
$A^+$ to every $\mathcal F_j$ and to $X(A^+)$ are injective.
\item Every original state satisfies PEP, yet
\[
 \St(A^+)=\St_{\mathrm{PEP}}(A^+)
           \supsetneq K^1(A^+)\supsetneq K^2(A^+)\supsetneq\cdots .
\]
For every $j\ge0$ a rational state in $K^j(A^+)\setminus K^{j+1}(A^+)$
assigns at least $1/16$ to every nonzero original event.
\item At each positive finite stage and at the reflection the image
has a finite semidefinite representation and admits an affine
projection onto $\Dens$ with a common affine right inverse. None of
these images is polyhedral.
\item A single rational linear inequality on the original probabilities
is valid on $K^\infty(A^+)$ and fails on every finite $K^j(A^+)$.
The violations can all be realized with the same positive definite
matrix in $\Dens$.
\end{enumerate}
\end{theorem}

Here injectivity concerns the \emph{original} events. It allows
new compatibilities, and the theorem leaves open whether a later step
can identify two newly constructed events.

\subsection{How the bounds arise}

For a finite input the initial state space is cut out by finitely
many linear equations and inequalities. On a tree of blocks every
state extends uniquely to the reflection, which can itself be
recovered from the state space (Theorem~\ref{tree:main}). In the
presence of cycles, the inequality \eqref{eq:opening-slice} can first
appear at any prescribed step. By arranging several such inequalities
one can realize every finite decreasing sequence of rational polytopes
in a cube as the successive images, in coordinates determining the
entire state (Theorem~\ref{th:flag}).

A different mechanism is needed to produce infinitely many strict
inclusions from a finite input. We begin with the symmetric Pauli
matrices on three real qubits. Their expectations determine a
trace-one symmetric matrix $\rho$. At first only finitely many
directions test its positivity. A change of the Pauli events inside
a single free extension supplies a dense set of directions and forces
$\rho\succeq0$ (Theorem~\ref{thm:pauli-density}).

To see how a second step can still matter, consider an extra event
$e$ of probability $p$. Suppose two compatible, disjoint ray
events have a plane event as their join. If $e$ is disjoint from both
rays, it is disjoint from the plane. A second decomposition of the
same event gives two more rays, each exclusive to $e$. At the next
step both become jointly testable with $e$ and can be combined with
other rays. The resulting planes $U_i$ form an orbit. Once a plane
has been reached it imposes the bound
\begin{equation}\label{eq:opening-plane}
                 p+\tr(\rho P_{U_i})\le1 ,
\end{equation}
where $P_{U_i}$ denotes orthogonal projection. The essential converse
is to construct a model at each stage that realizes \emph{all} the
probabilities allowed so far. This is the role of Lemma~\ref{lem:model}.
Theorem~\ref{th:exactimage} first gives the answer for an input
presented by comparisons. Theorem~\ref{th:injective-exact} transports
it to $A^+$ and describes all the remaining coordinates.

Two kinds of limiting argument enter this calculation. A six-event
inequality valid already at the first step has no exact finite
additive certificate (Corollary~\ref{cor:inj-six}). Taking
a limit of the planes in \eqref{eq:opening-plane} gives an inequality
whose validity itself requires passage to the intersection
(Proposition~\ref{prop:limitplane}). These statements are consistent
with the finite test for the failure of a \emph{given} state to extend
in Theorem~\ref{th:extension}. In Proposition~\ref{prop:interval}
we restrict the matrix to a line. A single step then cuts one
rational interval down to another, yet no finite list of additive
identities suffices to make this cut.

The choice of morphisms has a further consequence for tensor products.
Appendix~\ref{sec:composition} treats Question~32 of \cite{ab} and
characterizes the maps of projection algebras that admit amplification
by a qubit.

\section{What local probabilities determine}\label{sec:loc}

Suppose $a\le t$ and $b\le\bar t$. The bound on $\nu(a)+\nu(b)$
uses the probability of a third event, $t$, which need not be
available to an observer given only $a$ and $b$. What happens if
we ask for the bound to hold before assigning any probability to $t$?

Write $\langle S\rangle$ for the sub-pBA generated by $S$ in $A$,
with compatibility inherited from $A$. In the next theorem we test
exclusivity in $A$ but allow \emph{all} states on $\langle S\rangle$.
With this change in the domain of the state, the probabilistic
condition becomes equivalent to LEP.

\begin{theorem}\label{th:loc}
The following conditions on a pBA $A$ are equivalent.
\begin{enumerate}
\item $A$ has LEP.
\item For every finite pairwise exclusive set $S$ in $A$, each state
$\mu$ of $\langle S\rangle$ satisfies $\sum_{s\in S}\mu(s)\le1$.
\item Whenever $a\perp_A b$, no character of $\langle a,b\rangle$
assigns one to both events.
\item Whenever $a\le t$ and $b\le\bar t$, every state on
$\langle a,b\rangle$ extends to $\langle a,b,t\rangle$.
\item $A$ contains no induced pasting of two three-atom Boolean
algebras along a common binary test in which the two blocks refine
opposite outcomes.
\end{enumerate}
\end{theorem}
\begin{proof}
Under LEP the events in (2) are jointly compatible and disjoint in
pairs. Finite additivity gives (2), which implies (3) since only zero
is exclusive with itself. Also $a,b,t$ in (4) then lie in one block.
An extension exists by distributing the mass of each atom of the
smaller Boolean algebra among the atoms refining it.

For the converse, consider an incompatible pair $a,b$ exclusive via
$t$. The two binary tests have only the bounds in common, and no
nonconstant event of one is compatible with a nonconstant event of the
other. Thus on $\langle a,b\rangle$ we can set $a=b=1$ in a character.
No value of $t$ permits its extension. Both (3) and (4) fail.

The failure also determines the entire subalgebra generated by the
three events. In the two comparisons the smaller events are nonzero
and the inequalities strict, since otherwise $a\co b$. Consequently
$\langle a,t\rangle$ and $\langle b,t\rangle$ each have three atoms.
Any element of either algebra outside $\langle t\rangle$ generates
that algebra together with $t$. If two such elements from opposite
algebras were compatible, they and $t$ would generate one Boolean
algebra containing $a$ and $b$. This also rules out equality of two
such elements. The two algebras therefore meet exactly in
$\langle t\rangle$, and their union is the induced pasting of (5).
Conversely the two refinements in such a pasting supply an
incompatible exclusive pair.
\end{proof}

For this pair the local values $(p,q)=(\mu(a),\mu(b))$ range over
the unit square. The possible values of $\mu(t)$ form the interval
$[p,1-q]$, empty when $p+q>1$. Thus adding just the witness cuts
the square down to a triangle whose distance from $(1,1)$ in the
maximum norm is $1/2$. In a nontrivial pBA the maximum of $p+q$ over local states
of an exclusive pair is either at most one or exactly two.

\subsection{The least counterexample to Conjecture 30}

In a pasting we identify the bounds and the specified common
subalgebras. Two events are compatible when they occur in a common
block. In each construction one must also check that every pairwise
compatible family occurs in a block.

\begin{theorem}\label{thm:twelve}
The smallest pBA with PEP and without LEP has twelve events.
It is unique up to isomorphism.
\end{theorem}
\begin{proof}
The induced pasting in Theorem~\ref{th:loc} has $8+8-4=12$ events.
It remains to check PEP there. Take $\Omega=\{1,2,3,4\}$ and use the
two partitions below, writing $34$ for $\{3,4\}$ and similarly for
the other sets.
\begin{center}
\begin{tikzpicture}[x=1.65cm,y=.59cm, every node/.style={font=\small}]
\node[anchor=east,deep] at (-.12,1.6) {First block};
\node[anchor=east,deep] at (-.12,.4) {Second block};
\fill[jade!18] (0,1.1) rectangle(1,2.1);
\fill[jade!18] (2,-.1) rectangle(3,.9);
\draw[deep] (0,1.1) rectangle(4,2.1) (0,-.1) rectangle(4,.9);
\draw[deep] (1,1.1)--(1,2.1) (2,1.1)--(2,2.1) (2,-.1)--(2,.9) (3,-.1)--(3,.9);
\draw[deep!50,densely dashed] (2,.9)--(2,1.1);
\foreach \a/\b/\c in {.5/1.6/1,1.5/1.6/2,3/1.6/34,1/.4/12,2.5/.4/3,3.5/.4/4}
 \node at (\a,\b) {$\c$};
\node[jade] at (1,2.65) {$t$};
\node[jade] at (3,2.65) {$\bar t$};
\end{tikzpicture}
\end{center}
The two Boolean algebras of unions of cells share the test
$t=12$, $\bar t=34$. A compatible family using a private event of
either block lies in that block. The shaded events are exclusive via
$t$ and incompatible. This failure of transitivity occurs in the
examples $B_2$ of \cite[Fig.~4]{liu1} and $A_2$ of
\cite[Fig.~1]{liu2}.

For a state $\nu$ let $p_i=\nu(\{i\})$. Agreement on the shared
test gives
\[
 p_1+p_2=\nu(t)=1-\nu(\bar t)=1-p_3-p_4.
\]
Hence the four singleton weights define a probability distribution
on $\Omega$ inducing $\nu$ on both blocks. Exclusive events are
disjoint subsets of $\Omega$, so the distribution proves PEP.
\end{proof}

\subsection{Agreement on every labelled event}

The preceding example omits four subsets of $\Omega$. One might hope
to detect the missing joint tests by keeping the value of every state
on every labelled event. Even a complete table of this kind can agree
with that of a Boolean algebra.

\begin{theorem}\label{th:same}
On the subsets of a six-point set $\Omega$ there is a pBA $A$
with the usual complement and exactly the same states, as functions
on $2^\Omega$, as the full Boolean algebra. It fails LEP. The identity on subsets $A\to 2^\Omega$ realizes
the free step. Both the unit and restriction on states are
bijections.
\end{theorem}
\begin{proof}
Encode a subset by a six-bit mask. Thus $63$ denotes $\Omega$ and
$1$ denotes a singleton. Represent each nonconstant complementary
pair by its member missing bit $32$, a number from $1$ to $31$.
For every entry $(i,j)$ in the array take the block with atoms
$i,j,\bn{i+j}$. Here $i,j$ have disjoint bits, so $i+j$ denotes
their union.
\[
\begin{array}{rrrrr}
(1,4)&(5,16)&(1,2)&(3,16)&(2,21)\\
(8,19)&(8,23)&(5,8)&(15,16)&(2,25)\\
(1,14)&(4,25)&(6,8)&(6,16)&(4,18)\\
(9,16)&(2,20)&(11,20)&(8,18)&(2,24)\\
(4,24)&(12,16)&(1,10)&(10,17)&(6,24)\\
(7,24)&&&&
\end{array}
\]
To check the block axiom, start with the five isolated vertices
$1,2,4,8,16$. Read the table row by row and insert the triangle
$\{i,j,i+j\}$ at each entry. The successive new vertices are
\[
\begin{gathered}
5,21,3,19,23,27,31,13,15,25,14,29,6,22,18,9,20,11,\\
26,24,28,12,10,17,30,7 .
\end{gathered}
\]
At each insertion the other two vertices are present, nonadjacent,
and have disjoint neighbor sets in the preceding graph, as one
checks by listing the two companions of each in its earlier triangles.
Thus the new edge between old vertices creates no triangle among them,
and the new vertex has just its two listed neighbors. Induction places
every clique in a listed triangle at the end.

At the same insertion the equation $\nu(i)+\nu(j)=\nu(i+j)$ solves
for the one new value, even when this value occurs on the left.
Induction gives the subset sums of the first five singleton weights.
The sixth is $1-\nu(31)$. Complements now give every remaining
subset sum. Conversely every distribution on the six points is a state.
The masks $1,16$ are incompatible, yet exclusive via $5$.

Consider a morphism making exclusive pairs compatible, and retain
the masks for the images. The pairs $(1,2),(1,4)$ are compatible
already. For the next eight pairs the second row gives a witness
in $A$.
\[
\begin{array}{c|cccccccc}
 \text{pair}&(1,8)&(1,16)&(2,8)&(2,16)&(4,8)&(4,16)&(8,16)&(2,5)\\
 \text{witness}&5&5&23&3&5&5&44&42
\end{array}
\]
Since $4=5\wedge\bar 1$, joint compatibility of $2,5,1$ gives
compatibility of $2$ with $4$. Hence all five initial masks lie in
one Boolean block. Each triangle expresses its new vertex by Boolean
operations on its old vertices, so all images lie in the finite
Boolean subalgebra generated by the five. Every character of this
subalgebra restricts to a binary state of $A$, hence to evaluation
at a single point of $\Omega$. Such characters preserve all set
operations on the labels and separate the images. The morphism
therefore preserves all set operations, also trivially when its
target is trivial. This is the required unique factorization
through the identity on subsets.
\end{proof}

\section{The first obstruction to extending a state}

In the preceding examples every state survives the addition of the
missing tests. For a different outcome arrange nine binary tests in
a square. Regard the three entries in each row as the atoms of a
block. Do the same in each column, replacing $t$ by $\bar t$ in
the first column alone. The array on the right specifies the
weights of the entries on the left, multiplied by eight.
\[
 \begin{pmatrix}
  t & u_1 & u_2\\
  v_1&w_{11}&w_{12}\\
  v_2&w_{21}&w_{22}
 \end{pmatrix}
 \qquad\qquad
 8\nu=\begin{pmatrix}4&2&2\\2&3&3\\2&3&3\end{pmatrix}.
\]
Identify the complementary pair at each cell between its row and
column. The pairs are edges of $K_{3,3}$, with compatibility given
by incidence. Pairwise incident edges form a star, proving the block
axiom. We obtain a pBA $A_{20}$ with $2+2\cdot9=20$ events. The
weights sum to one in each block after rescaling, since
$\nu(t)=\nu(\bar t)=1/2$. All block atoms have positive weight.

\begin{theorem}\label{thm:twenty}
The displayed faithful state of $A_{20}$ satisfies PEP.
The algebra $\T A_{20}$ is trivial, so the state has no extension.
\end{theorem}
\begin{proof}
The reversed cell has two effects. First it creates precisely four
exclusive pairs outside the blocks. Indeed a witness for such a pair
must have a nonzero proper subevent on one side in one block and
on the opposite side in the other. With three atoms per block
the witness must be an atom in one and a coatom in the other.
Only the pair $t,\bar t$ changes roles. The new edges of the
exclusivity graph are $u_j\perp v_i$ for $1\le i,j\le2$.

Discard zero throughout the clique calculation. Within blocks the
edges are exactly the disjoint pairs. Hence the common neighbors
of $u_j$ and $v_i$ are $u_{3-j},v_{3-i},w_{ij}$, of which only
the first two are adjacent to each other. The maximal cliques
using a new edge therefore have masses
\[
 \nu(u_1)+\nu(u_2)+\nu(v_1)+\nu(v_2)=1,\qquad
 \nu(u_j)+\nu(v_i)+\nu(w_{ij})=7/8.
\]
A clique using no new edge lies in a block. A clique using a new
edge is contained in one of the maximal cliques just considered,
so its mass too is at most one. This proves PEP.

Second, making just these four pairs compatible forces all the
entries into a single Boolean algebra. To see this, use the same
symbols for their images under any morphism with the required
compatibilities. Write $i'=3-i$, $j'=3-j$. We have
\[
 w_{ij}=\overline{v_i\vee w_{ij'}}
       =\overline{u_j\vee w_{i'j}} .
\]
The first expression gives compatibility with $u_{j'}$ and the
second with $v_{i'}$, since in each case the indicated event is
compatible with both operands. Now $w_{ij}$ is compatible with
both operands of $w_{i'j'}=\overline{v_{i'}\vee w_{i'j}}$.
Finally $t=\overline{u_1\vee u_2}$, proving the claim.

If the generated Boolean algebra were nontrivial it would have a
character. Counting ones in the rows gives three. Counting in the
columns also gives three, although the single reversal changes the
count by one. Applying this contradiction to the unit gives $0=1$
in $\T A_{20}$, which excludes a normalized state.
\end{proof}

Reversing \emph{every} cell in the columns answers another question
in \cite[\S7]{ab}. The rows require the sum of the nine displayed
event probabilities to be $3$ and the columns require it to be
$9-3=6$. There is no state. Moreover $u_1\le\bar t$ in the first
row and $\bar v_1\le t$ in the first column. The two subevents
share no block, so this algebra also fails LEP.

\subsection{Minimality of the twenty-event example}

Call a state \emph{classical} if it is a finite convex combination
of characters. Every character factors through $\eta_A$ since all
pairs in $\two$ are compatible. Taking convex combinations then
extends every classical state.

\begin{theorem}\label{thm:min}
Every PEP state on a pBA with fewer than twenty events is classical.
Thus twenty is the minimum size of a counterexample to Conjecture~31.
\end{theorem}
\begin{proof}
We first reduce the possible incidence patterns to a single cycle.
The trivial algebra has no states. Otherwise the nonconstant events
form at most eight complementary pairs. A block of size sixteen leaves
room for at most one further pair. A second maximal block of size at
least eight would contribute at least four new elements, since its
intersection with the first is a proper Boolean subalgebra. Thus any
remaining pair is an isolated binary test. Sampling its outcomes
independently of the block atoms gives a distribution on characters
with the prescribed state.

Suppose all blocks have at most eight elements. Use the nonconstant
complementary pairs as vertices. A block of size eight is a triple,
and a maximal block of size four gives an isolated vertex. Two
different triples share at most one vertex, since two of their
vertices generate the block. Three triples cannot meet cyclically
in three distinct vertices. These vertices would be pairwise
compatible, and a block containing them would share two vertices
with each of the three triples.

If the incidence graph of vertices and triples is a forest, root
each nontrivial component at a triple. Sample a root atom with
the given weights and proceed outwards, sampling each subsequent
block atom conditionally on the value at its one shared vertex.
The two distributions of this bit agree, so conditioning recovers
the required marginal in the new block. A branch of probability
zero requires no choice. Taking the components and isolated tests
independently gives a joint law on consistent block characters.

Otherwise take a shortest cycle, with $k\ge4$ triples. Each has
a third vertex besides the two linking it to its neighbors.
None of these third vertices lies on the cycle, since that would
give a chord. No two coincide, since neighboring triples already
intersect and a common vertex of nonneighbors would shorten the
cycle. Thus $2k\le8$. We have a square using all eight vertices.
A further triple cannot contain two vertices of a common triple
or two from neighboring triples, by the intersection and triangle
conditions. The only pairs still available consist of the two
private vertices of opposite triples. No three vertices meet this
test in pairs.

Each edge of the square of shared tests now forbids just one of
the four binary outcomes. Indeed the two tests generate a three-atom
block. Their marginal probabilities and the forbidden cell determine
all its atom weights. It suffices to realize the four marginals by
a joint law avoiding every forbidden cell.

Orient the square cyclically. Let $x_i$ denote the event that test
$i$ takes the value forbidden on its outgoing edge. With indices
modulo four, the constraint on that edge is either $x_i\le x_{i+1}$
or $x_i\le\bar x_{i+1}$. Call the latter edge negative and write
$p_i=\nu(x_i)$.

\emph{An even number of negative edges.}
On a negative edge the unique forbidden pair is $11$, and on a
positive edge it is $10$. Flipping a bit switches the two incident
forbidden pairs between the equal and unequal types. Keep the first
bit fixed and choose the other three flips successively so the first
three forbidden pairs are of unequal type ($01$ or $10$). Parity
gives the same type on the last edge. Each edge
now requires inclusion in one direction, so initial intervals in
$[0,1)$ of the relabelled marginal lengths satisfy all four constraints.

\emph{One negative edge.}
Rotate the indices so that $x_i\le x_{i+1}$ for $1\le i\le3$
and $x_4\le\bar x_1$. Then $x_1\perp\bar x_3$ via $x_2$ and
$x_1\perp x_3$ via $\bar x_4$. PEP for $\{x_1,x_3,\bar x_3\}$
forces $p_1=0$. Take the first event empty and realize the remaining
three by nested intervals.

\emph{Three negative edges.}
Let $x_1\le x_2$ be the sole positive edge. The events $x_1,x_3,x_4$
are pairwise exclusive, with $x_2$ witnessing the first pair.
PEP allows disjoint sets $X_1,X_3,X_4$ of lengths $p_1,p_3,p_4$
in $[0,1)$. Since $p_1\le p_2\le1-p_3$, a set of length $p_2$
can be chosen between $X_1$ and $[0,1)\setminus X_3$.

In every case Lebesgue measure induces a distribution on the finitely
many allowed bit strings. Each string selects consistent block atoms,
and the resulting mixture of characters has the required marginals.
\end{proof}

\section{What changes when a joint test is added}\label{sec:squares}

The twenty-event example loses every state because its entire target
collapses. We now keep the target nontrivial and vary one edge of a
square. In the first square a single old event must vanish. In the
second all old events remain distinct, yet two new inequalities
exclude some faithful states.

Write $B(a,b)$ for the Boolean algebra on the four outcomes of two
bits and $B(a\le b)$ for the one with outcome $10$ omitted.
Paste the following blocks around their indicated squares, identifying
only the bounds and the binary subalgebras at shared vertices.
\[
\begin{aligned}
 A_{26}&\colon\quad B(a\le b),\ B(b\le c),\ B(c\le d),\ B(a,d),\\
 A_{34}&\colon\quad B(a\le b),\ B(b\le c),\ B(c,z),\ B(a,z).
\end{aligned}
\]
The subscripts give the numbers of events. A family compatible with
a private event is confined to its block. A compatible family of shared
tests lies along one edge since the square has no triangles. We write
juxtaposition for a defined meet.

\begin{lemma}\label{lem:rows}
Every state of either square satisfies PEP.
\end{lemma}
\begin{proof}
Set $p=\bar a b$, $q=\bar b c$ and, for $A_{26}$, $r=\bar c d$.
For an exclusive pair outside the blocks, a shared test must admit
proper nonzero refinements of opposite outcomes in its two incident
blocks. Each refined outcome then has just two atoms. The following
rows list the two refinements $L,R$ in each case. Each row contributes
the four edges $L\times R$ to the exclusivity graph.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Algebra & Left pair & Right pair\\
\midrule
Both & $a,p$ & $\bar c,q$\\
\midrule
$A_{26}$ & $b,q$ & $\bar d,r$\\
 & $\bar b,p$ & $ad,a\bar d$\\
 & $c,r$ & $a\bar d,\bar a\bar d$\\
\midrule
$A_{34}$ & $\bar b,p$ & $az,a\bar z$\\
 & $b,q$ & $\bar c z,\bar c\bar z$\\
 & $az,\bar a z$ & $\bar c\bar z,c\bar z$\\
 & $a\bar z,\bar a\bar z$ & $\bar c z,cz$\\
\bottomrule
\end{tabular}
\end{center}
For completeness, the rows also determine all cliques meeting these
edges. For a nonzero event $s$ let $N(s)$ be its nonzero exclusive
neighbors. In each block containing $s$ list the nonempty unions
of atoms below $\bar s$, then append the opposite pair in every
row containing $s$. Intersecting the resulting lists for $s\in L$
and $t\in R$ in each row gives
\[
 N(s)\cap N(t)=(L\setminus\{s\})\cup(R\setminus\{t\}).
\]
For example, the common neighbors of $az$ and $\bar c\bar z$ in
$A_{34}$ are $\bar a z$ and $c\bar z$. Hence any clique using
such an edge, after removal of zero, lies in the corresponding row.
Its four events have total mass one since the two pairs partition
complementary outcomes. All other cliques lie in a single block.
\end{proof}

\subsection{A vanishing event}\label{sec:chain-square}

In $A_{26}$ the first two comparisons give $a\perp\bar c$ and the
last two give $b\perp\bar d$. Making these pairs compatible places
all four tests in one Boolean block. There $a\le d$, so
$e=a\bar d$ vanishes. The possible joint outcomes are
\[
 0000,\quad 0001,\quad 0011,\quad 0111,\quad 1111 .
\]
Their powerset realizes $\T A_{26}$. Indeed restriction of the four
coordinates defines a morphism into this powerset. In any admissible
image the joint cells indexed by the five strings partition the unit,
allowing zero cells, and hence determine the unique factorization.
In particular $|\T A_{26}|=32$.

The one necessary equation $\nu(e)=0$ suffices for extension. Give
the five strings, in order, the weights
\[
 1-\nu(d),\quad \nu(d)-\nu(c),\quad \nu(c)-\nu(b),\quad
 \nu(b)-\nu(a),\quad \nu(a).
\]
They recover all three chain blocks. They also recover $B(a,d)$,
since its two marginals and the zero cell determine that block.
To obtain a faithful state violating the equation, choose strictly
increasing marginal probabilities in $(0,1)$ and take the independent
distribution on $B(a,d)$.

\subsection{An inequality on each outcome of a third test}

In $A_{34}$ the new comparison $a\le c$ has a different effect.
Both endpoints are tested with $z$. Within each outcome of $z$
the events $a$ and $\bar c$ must now share a fixed amount of mass.

\begin{theorem}\label{thm:injective}
The unit $\eta_{A_{34}}$ is injective. Put $z_1=z$ and $z_0=\bar z$.
A state $\nu$ extends exactly when
\begin{equation}\label{eq:slices}
 \nu(a z_i)+\nu(\bar c z_i)\le\nu(z_i)\qquad(i=0,1).
\end{equation}
When it exists, the extension is unique.
\end{theorem}
\begin{proof}
The eight assignments satisfying $a\le b\le c$ with $z$ free
separate all events of $A_{34}$. In fact, order the triples as
$111,011,001,000$. The two chain partitions are $1|2|34$ and
$12|3|4$, with common coarsening given by $b$. A function of
$(a,z)$ independent of $z$ depends only on $a$, and similarly for
$c$. A function of both $(a,z)$ and $(c,z)$ depends only on $z$,
since $(a,c)$ takes the values $00,01,11$ for either value of $z$.
Thus the four concrete blocks overlap exactly as in the pasting.
The resulting injection into a powerset factors through the unit.

We compute the free object to determine the full effect of the
inequalities. Write $s_i=az_i$, $t_i=\bar c z_i$ and keep $p,q$
from Lemma~\ref{lem:rows}. In any admissible image, $a\perp\bar c$
via $b$ forces $a\le c$. The three events $a,c,z$ therefore lie
in a block, where we can form $R=c\bar a$ and $Rz_i$.
Also $s_i\perp\bar b$ via $a$ and $t_i\perp b$ via $\bar c$ in
the original square. Thus $b$ is compatible with each $s_i,t_i$.
Together with $a,c$ these events and $b$ lie in a common block.
The two joint tests give the refinements
\[
\begin{array}{c|ccccc}
 &\multicolumn{5}{c}{\text{common partition}}\\
 &s_0&s_1&t_0&t_1&R\\ \hline
 \text{using } b&s_0&s_1&t_0&t_1&p,\ q\\
 \text{using } z&s_0&s_1&t_0&t_1&Rz_0,\ Rz_1 .
\end{array}
\]
Here $R=p\vee q$ in the chain block. No compatibility of $b$ with
$z$ was used.

Paste the two abstract six-atom algebras along the five-atom algebra
with atoms $s_0,s_1,t_0,t_1,R$. Their union is a pBA since a private event confines
a compatible family to one side. The first block receives the chain
blocks and the second receives the two blocks involving $z$.
All pairs in Lemma~\ref{lem:rows} for $A_{34}$ are compatible
in this union. Conversely the two forced partitions, even with
zero entries, define unique Boolean maps agreeing on the common
algebra. This proves the universal property and gives
$|\T A_{34}|=64+64-32=96$.

The first row of weights is prescribed. In the second row the two
remaining weights must be $\nu(z_i)-\nu(s_i)-\nu(t_i)$. They sum
to $\nu(c)-\nu(a)=\nu(p)+\nu(q)$, so agreement on $R$ is automatic.
Their nonnegativity is precisely \eqref{eq:slices}.
\end{proof}

For a faithful example take the atom weights in the table, divided by
twenty. A dash marks an omitted cell.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Block & $00$ & $01$ & $10$ & $11$\\
\midrule
$B(a\le b)$ & 10&2&--&8\\
$B(b\le c)$ & 8&2&--&10\\
$B(a,z)$ & 9&3&1&7\\
$B(c,z)$ & 1&7&9&3\\
\bottomrule
\end{tabular}
\end{center}
The marginals for $a,b,c,z$ are $(8,10,12,10)/20$. All allowed cells
are positive, and Lemma~\ref{lem:rows} gives PEP. On the outcome $z=1$
the two summands in \eqref{eq:slices} require $14/20$ of the mass
where only $10/20$ is available. This loss occurs even though the unit
separates the original events.

\subsection{Two extensions of the same classical state}

The discussion after Conjecture~31 in \cite[\S7]{ab} also raises
the question of uniqueness. A new joint test can distinguish
distributions with identical old marginals.

\begin{proposition}\label{prop:many}
A faithful classical state can have distinct extensions to $\T A$.
\end{proposition}
\begin{proof}
Start with the three atoms $u,v,\bar x$, so $x=u\vee v$. Paste
five further blocks at the indicated binary tests,
\[
 B(u\le c),\qquad B(y\le\bar c),\qquad B(v,y),\qquad
 B(x,z),\qquad B(y,z).
\]
The second block here forbids $11$ for $(y,c)$. The only triangle
of shared tests is $u,v,x$, already contained in the initial block.
This gives a pBA of $48$ events. In the extension $u$ becomes
compatible with $y$ by exclusivity via $c$. Since $v\co y$ already,
$u\vee v=x$ is compatible with $y$. Thus $x,y,z$ lie in a common
block, making $xyz$ an event.

Set $u=c=0$, $v=x$ and put the uniform law on the four even-parity
strings $(x,y,z)$. Do the same for odd parity. Both laws are
supported on characters and so extend by factoring the characters
through $\eta_A$. Every original block sees at most two free bits,
whose joint law is independent of the parity. The extensions assign
$0$ and $1/4$ to $xyz$.

Finally mix each law with the same proportion $\lambda\in(0,1)$
of the uniform law on all characters, again extended via the unit.
Their assignments are exactly the strings satisfying
$u+v\le1$, $x=u+v$, $u\le c$, $y\le1-c$, with $z$ free.
There are four choices of $(u,v,y)$ for $c=0$ and three for $c=1$.
They realize every allowed block atom. The common restriction is
therefore faithful, and the two values on $xyz$ still differ by
$(1-\lambda)/4$.
\end{proof}

\section{Which inequalities characterize extension?}\label{sec:cones}

The two squares suggest a common calculation. In the first,
the negative of an old event has nonnegative value after extension,
because the event vanishes. In the second, the difference between
the right and left sides of \eqref{eq:slices} is the probability
of the new event $Rz_i$. In both cases a signed sum of old
probabilities becomes a sum with nonnegative coefficients in the
target. We show that these tests suffice for any morphism.

Form the real vector space $V_A$ generated by symbols $[a]$, $a\in A$,
subject to
\[
 [0]=0,\qquad [a\vee b]=[a]+[b]\quad(a\co b,\ a\wedge b=0).
\]
All sums are finite. Set $C_A=\cone\{[a]:a\in A\}$ and $u_A=[1]$.
The preorder $x\le y$ means $y-x\in C_A$. Since $0\le[a]\le u_A$,
every vector lies between two scalar multiples of $u_A$, the
\emph{order unit}. A state is equivalently a positive linear
functional taking $u_A$ to one. We use the same symbol for these
two forms of a state. For a morphism $f:A\to B$ put
\[
 F=V(f)\colon V_A\longrightarrow V_B,\quad [a]\longmapsto[f(a)],
 \qquad D_f=F^{-1}(C_B),\qquad W=F(V_A).
\]
An extension of $\nu$ along $f$ is a state $\psi$ on $B$ with
$f^*\psi=\psi\circ f=\nu$.

\begin{theorem}\label{th:extension}
For a state $\nu$ on $A$ the following are equivalent.
\begin{enumerate}
\item $\nu$ extends along $f$.
\item $\nu(x)\ge0$ for every $x\in D_f$.
\item Every identity in $V_B$ of the form
\[
 \sum_i n_i[f(a_i)]=\sum_j m_j[b_j],\qquad
 n_i\in\Z,\quad m_j\in\Z_{\ge0},
\]
implies $\sum_i n_i\nu(a_i)\ge0$.
\end{enumerate}
When an extension exists, the set of its possible values on any
$y\in V_B$ is exactly
\begin{equation}\label{eq:state-envelopes}
 \left[\sup_{Fx\le y}\nu(x),\ \inf_{y\le Fx}\nu(x)\right].
\end{equation}
\end{theorem}
\begin{proof}
An extension is positive on $C_B$, so (1) implies (2) and (2)
implies (3). Suppose (2) fails. Express the offending $x$ in old
generators, $Fx$ as a nonnegative sum of new generators, and the
equality of the two expressions as a linear combination of finitely
many defining relations of $V_B$. Matching coefficients in the free
vector space gives a finite homogeneous system with integral entries.
Discard any terms of zero weight on the right. Rational solutions
are dense in the real solution space by row reduction. The remaining
weights stay positive and the old evaluation stays negative for a
sufficiently close rational solution. Clearing denominators violates
(3).

Now assume (2). Since both signs of any kernel vector belong to
$D_f$, the rule $\varphi(Fx)=\nu(x)$ defines a linear functional on
$W$, positive for the preorder inherited from $V_B$. It takes
$u_B$ to one. For this step and the rest of the proof we use the
order-unit extension argument of \cite[Thm.~2.14]{pt}, spelling it
out to allow a cone containing lines.

Write the two endpoints in \eqref{eq:state-envelopes} as $L,U$.
The order unit lies in $W$, so there are bounds on $y$ from both
sides. Positivity on $W$ gives $L\le U$ and finiteness of both.
For $y\notin W$, the prescription
$\varphi(w+\lambda y)=\varphi(w)+\lambda t$ is positive on $W+\R y$
exactly when $L\le t\le U$. Indeed $w+\lambda y\ge0$ gives
$-w/\lambda\le y$ for $\lambda>0$ and the reverse inequality for
$\lambda<0$. If $y\in W$ both endpoints already equal $\varphi(y)$.
Every such choice extends to all of $V_B$ by the same argument
and Zorn's lemma, taking unions along chains.
\end{proof}

\subsection{The cone generated by exclusivity}

Take $f=\eta_A$, abbreviated to $\eta$. Let $P_A$ be generated as a
cone by $C_A$ together with
\[
 u_A-\sum_{s\in S}[s]\qquad
 (S\text{ a finite pairwise exclusive subset of }A).
\]
Each added generator maps to the class of the complement of a
disjoint join in $\T A$. Thus $P_A\subseteq D_\eta$. Take closures
in the weak topology induced by the full algebraic dual.

\begin{corollary}\label{cor:cone}
Conjecture~31 holds for a given $A$ if and only if
$D_\eta\subseteq\overline{P_A}$. For finite $A$ this is equivalent
to $D_\eta=P_A$.
\end{corollary}
\begin{proof}
A PEP state is nonnegative on $P_A$ and hence on its closure.
Conversely, a point of $D_\eta$ outside this closure can be strictly
separated from it by a functional nonnegative on $P_A$ and negative
at the point. Its value at $u_A$ is positive, since a positive
functional vanishing on the order unit vanishes everywhere.
Normalization gives a PEP state failing Theorem~\ref{th:extension}.
For finite $A$ the cone $P_A$ is finitely generated and closed.
\end{proof}

For any $f$, the same separation argument shows that
$\overline{D_f}$ consists of the inequalities valid on all extendible
states. In fact one has
\begin{equation}\label{eq:cone-slack}
 x\in\overline{D_f}\quad\Longleftrightarrow\quad
 x+\varepsilon u_A\in D_f\quad\text{for every }\varepsilon>0.
\end{equation}
For the forward direction suppose first that $B$ has a state. Apply
the interval argument to the normalized functional on $\R u_B$
and the vector $Fx$. Its least state value is
$\sup\{r:r u_B\le Fx\}$, which is nonnegative by the characterization
of $\overline{D_f}$. Thus $-\varepsilon u_B\le Fx$. If $B$ has no
state then $-u_B\in C_B$, since otherwise the normalized functional
on $\R u_B$ would be positive and would extend. In that case
$C_B=V_B$ by the order-unit bounds. The reverse implication follows
by taking $\varepsilon$ to zero.

\subsection{A finite test for one state}\label{sec:finite}

For finite $A$ the rules for free extension in
\cite[Thm.~1 and Table~1]{ab} enumerate legal terms, their proved
equalities and all proved compatible disjoint decompositions. Give
each term a probability in $[0,1]$, equate the original generators
with the corresponding old coordinates, and impose the original
state equations and PEP. Impose also the first $m$ certified
equations on terms. Projection to the old coordinates gives
decreasing rational polytopes $Q_m$ with
\[
 \bigcap_m Q_m=\im(\eta^*).
\]
Indeed each extension satisfies every finite subsystem, and any
failure has an integral certificate involving only finitely many
derivations. Equivalently, use compactness of the product of all the
probability intervals. This procedure detects failure for a rational
state after finite time. It supplies no stopping rule for success.
The index $m$ counts equations for one extension, whereas $j$ in
$K^j(A)$ counts successive extensions.

There is also a quantitative version. For finite $A$ and any $f$
with $K=\im(f^*)\ne\varnothing$ one has
\[
 \operatorname{dist}_{\infty}(\nu,K)=
 \sup_{\substack{q\in\R^A,\ \|q\|_1\le1\\ r\in\R}}
 \left\{r-\sum_{a\in A} q_a\nu(a)\ \middle|\
       \sum_{a\in A} q_a[f(a)]-r u_B\in C_B\right\}.
\]
For positive distance separate $K$, compact and convex, from the
open ball about $\nu$ of that radius. Duality of the two norms
gives the supremum of $\inf_{\mu\in K}q\cdot\mu-q\cdot\nu$ over
$\|q\|_1\le1$. At distance zero use $q=0$. The infimum for fixed
$q$ is the lower endpoint for $\sum_a q_a[f(a)]$ starting from
$\R u_B$. This yields the displayed formula even if the best lower
bound has no exact finite certificate.

\subsection{A finite list for all states}

For a finite source $A$ call a finite list of identities in
Theorem~\ref{th:extension}(3) a \emph{finite basis} if their
inequalities test extendibility of every state on $A$. By a finite
fragment of the target equations we mean finitely many of the
defining additive relations, with nonnegativity of the event weights
and normalization at the unit. We include the matching of all old
coordinates with their images and the old state equations.

\begin{proposition}\label{prop:basis}
For finite $A$ a finite basis exists precisely when $D_f$ is a closed
polyhedral cone, in which case it is rational polyhedral.
Equivalently, some finite fragment of the target equations already
projects to $\im(f^*)$.
\end{proposition}
\begin{proof}
Adjoin the left sides of the proposed basis, read in $V_A$, to
$C_A$ and let $Q$ be the cone they generate together. This is a
finitely generated subcone of $D_f$. If the list suffices, a point
of $D_f\setminus Q$ would yield by separation and normalization a
state passing the tests but failing to extend. Hence $Q=D_f$.

Conversely suppose $D_f$ is closed polyhedral. Choose a finite
generating set, including both signs of a basis of its lineality
space. For each generator select a finite expression witnessing
membership in $D_f$, as in the proof of Theorem~\ref{th:extension}.
Using all selected target events and relations at once, allow the
coefficients of these expressions to vary, keeping the weights on
the right nonnegative. The possible old vectors form a rational
polyhedral cone by linear elimination in rational coordinates on
$V_A$. It lies in $D_f$ and contains all the chosen generators.
Hence it equals $D_f$. Its rational generators admit rational
witnesses by the same elimination, giving a finite basis after
clearing denominators.

Every finite basis uses just a finite fragment. Conversely, elimination
of auxiliary probabilities from a finite fragment gives finitely many
inequalities, each a nonnegative rational combination of nonnegativity
constraints modulo the equalities. Replace the constant one by the
unit and any upper bounds by nonnegativity of complements. The
resulting identities are of the required form upon clearing
denominators.
\end{proof}

A rational polytope of extendible states alone need not give such a
basis. In Section~\ref{sec:flag} we impose $n\nu(x)\le1$ on a binary
test $x$ for every positive integer $n$ in a single LEP target.
The image is the point $\nu(x)=0$, yet every finite fragment allows
positive values. Here $-[x]\in\overline{D_f}\setminus D_f$.
For a one-step unit, Theorem~\ref{th:cycle} will exclude any finite
linear description of the state image, and
Proposition~\ref{prop:missing} will identify a boundary inequality
without an exact additive certificate. Proposition~\ref{prop:interval}
will show that even a one-step unit with a rational interval as
its image need not have a finite basis.

\subsection{When is the extension unique?}

The interval \eqref{eq:state-envelopes} measures how much freedom
remains at a single state. To test uniqueness simultaneously at all
states, use the order-unit seminorm on $V_B$,
\[
 \|y\|_u=\inf\{r\ge0:-ru_B\le y\le ru_B\}.
\]
\begin{theorem}\label{th:uniqueness}
Restriction $f^*$ is injective on states if and only if $W$ is dense
in $V_B$ for $\|\cdot\|_u$. For one extendible state $\nu$, uniqueness
holds exactly when the two endpoints in \eqref{eq:state-envelopes}
coincide on every event class.
\end{theorem}
\begin{proof}
The assertion for a single state follows since the event classes
span. States are continuous for the seminorm, proving sufficiency
of density. If there are no states on $B$, then $C_B=V_B$ as above,
and the seminorm is zero.

Otherwise the two endpoint formulas starting at $\R u_B$ give
\[
 \|y\|_u=\sup_{\psi\in\St(B)}|\psi(y)|.
\]
Consequently the closed unit ball in the continuous dual is
the convex hull of the states and their negatives. Indeed this
hull consists of $t\psi-(1-t)\chi$ for $0\le t\le1$ and states
$\psi,\chi$. It is pointwise compact, so any functional outside
can be separated from it by evaluation at some $y$, contradicting
the unit bound for that functional if it belongs to the ball.

If $W$ is not dense, pass to the quotient by the null space of the
seminorm. Hahn--Banach gives a nonzero functional in this ball
vanishing on $W$. Since $u_B\in W$, its representation above forces
$t=1/2$. The states $\psi,\chi$ are distinct and agree on $W$.
\end{proof}

For finite $A$ the image of $W$ in the normed quotient is already
closed. Thus density means that each new vector agrees with an old
one modulo seminorm zero. Applied to $\eta_A$, this test and
Corollary~\ref{cor:cone} together characterize a bijection between
states of $\T A$ and PEP states of $A$.

\section{From one free step to the reflection}\label{sec:iteration}

A new event can itself witness exclusivity, so the one-step universal
property leaves a further question. How long must one iterate $\T$
before every pair with a witness has a joint test? We answer this
and the faithfulness question in \cite[\S7]{ab} for the LEP reflector
$X:\PA\to\EP$ of \cite[Thm.~26]{ab}, where $\EP$ is the full
subcategory of algebras satisfying LEP.

A morphism carries each witness to a witness. This makes $\T$
functorial by the universal property. Moreover $\eta_A(A)$ generates
$\T A$. Indeed the sub-pBA it generates already makes the required
pairs compatible. The induced map to this sub-pBA, followed by
inclusion, must be the identity by uniqueness. Repeatedly applying
this observation shows that two morphisms out of $\T^j A$ agreeing
on $A$ agree everywhere.

\begin{proposition}\label{prop:iteration}
The reflector $X$ is not faithful. The natural map from $A$ exhibits
\[
 X(A)\cong\varinjlim_{n<\omega}\T^n A.
\]
There are finite algebras requiring arbitrarily many steps and an
infinite algebra requiring all $\omega$ steps.
\end{proposition}
\begin{proof}
Every map into an LEP algebra factors through the first step. Hence
it sends $e=a\bar d$ of $A_{26}$ to zero. The two maps from the
four-element Boolean algebra into $A_{26}$ taking a generator to
$e$ and zero are distinct. After reflection they agree by the
universal property of the source reflection.

For the colimit take $\mathcal F_0=A$ and
$\mathcal F_{n+1}=\T\mathcal F_n$ with transition maps
$\eta_{\mathcal F_n}$. Form the filtered colimit of the underlying
sets, so two representatives coincide exactly when their images
agree at some common later stage. Declare a pair compatible when
it has compatible representatives at a common stage and compute
its operations there. Passing to a later stage verifies independence
of representatives. Each finite pairwise compatible family can be
realized in this way at one stage. For an infinite family the Boolean
terms in its members are mutually compatible and obey the Boolean
laws, since each such verification involves only finitely many inputs.
These terms give the required Boolean subalgebra. Compatible systems
of maps out of the stages act on representatives and thus give the
colimit property.

A witness of exclusivity in this colimit requires only finitely many
equations and compatibilities. They hold together at a finite stage,
so the pair becomes compatible at the next one. This proves LEP.
Conversely a map from $A$ to an LEP algebra extends uniquely at every
step and hence through the colimit. This identifies it with $X(A)$.

To compute how far one step can reach, take the $m+1$ bit strings
satisfying $x_1\le\cdots\le x_m$, for $m\ge2$. Order them from all
ones to all zeros, changing bit $x_i$ at cut $i$. Write $D(E)$ for
the cuts where membership in a subset $E$ changes. A subset is
determined by its first membership bit and its cut set. The Boolean
algebra generated by the $x_i$ with indices in an interval $I$ consists
of all $E$ with $D(E)\subseteq I$, since its atoms are the runs between
the specified cuts.

For $1\le r\le m-1$ let $P_{m,r}$ be the union of the interval
algebras with $\max I-\min I\le r$. Compatibility means membership in
one such algebra. In a pairwise compatible family the union of all cut
sets has diameter at most $r$, proving the pBA axiom. We claim that
the inclusion realizes
\begin{equation}\label{eq:cut-doubling}
 \T P_{m,r}\cong P_{m,s},\qquad s=\min(2r,m-1).
\end{equation}
Indeed if $E\perp F$ via a nonconstant $W$, the two witnessing
intervals both contain every cut of $W$, as $D(\bar W)=D(W)$.
Their union has diameter at most $2r$. A constant witness forces
one event to be zero. Thus the inclusion makes all required pairs
compatible.

Conversely let a morphism $h$ make these pairs compatible. For
$i<j$ with $j-i\le s$ choose $i\le k\le j$ with both gaps at most
$r$. The comparisons $x_i\le x_k$ and $x_k\le x_j$ witness
$x_i\perp\bar x_j$. In the common block of the three images
we now have $h(x_i)\le h(x_j)$. Thus the images indexed by each
interval of diameter at most $s$ form a jointly compatible increasing
chain. They determine a unique Boolean map on its interval algebra,
sending the successive differences, including the outer cells, to
the corresponding differences of the images. Two such maps agree
on the intersection, which is generated by the shared cuts.
This proves \eqref{eq:cut-doubling}.

Starting at $r=1$ we reach the full powerset after
$\lceil\log_2(m-1)\rceil$ steps. At any smaller radius $r<m-1$
the pair $x_1,\bar x_{r+2}$ is still incompatible despite the
witness $x_{r+1}$. Finally paste the examples for all $m$ along
the bounds alone. No nonconstant events from different summands
are exclusive. Thus one step acts separately on the summands by
the universal property, and no finite stage of the pasting has LEP.
\end{proof}

On passing to states, the colimit gives
\begin{equation}\label{eq:reflected-image}
 K^\infty(A)=\bigcap_{j<\omega}K^j(A)
 =\im\bigl(\St(X(A))\longrightarrow\St(A)\bigr).
\end{equation}
One inclusion is restriction. For the other, fix a state in every
image. The conditions on a sequence of states on $\mathcal F_j$
to start at this state and be coherent under restriction are closed.
Every finite list can be met by restricting an extension at the
largest required index. Compactness of the product gives a coherent
sequence. Its values on representatives give a state on the
colimit, even when the transition maps identify events.

\begin{proposition}\label{prop:stabilize}
If $A$ and $X(A)$ are finite, some finite stage already maps
isomorphically to $X(A)$.
\end{proposition}
\begin{proof}
Represent all elements of $X(A)$ at one finite stage. At some later
stage $j$ the representatives satisfy every required compatibility,
equality and Boolean operation of $X(A)$, and agree with the images
of all elements of $A$. Only finitely many requirements are involved.
This defines a section $s$ of the colimit map
$p_j:\mathcal F_j\to X(A)$ over $A$. The other composite $sp_j$
fixes the image of $A$ and so is the identity by generation.
\end{proof}

\section{Recovering the reflection from states on a tree}\label{tree:sec}

The two-block example of Theorem~\ref{thm:twelve} has all the
probabilities of a distribution on four points. There is a useful
reason the missing tests can be supplied there without losing a
state. A choice on one side of the shared test imposes no further
restriction on a choice on the other side once they agree on the
test. The same independence holds across each edge of a tree.

A \emph{join tree} of a nontrivial pBA $A$ has the maximal Boolean
blocks $B_v$ as its nodes, with the nodes containing each event
forming a connected subtree. This is the running intersection
property of acyclic covers, familiar from consistency theorems such
as \cite[Thm.~4]{ak}. Here both the tree and its blocks may be
infinite. Two adjacent blocks may share any Boolean subalgebra.

Let $\Omega$ be the compact space of characters $A\to\two$ with
the pointwise topology. For $a\in A$ put $\widehat a(\omega)=\omega(a)$.
The two spaces we need are
\[
 V=\operatorname{span}_{\R}\{\widehat a:a\in A\}
       \subseteq C(\Omega,\R),\qquad
 E=V\cap\{0,1\}^{\Omega}.
\]
The span uses only finite sums. For $f,g\in E$ declare $f\co g$
when $fg\in V$ and use pointwise Boolean operations on compatible
pairs.

\begin{theorem}\label{tree:main}
If $A$ admits a join tree, the injection $a\mapsto\widehat a$
exhibits $E$ as $X(A)$. Every event of $E$ is a finite disjoint
union of old events. Restriction $\St(E)\to\St(A)$ is an affine
homeomorphism, and the extreme states of $A$ are its characters.

Intrinsically, the events of $X(A)$ are the continuous affine
functions on $\St(A)$ taking values in $\{0,1\}$ at every extreme
point. Two events are compatible exactly when their product on
the extreme points admits a continuous affine extension to $\St(A)$.
\end{theorem}

\subsection{The choices across an edge}

The Stone space of a Boolean algebra consists of its characters,
and its clopens are the events. The ultrafilter theorem extends
any character of a subalgebra to the entire Boolean algebra. Thus
$\Omega$ is the closed subspace of the product of the block Stone
spaces specified by agreement on every edge separator
$Z_{uv}=B_u\cap B_v$. Agreement propagates along the path between
any two occurrences of an event, and every compatible pair occurs
in a block. A consistent choice on a connected subtree extends to
the entire tree by successive extensions at increasing distances.
Moreover the union of the blocks of a connected subtree inherits
its compatibility from $A$. Indeed project any ambient block to the
nearest node of that subtree. Every event in the block occurring in
the subtree lies in the projected block.

Cut an edge, denote the two character spaces by $Y,W$ and the
separator Stone space by $S$. Above each $s\in S$ the choices in
$\Omega$ form the full rectangle $Y_s\times W_s$ of the restriction
fibres. All these fibres are nonempty. A clopen on either side that
is constant on each fibre comes from the separator, since a continuous
surjection from a compact space onto a Hausdorff space is a quotient
map.

In particular, the characters separate the old events. If events
in different blocks have identical evaluations, cut the first edge
on the path joining their blocks. Equality on each full rectangle
forces the common value to depend only on the separator. By surjectivity
onto the first block's Stone space, its event equals that separator
event in the block itself. Move this event to the next block and
continue until equality holds inside a single block.

We need a more precise consequence for disjoint supports. If
$\widehat a\,\widehat b=0$ and blocks containing $a,b$ are at distance
$d$, then there are $d+1$ consecutive local comparisons
\begin{equation}\label{tree:path}
 a\le t_1\le\cdots\le t_d\le\bar b .
\end{equation}
For $d=0$ the comparison holds in the block. Otherwise project the
supports on the two sides of the first cut to $S$. Their compact
images are disjoint by the rectangle description. A clopen $t_1$
contains the first image and misses the second, by the clopen basis
and compactness. Then $a\le t_1$ in the first block and
$\widehat t_1\,\widehat b=0$. Induct from the neighboring block.

\subsection{Which binary functions are events?}

Each old event depends on just one side of any cut. Hence every
$f\in V$ satisfies the rectangle identities
\begin{equation}\label{tree:rect}
 f(y,w)+f(y',w')=f(y,w')+f(y',w),
 \qquad y,y'\in Y_s,\quad w,w'\in W_s.
\end{equation}
On a single rectangle this identity expresses $f$ as the sum of a
function of $y$ and a function of $w$, by fixing $y',w'$. For a
binary function at most one summand can be nonconstant, since two
nonconstant real summands would give at least three distinct values.
Thus on each rectangle a binary $f$ can vary on at most one side.

\begin{lemma}\label{tree:decomp}
A continuous binary function belongs to $E$ exactly when it satisfies
\eqref{tree:rect} at every edge. It is then a finite disjoint union
of old events. A finite family in $E$ whose pair products satisfy
these identities generates a Boolean algebra in $E$.
\end{lemma}
\begin{proof}
A clopen in $\Omega$ depends on finitely many blocks by compactness
and the cylinder basis. Take a finite connected subtree containing
them. The induced function on its character space is continuous by
the quotient property. Each rectangle there lifts to a rectangle
of the full tree by extending the two sides independently, so the
identities still hold.

Induct on this finite subtree. For a single block use Stone duality.
Otherwise cut off a leaf $L$ from the rest $R$. Let $S_L$ consist
of the $s\in S$ where $f$ varies on the leaf side. It is closed,
being the projection of the compact set of pairs of characters
agreeing on $R$ and giving different binary values. The analogous
set $S_R$ is closed and disjoint from $S_L$. Choose a clopen
$U\subseteq S$ containing $S_L$ and disjoint from $S_R$.

Above $U$ the function depends only on $L$. Set it equal to zero
off $U$ to obtain a leaf event $\ell$. The remainder $f-\widehat\ell$
depends only on $R$. Both descended functions are continuous by the
quotient property. For any edge of $R$ a rectangle lifts across $L$
by making a leaf choice for each choice on the side containing its
neighbor. Since $\widehat\ell$ itself satisfies the identities, the
remainder on $R$ does too. Induction decomposes it into finitely
many old events, disjoint from one another and from $\ell$.
The resulting sum of indicators belongs to $V$.

Finally on any rectangle two members of the family cannot vary on
opposite sides. Their product would fail \eqref{tree:rect} on a
two-by-two subrectangle. All Boolean combinations thus depend on
at most one side there and satisfy the identities. The characterization
just proved puts them in $E$.
\end{proof}

This proves the pBA axiom for $E$, also for infinite families since
two Boolean terms use only finitely many inputs. The injection of
$A$ into $E$ preserves all defined operations by evaluation on
characters. In $E$ exclusivity implies disjoint supports, whose
product is zero and hence belongs to $V$. Thus $E$ has LEP.

\subsection{Why disjoint decompositions give the universal map}

Let $h:A\to D$ send any two old events with disjoint character
supports to compatible events of meet zero. We assume $h$ is a
pBA morphism. The additional condition follows from
\eqref{tree:path} and transitivity whenever $D$ has LEP. We prove
that this condition alone gives the unique extension to $E$.
The slightly greater generality will tell us how many steps suffice.

Given $f\in E$, take a disjoint decomposition and join the images
under $h$ of its pieces. To see independence of the decomposition,
take a finite connected subtree containing blocks for both lists
of pieces. Induct on its size, with the one-block case following
from the Boolean laws. Combine the pieces assigned to a chosen leaf
in each list into events $a,b$, using zero for an empty list there.
Write the two decompositions as
\[
 f=\widehat a+g=\widehat b+g',
\]
where $g,g'$ are disjoint sums on the remaining subtree.
On each rectangle of the leaf cut,
$\widehat a-\widehat b=g'-g$ is constant, as its two expressions
depend on opposite sides. The level sets for $1$ and $-1$ show
that $a\wedge\bar b$ and $b\wedge\bar a$ are separator events.
Split off the common term $a\wedge b$ on the leaf, moving each
difference to its respective remaining list. The new pieces still
have disjoint supports within each list, so their images are jointly
compatible there and the joins are unchanged. The remaining lists
now represent the same function on the smaller tree, where induction
applies.

The resulting map preserves disjoint sums by concatenation.
For a compatible pair use the four joint Boolean cells. Their
images are pairwise compatible, disjoint and have join one.
Grouping these cells shows that the map preserves compatibility,
complements, meets and joins. Disjoint generation forces uniqueness.
This proves the reflection assertion of Theorem~\ref{tree:main}.

\begin{corollary}\label{tree:diameter}
For a join tree of finite diameter $\Delta$,
\[
 \T^k A\cong X(A)\qquad
 (k\ge\lceil\log_2(\Delta+1)\rceil).
\]
\end{corollary}
\begin{proof}
Each free step turns $x\le y\le z$ into the comparison $x\le z$
by making $x$ compatible with $\bar z$. Bisecting the comparison
chain \eqref{tree:path} shows that after $k$ steps any old pair
with disjoint supports maps to compatible disjoint events. The
preceding argument factors $A\to\T^k A$ through $E$. The reverse
map over $A$ exists by LEP of $E$, and both composites are identities
by generation.
\end{proof}

For $m\ge2$ increasing bits the $m-1$ consecutive two-bit blocks form
a path of diameter $m-2$. Equation~\eqref{eq:cut-doubling} shows
that the bound is attained.

\subsection{The affine description}

For a state $\nu$ on $A$ define its extension on a disjoint
decomposition by
\[
 \widetilde\nu\left(\sum_i\widehat a_i\right)=\sum_i\nu(a_i).
\]
The leaf argument for independence of the two joins used only
splitting and recombining disjoint pieces within a block, and moving
a separator event from one block to the other. Each operation also
preserves the sum of probabilities. The formula is therefore well
defined, additive on disjoint events and normalized. Applying it to
an event and its complement bounds both values by one. Uniqueness
follows from the formula, and compactness makes restriction an affine
homeomorphism.

To identify the extreme states, first show that $\St(A)$ is the
closed convex hull of $\Omega$. By separation in the product topology
it suffices to prove that every finite linear inequality on old events
valid on characters holds on every state. Absorb constants into the
unit. On a finite connected subtree containing the events, the
inequality still holds on characters since they extend to the whole
tree. In one block it holds on all states by restriction to the finite
Boolean algebra generated by the events and extension of its atom
characters to the block.

For the induction step write the nonnegative expression at a leaf
cut as $\ell(y)+r(w)$, with the leaf terms in $\ell$. We can transfer
mass between the two expressions by adding a separator function
to one and subtracting it from the other. Both expressions become
nonnegative if this function $c$ satisfies
\[
 -\min_{y\in Y_s}\ell(y)\le c(s)\le\min_{w\in W_s}r(w).
\]
The full rectangle property orders the bounds. By compact projection
the lower bound is upper semicontinuous and the upper bound lower
semicontinuous. Each has finite range, since only finitely many
binary evaluations occur. A value between the bounds at a point
therefore works on some clopen neighborhood of the point. A finite
clopen refinement gives a locally constant $c$, a linear combination
of separator indicators. Apply the one-block case to $\ell+c$ and
induction to $r-c$. The state gives the same values on the separator
from both sides, so the two corrections cancel. This proves the
closed convex hull assertion.

Binary coordinates make every character extreme. Conversely, if
$0<\nu(a)<1$, take a net of finite mixtures of characters converging
to $\nu$ and split each mixture according to the value on $a$.
Eventually both parts have positive mass. By compactness a subnet
of the normalized pairs converges to states with respective values
zero and one on $a$. Their convex combination with weights
$1-\nu(a),\nu(a)$ equals $\nu$, excluding extremality.

Finally a continuous affine function binary on the extreme points
satisfies \eqref{tree:rect} there. The two diagonal averages of the
four characters agree on every old event and hence are the same state.
Lemma~\ref{tree:decomp} now gives an event of $E$. Conversely every
such event defines a continuous affine function by the displayed sum
of probabilities, unique by closed convex generation. Applying this
identification to the product on extreme points gives the compatibility
criterion and completes Theorem~\ref{tree:main}.

It follows that an affine homeomorphism of two such state spaces
induces an isomorphism of the reflections in the reverse direction.
More generally, continuous affine maps preserving extreme points
correspond contravariantly to morphisms of the reflections. Indeed
pullback preserves the product test and the pointwise Boolean
operations on extreme points. Conversely a morphism pulls characters
back to characters. The constructions are inverse by evaluation on
events and closed convex generation.

\subsection{Counting events on a finite tree}

Suppose first that two finite blocks $B_1,B_2$ meet in $Z$.
Over an atom $s$ of $Z$ the rectangle has side lengths $m_i(s)$,
the numbers of atoms of $B_i$ below $s$. A binary function may
depend on either coordinate, with exactly two constants counted
twice. The choices on different rectangles are independent. Thus
\[
 |X(A)|=\prod_{s\in\operatorname{At} Z}
 \bigl(2^{m_1(s)}+2^{m_2(s)}-2\bigr).
\]
In particular the twelve-event pasting has a sixteen-event reflection.

For a finite join tree of finite blocks, root the tree and put
$I_v=\operatorname{At} B_v$. For a nonroot vertex $v$ let $J_v$
be the set of atoms of the separator with its parent. For
$H\subseteq J_v$ let $c_v(H)$ count events of the reflected subtree
at $v$ that vary on each fibre above $H$ and vanish on every other
fibre.

Consider a child $w$ of $v$. On each separator fibre where the
event varies with the choice in the child subtree, it depends only
on that choice by \eqref{tree:rect}. Let $K_w\subseteq J_w$ be the
set of such fibres, and let $U_w\subseteq I_v$ be the atoms below
them. The $U_w$ are pairwise disjoint, since the choices in distinct
child subtrees are independent over a fixed atom of $B_v$.

On the child subtree keep this function above $K_w$ and set it
equal to zero elsewhere. This is an event counted by $c_w(K_w)$.
To check the internal rectangle identities, fix an internal edge
of the child subtree. Its side facing the parent determines the
boundary label in $J_w$. Lift a rectangle to the larger tree by
choosing the exterior as a function of this side. If the function
varies on the far side, it does so for every choice on the near
side, and all boundary labels present are in $K_w$. Otherwise the
function depends only on the near side, which remains true after
zeroing the inactive labels. In both cases the identities persist.

These child contributions are unique. On the remaining atoms of
$I_v$ there is one free bit per atom, because no change in a single
child can affect the value there. Conversely all such choices give a
disjoint sum of child events and old events at $v$. For
$U\subseteq I_v$ define
\[
 d_v(U)=
 \sum_{\substack{(K_w)_w\\ \bigsqcup_w U_w=U}}
       \prod_w c_w(K_w).
\]
At a leaf only $d_v(\varnothing)=1$ is nonzero. For $s\in J_v$ let
$m_s$ count the atoms of $I_v$ below $s$ and $t_s$ those also in $U$.
When $t_s>0$ variation is forced. When $t_s=0$ we must exclude the
two constant assignments if variation is required. Hence
\[
 c_v(H)=\sum_{U\subseteq I_v}d_v(U)\prod_{s\in J_v}
 \begin{cases}
 0 & t_s>0,\ s\notin H,\\
 2^{m_s-t_s} & t_s>0,\ s\in H,\\
 2^{m_s}-2 & t_s=0,\ s\in H,\\
 1 & t_s=0,\ s\notin H .
 \end{cases}
\]
At the root $r$ there is no boundary condition, giving
\[
 |X(A)|=\sum_{U\subseteq I_r}d_r(U)\,2^{|I_r|-|U|}.
\]
For $n$ nodes with at most $b$ atoms each, accumulate contributions
one child at a time by enumerating disjoint subsets. Including the
sums over $H,U$ takes at most $O(nb^2 4^b)$ arithmetic operations.
The counts have polynomial bit length. Indeed each partial tree
has evaluation span of dimension at most $nb$, generated by its
block atom indicators. At most $nb$ evaluations separate the
vectors of this span, so it contains at most $2^{nb}$ binary
functions. The same bound applies to partial counts by setting
all as yet unassigned bits to zero.

\section{When a conditional inequality first appears}\label{sec:delay}

In the square of Theorem~\ref{thm:injective}, one step puts the two
endpoints of a chain in a joint test with $z$. Replacing the chain of
length two by one of length $2^k$ gives an upper bound of $k$ steps,
by repeated bisection. Could the two tests involving $z$ force the
inequality any earlier?

Fix $k\ge1$ and put $\ell=2^k$. Take the blocks
\[
 B(x_{h-1}\le x_h)\quad(1\le h\le\ell),\qquad
 B(x_0,z),\quad B(x_\ell,z).
\]
Only the bounds and the binary algebras of the shared bits are
identified. A private event confines a compatible family to one block,
and the cycle of bits has length at least four. Thus the pasting is
a pBA $A$, with $2+6\ell+28-2(\ell+2)=4\ell+26$ events. Write
\[
 z_1=z,\quad z_0=\bar z,\qquad
 P_i=x_0\wedge z_i,\quad Q_i=\bar x_\ell\wedge z_i\qquad(i=0,1).
\]

\begin{theorem}\label{th:delay}
Every state of $A$ satisfies PEP. One has $K^j(A)=\St(A)$ for
$0\le j<k$. For $j\ge k$, the image consists of the states satisfying
\begin{equation}\label{eq:ineq}
 \nu(P_i)+\nu(Q_i)\le\nu(z_i)\qquad (i=0,1).
\end{equation}
This image is the convex hull of the characters of $A$. The loss at
step $k$ includes faithful states, and all original events remain
distinct throughout.
\end{theorem}

We will compute the free objects as well. This will tell us which
events can still be used to attach other tests without advancing the
first loss.

\subsection{Two ways of partitioning the intermediate strings}

Let $\Omega$ consist of all nondecreasing bit strings $(x_0,\ldots,x_\ell)$
with an independent choice of $z$. We identify the bits with their
positive events. The blocks of $A$ embed together in $2^\Omega$.
Indeed, the chain blocks describe functions of the position of the
first one (position $\ell+1$ for the zero string). Such a function
can change only at the two cuts of the block.
They intersect exactly at shared cuts. An endpoint test independent
of $z$ uses only its endpoint bit. A function common to both endpoint
blocks depends only on $z$, since $(x_0,x_\ell)$ takes the values
$00,01,11$ on each slice. These are exactly the prescribed overlaps.

The four sets $P_i,Q_i$ are singletons. The rest of $\Omega$ is
\[
 R=x_\ell\setminus x_0=\bigsqcup_{h=1}^{\ell} I_h,\qquad
 I_h=x_h\setminus x_{h-1}.
\]
The chain separates the positions $h$ in $R$, while the endpoint tests
distinguish the two values of $z$. Let $F$ be the union of the two
Boolean algebras with atom lists
\[
\begin{array}{ll}
 \text{chain}&P_1,P_0,I_1,\ldots,I_\ell,Q_0,Q_1,\\
 \text{endpoints}&P_1,P_0,R\cap z_0,R\cap z_1,Q_0,Q_1 .
\end{array}
\]
Use only compatibility within a common algebra. Since every position
occurs on each slice, the intersection has atoms $P_0,P_1,Q_0,Q_1,R$.
The union is a pBA. A compatible family with an event outside the
intersection stays on that side. Moreover $F$ has LEP. In a witness
using both blocks, the cut lies in the intersection. The side of the
cut avoiding $R$ is a union of common atoms, so all its subevents are
common. The two comparisons can therefore be read in one block.

\subsection{The free algebras at all stages}\label{sec:exact}

To describe earlier stages, use the enlarged chain of cuts
\[
 h_{-1}=P_1,\qquad h_j=x_j\quad(0\le j\le\ell),\qquad
 h_{\ell+1}=\bar Q_1.
\]
These sets increase in the order displayed. For $1\le s\le\ell/2$,
let $C_s$ be the union of the Boolean algebras generated by cuts in
an index interval of diameter at most $s$, with compatibility in a
common such algebra. As in Section~\ref{sec:iteration}, the cut set
$D(E)$ records where membership changes along the ordered chain atoms.
An event belongs to an interval algebra exactly when the interval
contains its cuts. Pairwise compatibility bounds the diameter of the
union of all cuts, proving the pBA axiom.

On each slice $z_i$, form $Z_i$ by pasting the two binary algebras
generated respectively by $P_i$ and $Q_i$ only at the relative bounds.
Set $Z=Z_0\times Z_1$, identifying a pair of subsets with its union.
An event of $Z$ can use one endpoint test on one slice and the other
test on the other slice. Each factor has LEP, and projecting a witness
to both factors shows that $Z$ has LEP. Put
\[
 B_s=C_s\cup Z,
\]
with compatibility supplied by either side.

\begin{theorem}\label{th:exact}
The free stages over $A$ are
\[
 \mathcal F_j\cong B_{2^j}\quad(1\le j<k),\qquad
 \mathcal F_j\cong F\quad(j\ge k),\qquad |F|=2^{\ell+4}+32 .
\]
Every transition is injective on events, and restriction to $A$ is
injective on states at every stage. The events $P_i,Q_i,I_h$ are atoms
in every block containing them. Before step $k$ the event
$U=x_\ell\wedge z_1$ also has this property and is incompatible with $P_1$.
\end{theorem}

\begin{proof}
We first check the pasting. Write $\B$ for the Boolean algebra
generated by the indicated sets. Then
\[
 C_s\cap Z=L\cup L',\qquad L=\B(P_0,P_1),\quad L'=\B(Q_0,Q_1).
\]
Indeed a chain event ignores $z$ on $R$, and a slice event ignores
position there. A common event is therefore constant on $R$.
Taking its complement if needed, we may assume it misses $R$.
Meeting both ends would require a cut in $\{-1,0\}$ and a cut in
$\{\ell,\ell+1\}$, too far apart. Conversely both end algebras
occur already for $s=1$.

No nonconstant pair across $L,L'$ is compatible in $C_s$. Up to
complements, the only such pairs compatible in $Z$ are $P_i,Q_{1-i}$.
Their cuts include $-1$ and $\ell+1$, respectively. A nonconstant
common neighbor in $C_s$ would have a cut within $s$ of both, whereas
$2s<\ell+2$. Thus a clique containing an event private to $C_s$
lies in one interval algebra. All remaining cliques lie in $Z$,
and the set operations agree on overlaps. This proves that $B_s$
is a pBA. The original algebra maps by inclusion to $B_1$.

\smallskip
\noindent\emph{Doubling the intervals.}
For $2s\le\ell/2$, the inclusion $B_s\to B_{2s}$ makes all exclusive
pairs compatible. Within $C_s$, two intervals used by a nonconstant
witness $W$ overlap at any cut of $W$, since $D(W)=D(\bar W)$.
Their union has diameter at most $2s$. A constant witness forces a
zero event, and $Z$ already has LEP. In a mixed witness the cut
belongs to $L$ or $L'$. One side is a singleton $P_i,Q_i$ or a union
of the two singletons at one end. All its subevents and the comparison
itself occur in the common end algebra. Thus a single side of the
pasting suffices for the witness.

For the converse, take an admissible morphism from $B_s$. Its restriction to $C_s$ extends uniquely to $C_{2s}$
by the interval calculation of Section~\ref{sec:iteration}. It agrees
with the given map on $Z$ at both end algebras, which are still the
whole overlap. This proves the universal property.

For the first step when $k>1$, the inclusion $A\to B_2$ works by
factoring through $B_1$. In proving universality we start with $A$
itself. It contains $C_1$, since the extreme intervals are in the
endpoint blocks. Moreover, any admissible map on $A$ extends uniquely
over $Z$. Each relative binary test maps into the interval below the
image of its slice, with its relative complement preserved. Pieces
in opposite slices are exclusive via $z$, hence have compatible
disjoint images. Taking their joins defines the map on $Z$. On each
product block the two pairs of relative atoms give a Boolean partition,
even if some images vanish. The same interval argument now gives
the map on $B_2$.

\smallskip
\noindent\emph{The last step.}
The source is $B_{\ell/2}$, or $A$ if $k=1$. Its inclusion into $F$
is admissible by LEP. In any admissible image, doubling gives ordered
images for all cuts at distance at most $\ell$. In particular
$x_0\le x_\ell$ holds in the image. Together with $z$ these endpoints
now give a joint test, hence a map from the endpoint block of $F$.
All pairs of cuts farther apart than $\ell$ occur in this same test.
The entire chain is therefore jointly compatible and ordered, giving
a map from the chain block. The two maps agree on the four end atoms
and their common remainder $R$. They extend the given map, since
the intervals are generated by their cuts and $Z$ by its slice tests.
These generators also prove uniqueness. The inclusion descriptions
give injectivity, and $|F|=2^{\ell+4}+2^6-2^5$.

An interval state is determined by successive differences of the cut
probabilities. On $Z$ the slice totals and the four end masses fix
every weight. In $F$ only the two weights on $R\cap z_i$ still need
to be read off, and these equal $\nu(z_i)-\nu(P_i)-\nu(Q_i)$. Thus
restriction is injective. The asserted atoms are individual cells in
the indicated partitions whenever present. In particular $I_h$ cannot
occur on the slice side, which ignores position on $R$. Before step
$k$, $U=z_1\setminus Q_1$ is a relative atom in the $Q_1$ test. It
depends on $z$ on $R$, so it occurs only on the slice side, where
it is incompatible with $P_1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:delay}]
An original state assigns nondecreasing probabilities to the enlarged
chain. Successive differences, including the two outer masses, define
a state on its full Boolean algebra. On $Z_i$ use the two binary
distributions of total mass $\nu(z_i)$ with respective first weights
$\nu(P_i)$ and $\nu(Q_i)$. Summing over slices gives a state on $Z$,
including the case of a zero slice mass. The two states agree on
$L,L'$ and thus give the desired extension to each $B_s$.

In $F$ the only remaining requirement is nonnegativity of the two
residual weights
\[
 r_i=\nu(z_i)-\nu(P_i)-\nu(Q_i).
\]
These give \eqref{eq:ineq}. They sum to
$\nu(x_\ell)-\nu(x_0)=\sum_h\nu(I_h)$. When this sum is positive,
put mass $r_i\nu(I_h)/(r_0+r_1)$ on the point $I_h\cap z_i$.
When it vanishes put zero on all these points. Retain the four end
masses. This probability on $\Omega$ recovers every original block,
and the points of $\Omega$ are precisely the characters. This proves
the convex hull assertion.

For a strict loss, let the chain probabilities increase linearly from
$2/5$ to $3/5$, with $\nu(z)=1/2$ and $\nu(P_1)=\nu(Q_1)=7/20$.
All original atoms have positive weight but $r_1=-1/5$.
Exchanging the slices violates the other inequality alone.
For $k>1$, all states satisfy PEP because they extend through the
first step. For $k=1$ the algebra is $A_{34}$ of Lemma~\ref{lem:rows}.
\end{proof}

\section{Prescribing the successive state images}\label{sec:flag}

The residual mass $r_1$ in the last proof enters the state equations
at exactly the chosen step. We can arrange that it equals any prescribed
rational affine function, up to a positive scale. The difficulty is
to fix the other probabilities without introducing an earlier test
of the sign of $r_1$.

The realization of individual state spaces of orthomodular lattices
has a long history \cite{shultz,navara}. Here one algebra must realize
a whole sequence under iteration of $\T$. We require the input
coordinates to determine even the auxiliary probabilities uniquely.

\begin{theorem}\label{th:flag}
Let $D_0\supseteq\cdots\supseteq D_b$ be rational polytopes in
$[0,1]^m$, $m\ge1$. There is a finite pBA $A$ with distinguished events
$a_1,\ldots,a_m$ for which evaluation gives an affine homeomorphism
$\St(A)\to D_0$ carrying $K^j(A)$ onto $D_{\min(j,b)}$. All original
states satisfy PEP, and every original block has at most four atoms.
All stages are finite, and $\mathcal F_{b+1}$ has LEP. Each transition
and the map $A\to X(A)$ are injective on events. Restriction from any
stage or the reflection to $A$ is injective on states.

For a decreasing sequence $(D_j)_{j\ge0}$ of closed convex subsets of
the cube, there is a countable such construction with countable stages,
the same block bound, PEP and injectivity conclusions, and images $D_j$
at the finite stages and $\bigcap_jD_j$ at the reflection. In both
statements empty sets are allowed.
\end{theorem}

\subsection{Forcing equal probabilities at distinct events}

Consider Boolean blocks specified by lists of at least three
distinct atom symbols, with no repetitions within a list.
At each shared symbol identify the binary algebra it generates.
Suppose that any two lists share at most one symbol and no three
lists meet pairwise in three distinct symbols. Then this pasting
is a pBA. Indeed no two atom symbols in one list are complementary,
so different symbols determine distinct binary tests after gluing.
A private event can occur in a compatible family only within its own
block. Among shared symbols, up to complements, a pair determines
a unique list, and a third compatible symbol must be in that list
by the condition on triples. The pasting has LEP as well. At a
shared cut, the side given by the symbol is atomic in every incident
block. A subevent on that side is zero or the symbol itself, so a
witness across the cut can be read inside one block.

For $i\in\Z/35\Z$ use the two lists
\[
 (q_i,q_{i+1},c_{i\bmod5}),\qquad
 (q_i,q_{i+3},b_{i\bmod7}).
\]
Call $c_0,c_2$ the terminals. The graph on the $q_i$ has steps
$\pm1,\pm3$ and has no triangle. Edges with the same third symbol
form an induced matching. Indeed the circular distance between
endpoints of two such edges is at least $5-1=4$ for a $c$ and
$7-3=4$ for a $b$. These facts give both pasting conditions. Also the
terminals are incompatible and have no common nonconstant compatible
neighbor. Their incident indices are respectively $0,1$ and $2,3$
modulo five.

Write each symbol temporarily for its weight. Subtracting the first
normalization equations five apart gives
\[
 d_i=-d_{i+1},\qquad d_i=q_{i+5}-q_i .
\]
Odd periodicity gives $d_i=0$. Subtracting the second equations seven
apart makes $q_{i+7}-q_i$ change sign under translation by three,
also of odd order. The two periods force all $q_i$ equal. Thus the
terminals have the same value $t$, and each $t\in[0,1]$ determines
exactly one state,
\[
 q_i=(1-t)/2,\qquad c_j=b_h=t .
\]

We call this equality construction a wire. Each numerical variable
starts as the probability of an event in a separate binary algebra.
For each occurrence, even a repeated one, use a fresh atom and a fresh
wire between the variable and the atom. The two terminals of each
wire go to distinct binary subalgebras, though several wires may
meet at a variable. More generally a terminal can be glued to an
event atomic in every block containing it. A private
event of the wire has no compatibility outside the wire except with
bounds and possibly one terminal up to complement. The absence of a
common neighbor of the terminals excludes mixed cliques even if the
terminals are compatible outside. The atomic side of each shared cut
excludes any new incompatible exclusive pair across the attachment.
These observations apply simultaneously to any number of wires.
In particular the attachment preserves LEP whenever the pieces have LEP.

\subsection{Affine constraints}

To express $u+v=w$, use one fresh variable $r$ and the two lists of
weights
\[
 (u,v,r,r),\qquad (w,r,r).
\]
The atoms in each list are distinct, with wires enforcing the indicated
values. Normalization gives the required equation and fixes $r=(1-w)/2$.
Conversely every solution in the unit interval supplies both lists.
Four equal entries give $1/4$, and $z+z=z$ fixes zero. To form
$ax/b$ for integers $a\ge0$, $b>0$, first sum $b$ equal unknowns to
$x$, then add $a$ copies of their common value. Whenever the result
is at most one, all partial sums lie in the unit interval. This gives
all rational constants in that interval and all needed partial sums.
An unused input can be included by imposing $x+0=x$.

Given a rational affine inequality, move the terms of negative sign to
the other side, add a positive rational constant to both sides and
rescale by the same sufficiently small positive rational. We obtain
\[
 L(x)\le R(x),\qquad 0<L(x),R(x)\le1/8\quad(x\in[0,1]^m),
\]
with all coefficients, including the constant terms, nonnegative.
To impose this inequality at the outset, use $L+d=R$ with one fresh
unknown $d$. Exactly the allowed inputs determine a state, and all
weights are fixed. Applying this to defining inequalities for $D_0$
gives the initial constraints.

\subsection{Making a constraint take effect at step \texorpdfstring{$k$}{k}}

For $k\ge1$ take a fresh copy of the chain of Theorem~\ref{th:delay}
of length $\ell=2^k$. The key pair of events is
\[
 P=P_1=x_0\wedge z,\qquad U=x_\ell\wedge z=z\setminus Q_1.
\]
Before step $k$ both are atoms, and at step $k$ the event $U$ splits
off $P$. To prescribe the mass of $U$ without ending a wire at an
event that will split, paste a three-atom block $(U,Y,Y')$ along the
binary algebra of $U$. Use the arithmetic above to impose
\begin{equation}\label{eq:program}
 \begin{aligned}
 \nu(Y)=\nu(Y')&=3/8,&\nu(Q_1)&=1/4,\\
 \nu(P_0)=\nu(Q_0)&=1/16,&\nu(P)+R(x)&=1/4+L(x).
 \end{aligned}
\end{equation}
Connect all increments $I_h$ to a common variable by separate wires.
Every wire thus ends at events that remain atomic.

The equations give $\nu(U)=1/4$, $\nu(z)=1/2$ and
$1/8\le\nu(P)\le3/8$. Hence
\[
 \nu(x_0)=\nu(P)+1/16\le7/16,\qquad \nu(x_\ell)=11/16,\qquad
 \nu(I_h)=\frac{\nu(x_\ell)-\nu(x_0)}{\ell}.
\]
These data fix all the original weights and make them nonnegative
for every input in the cube. At step $k$ the two residual masses are
\[
 r_0=3/8,\qquad r_1=\nu(U)-\nu(P)=R(x)-L(x).
\]
The second is exactly the quantity whose sign we want to test.

\begin{proof}[Proof of Theorem~\ref{th:flag}]
For each $1\le k\le b$ take one such copy for each defining inequality
of $D_k$. Start the different components with only the bounds in
common, and use the wires to connect them to their variables. Only
the inputs need to be shared between inequalities. The preceding
calculations give one original state for each $x\in D_0$, and no
others.

Every original state satisfies PEP. Indeed the chain has this
property by Theorem~\ref{th:delay}. Attaching the auxiliary block at
the atom $U$ introduces no incompatible exclusive pair. Likewise an
exclusive family of nonzero events containing a private wire event
lies in that wire. Its only possible external neighbors are at the
one adjacent terminal up to complement, by atomicity and the terminal
property above. A family without private wire events uses only
exclusivities already present in the components. Thus the bound holds
on every such family.

We check the free steps, since the new compatibility at step $k$ can
affect the auxiliary block. Keep all wires and arithmetic blocks fixed.
For one copy with index $k$ the chain follows
Theorem~\ref{th:exact}. Through stage $k$ keep $(U,Y,Y')$ pasted
only on the binary algebra of $U$. At stage $k$ the endpoint block
of $F$ has
\[
 U=P\vee S,\qquad S=R_{\mathrm{mid}}\cap z_1,\qquad
 R_{\mathrm{mid}}=x_\ell\setminus x_0 .
\]
Here $R_{\mathrm{mid}}$ is the region of intermediate strings.
From stage $k+1$ on, use the block $(P,S,Y,Y')$ pasted to $F$
along the common algebra with atoms $P,S,\bar U$. These unions are
pBAs. The shared algebra lies in the endpoint block, and events
private to opposite sides are never declared compatible. The wire
terminals remain atoms by Theorem~\ref{th:exact} and the displayed
refinement.

For a transition starting before stage $k$, a morphism making
exclusive pairs compatible extends uniquely on the chain, and the
unchanged auxiliary map agrees on $U$. The source has $U$ atomic on
both sides, so no mixed compatibility is required. At stage $k$ the
only proper nonzero subevents of $U$ in $F$ are $P,S$, since only
the endpoint block contains $U$. In the auxiliary block the proper
nonzero subevents of $\bar U$ are $Y,Y'$. The mixed demands are
therefore precisely the four compatibilities across these two pairs.
Their images give a Boolean partition, with zero parts allowed, so the
refined block has the required unique map. The refined union has LEP.
For any common cut the side avoiding $\bar U$ has only common subevents,
as just checked for $U$ and its two atoms.

The piecewise maps agree at all wire terminals. Conversely the
specified transitions make all source exclusivities compatible,
since a shared atomic terminal cannot support a mixed incompatible
pair. This proves universality. Injectivity at the one refinement
follows because every old auxiliary event contains $P,S$ together or
neither. Its old block therefore still meets $F$ only at the binary
algebra of $U$. All other inclusions are injective as well. When
every copy has been refined, the whole algebra has LEP.

The refinement adds no choices of weights. It assigns to $S$ the
residual $R(x)-L(x)$ already required at activation. Hence the allowed
inputs at stage $j$ satisfy precisely the constraints through step $j$,
giving $D_{\min(j,b)}$ by nesting. Evaluation and restriction are
continuous affine maps, and the asserted homeomorphisms follow by
compactness. This proves the finite statement, including the case
$b=0$.

A closed convex subset of the cube is the intersection of the rational
closed half-spaces containing it. For each excluded point this follows
by strict separation and rational approximation on the compact cube.
A false constant inequality covers the empty set. There are countably
many rational inequalities, so the same construction uses countably
many finite pieces. The compatibility arguments apply to every finite
family and hence to all Boolean terms in an arbitrary compatible
family. The reflection is the increasing union, with all copies
eventually refined. A point in $\bigcap_jD_j$ gives coherent states
by uniqueness at each stage, and hence a unique state on the union.
\end{proof}

\subsection{Three cuts of a square}

Start with the unit square in coordinates $x,y$ and impose successively
$x+y\le1$, $x\le y$ and $x\ge1/4$. The chain lengths are $2,4,8$.
For the first cut, $L=(1+x+y)/32$ and $R=2/32$ in
\eqref{eq:program} give residual mass $(1-x-y)/32$.

\begin{center}
\begin{tikzpicture}[x=2.6cm,y=2.6cm]
\foreach \d/\name in {0/0,1.36/1,2.72/2,4.08/3}{
 \begin{scope}[shift={(\d,0)}]
 \draw[black!30,thin] (0,0) grid[step=0.5] (1,1);
 \draw[deep!60] (0,0) rectangle (1,1);
 \node[below=3pt,deep] at (0.5,0) {$D_{\name}$};
 \end{scope}}
\filldraw[draw=jade,thick,fill=jade!20,fill opacity=.85] (0,0) rectangle (1,1);
\foreach \d in {1.36,2.72,4.08}{
 \begin{scope}[shift={(\d,0)}]\draw[black!50,dashed] (0,1)--(1,0);\end{scope}}
\foreach \d in {2.72,4.08}{
 \begin{scope}[shift={(\d,0)}]\draw[black!50,dashed] (0,0)--(1,1);\end{scope}}
\begin{scope}[shift={(1.36,0)}]
 \filldraw[draw=jade,thick,fill=jade!20] (0,0)--(1,0)--(0,1)--cycle;
\end{scope}
\begin{scope}[shift={(2.72,0)}]
 \filldraw[draw=jade,thick,fill=jade!20] (0,0)--(.5,.5)--(0,1)--cycle;
\end{scope}
\begin{scope}[shift={(4.08,0)}]
 \draw[black!50,dashed] (.25,0)--(.25,1);
 \filldraw[draw=jade,thick,fill=jade!20] (.25,.25)--(.5,.5)--(.25,.75)--cycle;
\end{scope}
\end{tikzpicture}
\end{center}
The final vertices are $(1/4,1/4),(1/4,3/4),(1/2,1/2)$. Each point
of the initial square specifies an entire state. For instance the
state at $(1/4,0)$ passes the first test and fails the second while
all its events remain distinct.

\subsection{An image consisting of one point without a finite basis}

Use only the immediate constraints $nx\le1$ for every positive integer
$n$, each in a separate construction sharing the one binary input.
Let $f$ include this input algebra into the resulting LEP algebra.
Any finite collection of block equations lies in a finite union of
these constructions, so it allows some $x>0$. The full image consists
of $x=0$ alone. By Proposition~\ref{prop:basis} no finite basis exists
for $f$, even though the source is finite and the image is a rational
polytope.

The countable construction can also give $D_j=[0,2^{-j}]$ for all
$j\ge0$, or a disk in the square at step one. Can one obtain a curved
boundary and infinitely many strict losses with a \emph{finite}
input? We turn to a presentation where the new constraints arise by
repeating one change of variables.

\section{Presenting events by a single free step}\label{sec:encode}

A wire equates two probabilities while keeping the events distinct.
For a presentation we need the different occurrences of a symbol
to become the same event. The failure of transitivity in the input
makes it possible to postpone this identification to the first step.

A \emph{chart} will be a nontrivial finite Boolean algebra. Take a
finite list of charts, each initially a separate copy. Mark some
nonconstant events with names, allowing a sign at an occurrence to
indicate complementation. Every name is used. A realization in a pBA
$D$ consists of Boolean maps from the charts into $D$ whose values on
each name agree after applying the specified complements.

\begin{lemma}\label{lem:encode}
For any such list there is a finite pBA $A$ such that maps $\T A\to D$
correspond naturally and bijectively to realizations in $D$.
States on $A$ correspond bijectively to chart probabilities agreeing
on each marked event, with a complement read as subtraction from one.
Each added comparison uses a three-atom chart.
\end{lemma}

\begin{proof}
For each name create a binary algebra with generator $v$. At each
occurrence write $x$ for the chart event after the indicated change of
sign. Introduce two new bits $u,w$ for this occurrence alone and impose
\begin{equation}\label{eq:wire}
 x\le u\le v\le w\le x .
\end{equation}
Each arrow in the diagram uses its own chart for $r\le s$, with
atoms $r,s\wedge\bar r,\bar s$. Only the bounds and the indicated
binary algebras are shared. The two cycles shown represent two
occurrences of one name.

\begin{center}
\begin{tikzpicture}[x=1.42cm,y=.79cm,>=stealth,
 event/.style={circle,draw=deep,fill=white,minimum size=19pt,inner sep=1pt},
 flow/.style={->,thick,deep!83}]
\node[event,fill=jade!12] (v) at (0,0) {$v$};
\node[event] (x) at (-3,0) {$x$};
\node[event] (u) at (-1.5,1) {$u$};
\node[event] (w) at (-1.5,-1) {$w$};
\node[event] (y) at (3,0) {$x'$};
\node[event] (p) at (1.5,1) {$u'$};
\node[event] (q) at (1.5,-1) {$w'$};
\foreach \a/\b in {x/u,u/v,v/w,w/x,y/p,p/v,v/q,q/y} \draw[flow] (\a)--(\b);
\node[anchor=east,deep,font=\small] at (-3.27,0) {Chart 1};
\node[anchor=west,deep,font=\small] at (3.27,0) {Chart 2};
\end{tikzpicture}
\end{center}

To check compatibility, collapse each complementary pair of nonconstant
events to a vertex. A comparison chart has its two endpoints and one
private vertex for the difference. A clique meeting the latter is in
its chart. After all private differences are removed, each intermediate
vertex has two nonadjacent neighbors, its occurrence and its name.
The remaining cliques lie in single original charts or at isolated name
vertices. Thus every compatible family lies in a chart. Distinct
vertices in a common chart determine that chart uniquely, and the
operations agree on each shared binary algebra. This proves the pBA
axiom even for repeated markings in one chart.

Let a map from $A$ carry each exclusive pair to a compatible pair.
It shortens any $r\le s\le t$ to an order in the image, because
$r\perp\bar t$ and the three images now lie in one Boolean algebra.
Thus the images of $x,v$ satisfy both orders and coincide. The
original comparisons then force the same value for $u,w$. This
gives a realization and determines the map on all added charts.

Conversely, extend a realization by assigning the marked value to all
four bits in each cycle. Every comparison chart now has image in the
binary algebra of either endpoint. Consider two charts used by a
nonconstant witness of exclusivity. If distinct, at least one is a
comparison chart and its image lies in the binary algebra of the
witness. Thus the two events have compatible images. A constant
witness forces a zero event. The universal property of $\T$ gives
the claimed correspondence, which commutes with postcomposition.

Finally, probabilities are nondecreasing around \eqref{eq:wire}.
All four must agree and each difference has weight zero. This is
both necessary and sufficient to extend consistent chart probabilities
uniquely to $A$.
\end{proof}

\begin{lemma}\label{lem:chartpep}
If no name occurs twice within a chart, every state on the input of
Lemma~\ref{lem:encode} satisfies PEP.
\end{lemma}

\begin{proof}
Take an exclusive family and discard its zero weights. A weight of
one leaves no other member by the two-event bound. We can therefore
discard the comparison differences, their complements and the bounds.
Call a bit or its complement a literal. The remaining events are
original chart literals, intermediate literals of $u,w$, and name
literals of $v$.

Group the first two kinds by original chart. In each group replace
$u,w$ by their occurrence $x$, respecting complements. This preserves
weights. We record the possibilities for exclusive pairs.
\begin{enumerate}
\item Within one group the replacements are disjoint in its chart.
\item A pair in different groups must consist of intermediate literals
of the same name with opposite signs.
\item A name literal can have as neighbors only its own complement
and oppositely signed literals of $x,u,w$ at its occurrences.
\end{enumerate}
Indeed a witness private to a comparison uses that chart alone, and
identifying the endpoints preserves disjointness. For a witness in an
original chart all incident comparisons collapse into the same chart.
An intermediate witness uses only the two comparisons on its path
between $x$ and $v$, which collapse to one binary test. Finally, a
name witness has only its own literals and intermediate literals at
the incident comparisons. Opposite sides require opposite signs.
Within one group the latter refer to a single occurrence by hypothesis.

A name literal and its complement have no surviving common neighbor,
since a given name occurs at most once in each chart. Two other
neighbors of a name literal in the same group have identical
positive-weight replacements, and neighbors in different groups
would have the same sign. Thus no triangle uses a name literal.
Nor can a pair across groups have a third neighbor in common.
A third group would require both signs of the same name, and in
either of the two groups the third literal would repeat the local
replacement. Every surviving family of size at least three therefore
lies in one group and has disjoint replacements. The two-event bound
covers all smaller families.
\end{proof}

We can now specify a finite input by giving only charts and the names
of their common terms. The universal algebra after one step may
still be infinite.

\section{A finite presentation forcing matrix positivity}\label{sec:paulipres}

Finitely many subspaces can generate infinitely many events when
one uses all compatibilities inherited from Hilbert space, as in the
examples discussed by Smith \cite{smith}. Here the task is to derive
the joint tests we need from a finite list of relations in an arbitrary
pBA. The key test will be the nonnegativity of a single diagonal
entry of a matrix, read in many different bases.

\subsection{Signs and joint tests}

Let $V=\F_2^3$ with its usual dot product, and index an orthonormal
basis of $\R^8$ by $x\in V$. Put
\[
 X^a e_x=e_{x+a},\qquad Z^b e_x=(-1)^{b\cdot x}e_x,\qquad
 P(a,b)=X^a Z^b .
\]
The labels with $a\cdot b=0$ give real symmetric involutions. Denote
these unsigned matrices by $\mathcal R_0$ and their signed versions
by $\mathcal R=\{\pm P:P\in\mathcal R_0\}$. We call $a$ the shift
and $b$ the phase label. Since
\[
 P(a,b)P(c,d)=(-1)^{b\cdot c}P(a+c,b+d),
\]
the two matrices commute for $a\cdot d+c\cdot b=0$ and anticommute
otherwise. A commuting product belongs to $\mathcal R$.

In this section $[P]$ is an event assigned to a sign $P\in\mathcal R$.
The brackets here denote the positive outcome of a test, as distinct
from the additive classes of Section~\ref{sec:cones}. Write
$[P]_\epsilon=[\epsilon P]$ for $\epsilon=\pm1$ and use juxtaposition
for compatible meets. We impose two families of relations.

\smallskip
\noindent\emph{Products.}
Require $[I]=1$, $[-P]=\neg[P]$, and for commuting $P,Q$ require
\[
 [P]\co[Q],\qquad [PQ]=([P][Q])\vee([-P][-Q]).
\]
On each joint Boolean algebra this is multiplication of signs.

\smallskip
\noindent\emph{Tests on opposite outcomes.}
Suppose $D,P,Q\in\mathcal R$, with $D$ commuting with both $P,Q$
and $P,Q$ anticommuting. Make one three-row matrix of their shifts
and one of their phase labels. When both matrices have rank two over
$\F_2$, require
\begin{equation}\label{eq:masked-paulipres}
 [D][P]_\epsilon\ \co\ [-D][Q]_\delta
 \qquad(\epsilon,\delta=\pm1).
\end{equation}
These events are then disjoint, by joint compatibility with $[D]$.
The concrete projections $[P]=(I+P)/2$ satisfy all these relations.
In an abstract realization we will only have the indicated cases
of \eqref{eq:masked-paulipres} at our disposal.

Let $B$ be the pBA presented by these relations. The construction
of Section~\ref{sec:encode} applies by using joint charts for
commuting products and four-cell partitions for
\eqref{eq:masked-paulipres}. Section~\ref{sec:input} gives the list
explicitly. For a realization in $D$ and a state $\nu$ on $D$ put
$m(P)=2\nu([P])-1$ and set
\begin{equation}\label{eq:pauli-density}
 \rho=\frac18\sum_{P\in\mathcal R_0}m(P)P .
\end{equation}

\begin{theorem}\label{thm:pauli-density}
The image of $\St(B)$ under \eqref{eq:pauli-density} is precisely
\[
 \Dens=\{\rho\in\operatorname{Sym}_8(\R):\rho\succeq0,\ \tr\rho=1\}.
\]
In particular the state image on the specified generators is
nonpolyhedral.
\end{theorem}

The $8+7\cdot4=36$ unsigned signs form a trace-orthogonal basis of
$\operatorname{Sym}_8(\R)$. Indeed a nonzero shift has zero trace,
as does any nonconstant diagonal character, and the squared norm
of each sign is eight. Thus $\tr\rho=1$ and $\tr(\rho P)=m(P)$ for
all signed $P$. For a computational basis vector this already gives
\begin{equation}\label{eq:diag-prob}
 e_x^T\rho e_x=\frac18\sum_{b\in V}(-1)^{b\cdot x}m(Z^b)\ge0 .
\end{equation}
The sum on the right, including the factor $1/8$, is the probability
of the cell $x$ in the joint test of the three coordinate signs.
Indeed the product laws make the diagonal outcomes a character of
$V$, and the character sum selects just this cell.

To obtain the same inequality in other directions, we keep the state
and change the realization. The essential point is to make the
changed events obey the same relations, so that the argument can
be repeated.

\subsection{Changing the signs on each affine plane}

Consider the Walsh transform and a diagonal sign,
\[
 H e_x=8^{-1/2}\sum_{y\in V}(-1)^{x\cdot y}e_y,\qquad
 F e_x=(-1)^{f(x)}e_x .
\]
We will use $f(x)=x_1x_2x_3$, but the construction works for every
$f:V\to\F_2$. Conjugating the labels by $H$ interchanges shift and
phase up to a sign, and conjugating by a translation $X^c$ changes
only signs. Both operations preserve all the relations by relabelling.
For $F$ the conjugated matrix may no longer be a Pauli sign.

If $P$ has shift $a$, put
\[
 \partial_a f(x)=f(x+a)+f(x),\qquad d_a(x)=(-1)^{\partial_a f(x)} .
\]
The function $d_a$ is constant on cosets of $\langle a\rangle$.
It can therefore be read from the diagonal signs $Z^b$ for
$b\cdot a=0$. These signs commute with $P$, and the product laws
index their joint cells by $x$ modulo $\langle a\rangle$, allowing
zero cells. In this joint Boolean algebra let $[P]'$ be the positive
event of the sign $P$ multiplied by $d_a$. In the concrete
realization this is the positive projection of $FPF^T$. Diagonal
events are unchanged, and $[-P]'=\neg[P]'$.

Two observations will allow us to compare the new events.

\smallskip
\noindent\emph{On a plane.}
Fix $l\in V\setminus\{0\}$ and put $R_s=[(-1)^sZ^l]$ for $s=0,1$.
The plane $l\cdot x=s$ has two affine coordinates. Expanding $f$
in these coordinates and extending them to $V$ gives a polynomial
$g_s$ of degree at most two agreeing with $f$ on the plane.
Use the same $g_s$ for every shift perpendicular to $l$. Conjugation
by the diagonal sign $(-1)^{g_s}$ takes $P$ to a signed Pauli $P_s$
with the same shift, since $\partial_a g_s$ is affine. For
$a\cdot l=0$, $[P]'$ is compatible with $R_s$ and
\begin{equation}\label{eq:paulipres-slice}
 R_s[P]'=R_s[P_s].
\end{equation}
Indeed $x,x+a$ lie on the same plane, so the two derivatives agree
there. This calculation takes place in the joint algebra used to
define $[P]'$. We may also replace $P_s$ by $(-1)^s Z^l P_s$,
because the extra sign is positive on $R_s$. This adds $l$ to the
phase row without changing commutation with any sign whose shift is
perpendicular to $l$.

\smallskip
\noindent\emph{Across the two planes.}
Let $U,W$ have independent shifts $a,c$ in $l^\perp$. Then
$R_s[U]$ and $R_{1-s}[W]$ are compatible. For commuting signs this
follows from a joint test. Otherwise the triple $(Z^l,U,W)$ has
shift rank two. Modulo $\langle l\rangle$ a phase $b$ is specified
by $(b\cdot a,b\cdot c)$. The two phase rows of $U,W$ in these
coordinates have zero diagonal, with exactly one nonzero off-diagonal
entry by anticommutation. Their rank modulo $l$ is one. Including
the row $l$ gives phase rank two, so \eqref{eq:masked-paulipres}
applies.

\begin{lemma}\label{lem:paulipres-change}
For every Boolean function $f$ on three bits, the events $[P]'$
satisfy the full presentation in any realization.
\end{lemma}

\begin{proof}
First consider commuting $P,Q$ with shifts $a,c$. Choose $l\ne0$
perpendicular to both. On each plane conjugation by the same
quadratic sign preserves commutation and takes $PQ$ to $P_sQ_s$.
For different planes the preceding observation gives compatibility
of the restricted events if the shifts are independent. For dependent
shifts the representatives themselves commute. Indeed conjugation
by $(-1)^{g_s}$ changes the phase row of shift $a$ by $L_s a$,
where $L_s$ is the matrix of the alternating polar form of $g_s$.
The change in the commutation exponent between planes is
\[
 c\cdot L_s a+a\cdot L_t c,
\]
zero when either shift vanishes or the two coincide. Also the two
restrictions of each individual sign are compatible, by
\eqref{eq:paulipres-slice}. Thus all four restricted events lie in
one Boolean algebra with the plane events. Rejoining the two planes
proves compatibility and the product law for $[P]',[Q]'$.

Now take a required triple $D,P,Q$ in \eqref{eq:masked-paulipres}.
We may arrange that the shifts of $P,Q$ are independent. Replacing
$P$ by $DP$ leaves its sign on $[D]'$ unchanged by the product
law just proved. Replacing $Q$ by $DQ$ reverses its sign on $[-D]'$,
which we absorb in the choice of outcome. Both row operations preserve
the ranks and commutation conditions. If the shifts of $P,Q$ were
dependent, at least one would be nonzero by anticommutation, and the
shift of $D$ would lie outside their span by the rank condition.
Adding it to the zero row or to one of two equal rows suffices.

Choose $l\ne0$ perpendicular to all three shifts. On one plane take
$D_s,P_s,Q_s$ from the same quadratic sign. Their phase rows modulo
$l$ have rank one or two, since $P_s,Q_s$ anticommute. Choose lifts
with total rank two. For quotient rank two a linear section of the
quotient map suffices. For rank one keep a nonzero lifted row and
add $l$ to a different row of the section. The freedom following
\eqref{eq:paulipres-slice} realizes these choices with the required
signs. The original relation \eqref{eq:masked-paulipres} now applies
to the representatives. Both resulting events are compatible with
$R_s$, so cutting by $R_s$ gives the required compatibility on that
plane.

For $s\ne t$ the two restrictions to compare are
\[
 (R_s[D_s])(R_s[P_s]_\epsilon),\qquad
 (R_t[-D_t])(R_t[Q_t]_\delta).
\]
Each factor on the left is compatible with each on the right.
The shifts for $P_s,Q_t$ are independent. Every other pair comes
from commuting labels, so either the independent-shift argument or
the vanishing exponent calculation applies. Adding $l$ to any phase
row leaves that calculation unchanged. The pBA axiom gives a joint
Boolean algebra for the four factors, hence compatibility across
planes. Finally the two restrictions of each desired event are
compatible with each other by the product case for $D,P$ and $D,Q$
and compatibility with the plane tests. All four restrictions can
therefore be rejoined in a common Boolean algebra. This proves the
second family of relations.
\end{proof}

\subsection{From diagonal probabilities to all quadratic forms}

\begin{proof}[Proof of Theorem~\ref{thm:pauli-density}]
Expand $d_a$ in characters of $V/\langle a\rangle$,
\[
 d_a(x)=\sum_{b\cdot a=0}\lambda_b(-1)^{b\cdot x}.
\]
Finite additivity on the very algebra defining $[P]'$ gives
\[
 2\nu([P]')-1=\sum_{b\cdot a=0}\lambda_b m(PZ^b)
             =\tr(\rho FPF^T).
\]
The last equality uses $FPF^T=P\operatorname{diag}(d_a)$.
The corresponding formulas for $H,X^c$ follow by relabelling.
Thus each change by a matrix $T$ replaces $\rho$ by $T^T\rho T$.
By Lemma~\ref{lem:paulipres-change} we can make successive changes
with the same state. For every word $U$ in $H,F,X^c$, with factors
in the order of the changes, \eqref{eq:diag-prob} gives
\[
 (Ue_x)^T\rho(Ue_x)\ge0.
\]

It suffices to show that these vectors are dense in the real unit
sphere. Now use $f(x)=x_1x_2x_3$ and write $S_v=I-2vv^T$ for a
unit vector $v$. Then $F=S_{e_{111}}$. Translations give every
$S_{e_x}$ by conjugation, and conjugating $S_{e_0}$ by $H$ gives
$S_w$ for $w=8^{-1/2}\sum_x e_x$. The product $S_{e_x}S_w$ rotates
their plane through twice the angle $\theta$ between $e_x$ and $w$,
up to orientation. Since
\[
 2\cos(2\theta)=4\langle e_x,w\rangle^2-2=-3/2
\]
is not an algebraic integer, $e^{2i\theta}$ cannot be a root of
unity. Powers of the rotation are therefore dense in the rotations
of that plane.

In particular the closure of the group of words contains
$\exp(t(e_xw^T-we_x^T))$ for all real $t$ and every $x$.
The matrix product formula
$\exp(A+B)=\lim_{n\to\infty}(\exp(A/n)\exp(B/n))^n$
lets us replace $e_x$ by any real linear combination $v$ of the
basis vectors. For unit $v\perp w$ this rotates $w=He_0$ through
its entire great circle with $v$. These circles cover the sphere.
Continuity now gives $v^T\rho v\ge0$ for every $v$.

Conversely, for $\rho\in\Dens$ pull the state $E\mapsto\tr(\rho E)$
back along the concrete realization of $B$. Trace orthogonality
recovers $\rho$ in \eqref{eq:pauli-density}. Every rank-one density
matrix is extreme, since positivity forces each term of a nontrivial
convex decomposition to vanish on its kernel. Hence the compact image
has infinitely many extreme points. It cannot be polyhedral, nor can
the generator image that maps linearly to it in expectation coordinates.
\end{proof}

\section{Two decompositions of a moving plane}\label{sec:shift}

Suppose two orthonormal bases of a plane give two decompositions
of the \emph{same event} in $B$. Disjointness from the first pair
gives disjointness from the plane, and at the next free step from
the second pair. We shall arrange that one ray of the second pair
starts the same argument on a new plane. Equality of projections
in a particular representation would not suffice here. We need
the equality in the presentation itself.

Index the computational vectors $e_x$ by $0,\ldots,7$ in binary.
Write $u_1,\ldots,u_8$ for them in the order $(0,4,5,6,7,1,2,3)$.
The starting vectors are
\[
 \begin{aligned}
 a_0&=u_1, & b_0&=u_2,\\
 c_0&=\frac{-u_1-u_2-u_3+u_4-u_5+u_6+u_7+u_8}{2\sqrt2},
 & d_0&=\frac{u_2+u_3+u_4+u_5}{2}.
 \end{aligned}
\]
We will send $a_0,d_0$ to the two bisectors of $a_0,b_0$ while
sending $b_0$ to $c_0$ and $c_0$ to $d_0$. These intervening shifts
determine which planes can be reached at each step.

\subsection{Transport of stabilizer events}

For a real unit vector $v$ let $G(v)=\{P\in\mathcal R:Pv=v\}$.
Two signs fixing $v$ cannot anticommute. Thus $G(v)$ is a commuting
group of involutions and excludes $-I$. The group average projects onto
the common fixed space. Only $I$ contributes to the trace, so the
dimension of this space is $8/|G(v)|$. In particular $|G(v)|\le8$.
At equality call $\R v$ a \emph{stabilizer ray} and put
\[
                  E(v)=\bigwedge_{P\in G(v)}[P]\quad\text{in } B.
\]
The product relations give the same meet over any generating set.
On each cell of the joint Boolean algebra the signs form a character
of $G(v)$. Their average is one just on the cell of the trivial
character and zero elsewhere. For a state $\nu$ of $B$ with
matrix $\rho$ from \eqref{eq:pauli-density} we obtain
\begin{equation}\label{eq:shiftprob}
 \nu(E(v))=\frac18\sum_{P\in G(v)}m(P)
 =\tr\left(\rho\,\frac18\sum_{P\in G(v)}P\right)=v^T\rho v .
\end{equation}

Take a unit vector of constant absolute value on its affine support
$x_0+U$, with signs $(-1)^{q(x)}$ where $\deg q\le2$ on this support.
Extend $q$ to $V$ by extending affine coordinates and write $J$ for
the diagonal matrix of its signs. The vector is fixed by
$(-1)^{b\cdot x_0}Z^b$ for $b\in U^\perp$ and by $JX^uJ^T$ for
$u\in U$. The latter are signed Paulis since the derivatives of $q$
are affine. Products of the two families give
$|U^\perp||U|=8$ different signs. This applies to all four starting
vectors. In particular $d_0$ has plane support and $c_0$ has an even
number of negative entries. The cubic coefficient of a Boolean
function on three bits is the sum of its eight values modulo two.

For $T=H$ or any diagonal sign on three bits, the change of
realization in Section~\ref{sec:paulipres} gives an endomorphism
$\Phi_T$ of $B$. It is an involution. Indeed $H$ relabels twice by
the identity. A diagonal change fixes all diagonal events, so a
second application multiplies the sign of shift $a$ by the same
$d_a$ in the same Boolean algebra. To a word $TS$ we associate
$\Phi_T\circ\Phi_S$, with $S$ acting first. The expectation
calculation there gives
\[
          \rho(\nu\circ\Phi_T)=T^T\rho(\nu)T
\]
for each letter, and hence for the word in this order.

For $H$ and for a diagonal sign of degree at most two,
$\Phi_T([P])=[TPT^T]$ by relabelling and the affine derivative
formula, respectively. Conjugation carries $G(v)$ onto $G(Tv)$,
so $\Phi_T(E(v))=E(Tv)$. We shall need this last identity also
for one sign of degree three.

Suppose the support of $v$ lies in the affine plane $l\cdot x=s$
with $l\ne0$. Then $(-1)^sZ^l\in G(v)$, and the shift of each
$P\in G(v)$ preserves the support, hence is annihilated by $l$.
For any diagonal sign $T$ choose a quadratic diagonal sign $J$
agreeing with $T$ on this plane. By \eqref{eq:paulipres-slice},
\[
 R_s\Phi_T([P])=R_s[JPJ^T]\qquad(P\in G(v)).
\]
On each side the unrestricted family is compatible and contains
$R_s$. Thus restriction does not change either full meet. Taking
these meets gives $\Phi_T(E(v))=E(Jv)=E(Tv)$.

\subsection{A word in diagonal signs and the Walsh transform}

Write $J_m$ for the diagonal sign that negates $e_x$ just when the
$x$th bit of $m$ is one, counting from zero. Apply the gates
\[
 J_3,\ H,\ J_9,\ H,\ J_{96},\ H,\ J_{24},\ H,\ J_1,\ H,\ J_{80}
\]
in the order displayed. Denote their matrix product by $Q$ and
their composite automorphism by $\Phi$. Only $J_1$ has odd weight.
Immediately before that gate the images of $a_0,b_0,c_0,d_0$ in
computational order are, respectively,
\[
 \frac{(-1,1,1,1,0,0,0,0)}2,\qquad
 \frac{(0,0,0,0,1,-1,-1,-1)}2,
\]
\[
 \frac{(0,-1,0,0,0,1,0,0)}{\sqrt2},\qquad
 \frac{(0,0,0,0,-1,-1,-1,-1)}2 .
\]
Each support lies in an affine plane, so the transport identity holds
throughout the word for these four events. Multiplying the gates in
the ordered $u$ basis gives
\[
 \sqrt8\,Q=\begin{pmatrix}
  2&-1&-1&-1&-1&0&0&0\\
 -2&-1&-1&-1&-1&0&0&0\\
 0&-1&-1&1&1&2&0&0\\
 0&1&-1&1&-1&0&2&0\\
 0&-1&1&1&-1&0&0&2\\
 0&1&1&-1&-1&2&0&0\\
 0&1&-1&1&-1&0&-2&0\\
 0&1&-1&-1&1&0&0&2
 \end{pmatrix}.
\]
In particular
\[
 (Qa_0,Qb_0,Qc_0,Qd_0)
 =\left(\frac{a_0-b_0}{\sqrt2},c_0,d_0,-\frac{a_0+b_0}{\sqrt2}\right).
\]

\begin{lemma}\label{lem:shift}
For $n\in\Z$ let $(a_n,b_n,c_n,d_n)$ be the images of the starting
vectors under $Q^n$. They satisfy
\[
 (a_{n+1},b_{n+1},c_{n+1},d_{n+1})
 =\left(\frac{a_n-b_n}{\sqrt2},c_n,d_n,-\frac{a_n+b_n}{\sqrt2}\right).
\]
There are events $A_n,B_n,C_n,D_n,L_n$ in $B$ with
$C_n=B_{n+1}$, $D_n=B_{n+2}$ and
\[
              L_n=A_n\vee B_n=A_{n+1}\vee B_{n+3}.
\]
Each join is of two disjoint events. For every state of $B$,
\[
 \begin{aligned}
 \nu(A_n)&=a_n^T\rho a_n,& \nu(B_n)&=b_n^T\rho b_n,\\
 \nu(C_n)&=c_n^T\rho c_n,& \nu(D_n)&=d_n^T\rho d_n .
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Apply $Q^n$ to the four vector identities. For the events put
$(A_0,B_0,C_0,D_0)=(E(a_0),E(b_0),E(c_0),E(d_0))$ and apply
$\Phi^n$ to define the other terms. The transport through one word gives
\[
 \begin{aligned}
 A_1&=E((a_0-b_0)/\sqrt2),& B_1&=C_0,\\
 D_1&=E(-(a_0+b_0)/\sqrt2),& C_1&=D_0 .
 \end{aligned}
\]
In particular $B_3=D_1$. Consider $L_0=[Z^1][Z^2]$, with the same
binary indexing. Splitting by $Z^4$ gives $A_0,B_0$. Splitting
instead by $X^4$ gives $A_1,B_3$ in order of negative and positive
outcomes. In each case the three signed stabilizers generate the
group defining the cell. Applying $\Phi^n$ yields both decompositions
of $L_n=\Phi^n(L_0)$.

For the probabilities apply \eqref{eq:shiftprob} at the starting
vectors to the state $\nu\circ\Phi^n$. Its matrix is
$(Q^n)^T\rho Q^n$, using the reversed word for negative $n$.
This imposes no stabilizer condition on the later rays.
\end{proof}

\section{A finite input and models for its extensions}\label{sec:input}

Adjoin an event $e$ disjoint from the four starting rays. The two
decompositions of Lemma~\ref{lem:shift} will force an increasing
list of disjointness relations. There is a difficulty in showing
that a relation really appears for the first time at a given step.
The free extension acts on \emph{all} exclusive pairs, including
pairs far outside this list. To control the other consequences we
construct a model at each step in which every probability allowed
by the list is attained.

\begin{theorem}\label{th:cycle}
There is a pBA $A_{\rm cyc}$ with $43\,980$ events and at most
eight atoms per block such that every state satisfies PEP and
\[
 K^{j+1}(A_{\rm cyc})\subsetneq K^j(A_{\rm cyc})\qquad (j\ge0).
\]
The intersection is nonempty. Every positive-stage image projects
affinely onto $\Dens$ and is nonpolyhedral.
\end{theorem}

Write $A=A_{\rm cyc}$ through Section~\ref{sec:limits}. The
comparison cycles of Section~\ref{sec:encode} allow us to prescribe
$\T A$ directly. Later we will use the same models for an input in
which all original events stay distinct.

\subsection{The charts defining the input}

Give each of the $35$ nonscalar unsigned Pauli labels a name.
A negative sign on a label denotes the complementary event. Apply
Lemma~\ref{lem:encode} to the following four lists.
\begin{enumerate}
\item For distinct commuting nonscalar unsigned labels $P,Q$ use
one chart for the unordered triple $\{P,Q,|PQ|\}$, where the bars
discard the overall sign. The four atoms give the possible values
of $P,Q$. Their product and the matrix phase determine the value of
$|PQ|$. Mark the three positive events and give each atom a new
name. Choosing a different pair of generators merely permutes the
description of these four assignments.
\item For a triple $D,P,Q$ of nonscalar unsigned labels as in
\eqref{eq:masked-paulipres} and $\sigma=\pm1$ use the four atoms
\[
 [\sigma D][P],\quad [\sigma D][-P],\quad
 [-\sigma D][Q],\quad [-\sigma D][-Q].
\]
Mark them by the cell names from the first list. Use one chart per
unordered set of four names. Each pair splits one side of the test
$[\sigma D]$. The required cross compatibilities put the two pairs
in a single Boolean algebra. Conversely such a chart enforces the
cross compatibilities. A scalar $D$ would give a zero side, and
anticommutation precludes scalar $P,Q$ or either being $\pm D$.
\item For each of $a_0,b_0,c_0,d_0$ take an eight-atom chart
indexed by the characters of its stabilizer group. Mark the seven
nonidentity sign events, respecting their signs, and give the
trivial character atom a new name for the ray.
\item Use a single further name $e$. For each starting ray take a
three-atom chart with two atoms marked by $e$ and the name of the ray.
\end{enumerate}
In the second list the two pairs use different commuting triples
since $P,Q$ anticommute. In the third, the seven labels are distinct
even up to sign since $-I$ is absent. Thus no chart repeats a name,
and Lemma~\ref{lem:chartpep} gives PEP for every state of $A$.

The first list enforces all the sign product laws. The cases of
scalar or repeated labels are identities and complements handle the
other signs. In a realization of those laws the group charts have
unique interpretations by the joint sign cells, allowing zero
cells. The second list supplies exactly the remaining relations of
$B$. It follows that $\mathcal F_1=\T A$ presents $B$ with $e$
adjoined disjoint from $A_0,B_0,C_0,D_0$. We use the canonical map
$B\to\mathcal F_1$ to interpret the orbit events there and at later
stages. The automorphism $\Phi$ is needed only on $B$.

\paragraph{Counting the charts.}
Each nonscalar unsigned label $D$ lies in nine commuting triples.
For each such triple select one of its two other labels $P$ modulo
$P\mapsto |DP|$. Count the possible second triples through $D$ for
which the representative $Q$ satisfies \eqref{eq:masked-paulipres}
with $D,P$. Adding the row of $D$ preserves both ranks and the
commutation tests, so the choice of representative does not affect
the count. Here are the two cases up to changes of binary coordinates.
Each pair is a shift and a phase, both indexed by the integers $0$ through $7$.
\[
\begin{array}{c|l|l}
 D & \text{representatives }P & \text{counts in this order}\\ \hline
 (0,1)& (0,2),(0,4),(0,6),(2,0),(2,4),&
        0,0,0,2,2,\\
 & (4,0),(4,2),(6,0),(6,6)&2,2,2,2\\[2pt]
 (1,2)& (0,2),(0,4),(0,6),(2,1),(2,5),&
        4,2,2,1,1,\\
 & (4,0),(4,2),(6,1),(6,7)&2,2,1,1
\end{array}
\]
Indeed, apply an invertible linear change to shifts and the inverse
transpose to phases, or interchange shifts and phases. The $14$
labels with one zero component reduce to $(0,1)$, the other $21$
to $(1,2)$. In each row the representatives are the smaller of
the two choices in lexicographic order. One obtains them by requiring
$a\cdot b=0$ and $a\cdot d+c\cdot b=0$ for $P=(a,b)$ and $D=(c,d)$,
omitting $0,D$. The last column counts anticommuting choices in the
same list with both ranks two. The first list of charts therefore
has $35\cdot9/3=105$ members. In the second list assign the first
triple to the positive side of $D$ and the second to the negative
side. The two triples are recovered from the cell names and intersect
in the unique label $D$, so each ordered choice counts once. This
gives $14\cdot12+21\cdot16=504$ charts.
\[
\begin{array}{lrrr}
\toprule
 &\text{Charts}&\text{New names}&\text{Occurrences}\\
\midrule
\text{Commuting triples}&105&35+420&735\\
\text{Masked partitions}&504&0&2016\\
\text{Stabilizer groups}&4&4&32\\
\text{Disjointness from }e&4&1&8\\
\midrule
\text{Total}&617&460&2791\\
\bottomrule
\end{array}
\]
Each occurrence adds two intermediate tests and four private
differences, each with its complement. This gives
\[
 |A|=2+609\cdot14+4\cdot254+4\cdot6+460\cdot2+2791\cdot12=43\,980.
\]
The charts above and the comparison charts give
$617+4\cdot2791=11\,781$ maximal blocks.

\subsection{The original probabilities in matrix coordinates}

For a state extending to $\mathcal F_1$ read $\rho$ from the named
signs by \eqref{eq:pauli-density} and put $p=\nu(e)$, using the name
event for $e$. By Theorem~\ref{thm:pauli-density}, $\rho\in\Dens$.
All original probabilities are affine functions of these coordinates.
In the first list the four cell weights are
\[
 \frac{1+\epsilon m(P)+\delta m(Q)+\epsilon\delta m(PQ)}4,
 \qquad \epsilon,\delta\in\{1,-1\}.
\]
The second list uses just these cells. In a stabilizer chart the
weight of a character $\chi$ is
$\frac18\sum_{P\in G(v)}\chi(P)m(P)$ by character orthogonality.
In the last list two weights determine the third, and the comparison
charts leave no further choice by Lemma~\ref{lem:encode}.

For any $\rho\in\Dens$ the first three lists have these weights in
the concrete trace realization. Hence for such a matrix the assignments
define a state $\nu_{\rho,p}$ of $A$ exactly when
\[
       0\le p\le 1-\max_{v\in\{a_0,b_0,c_0,d_0\}}v^T\rho v.
\]
We must find the upper bound on $p$ at each subsequent step.

\subsection{Dyadic projections on the orbit planes}\label{sec:orbit-geometry}

We need a projection algebra in which each plane has only the two
splittings just exhibited. For this purpose let $R=\Z[1/2]$ and let
$\mathcal D$ consist of the orthogonal projections on $\R^8$ with
entries in $R$ in the $u$ basis. Compatibility is commutation.
Boolean operations on commuting projections preserve dyadic entries,
and the usual order on projections shows that $\mathcal D$ has LEP.
The positive projections of the Pauli signs realize $B$ in $\mathcal D$.
Under this map the orbit events give their geometric projections by
the gate formulas.

Put $W=\operatorname{span}\{a_0,b_0,c_0,d_0\}$ and
$U_i=\operatorname{span}\{a_i,b_i\}$. Denote the orthogonal projection
onto $U$ by $P_U$ and that onto the line of a nonzero $v$ by $P_v$.
For $n\ge0$ define
\begin{equation}\label{eq:orbit-H}
 \begin{aligned}
 I_n={}&\{0\}\cup\{P_{a_i}:-n\le i\le n\}
        \cup\{P_{b_i}:-n\le i\le n+2\}\\
      &{}\cup\{P_{U_i}:-n-1\le i\le n\},\\
 H_n={}&I_n\cup\{I-P:P\in I_n\}.
 \end{aligned}
\end{equation}
The asymmetry in the indices comes from $C_0=B_1$ and $D_0=B_2$.
The initial set $I_0$ contains the four rays and the two planes
they form in orthogonal pairs.

\begin{lemma}\label{lem:orbitgeometry}
The rays of the $a_i,b_i$ are all distinct, as are the planes $U_i$.
Each $H_n$ is a sub-pBA of $\mathcal D$ with inherited compatibility
and has a character vanishing on $I_n$. All dyadic subprojections of
elements of $I_n$ belong to $I_{n+1}$. Adjoining these subprojections
to $H_n$ and closing under inherited Boolean operations gives
exactly $H_{n+1}$.
\end{lemma}
\begin{proof}
\emph{A rank restriction.}
Any projection in $\mathcal D$ with range in $W$ has rank at most
two. To see this, form $L$ with columns $a_0,b_0,2\sqrt2 c_0,2d_0$.
The minor on rows $1,2,3,6$ is a unit, so $W\cap R^8=LR^4$. The form
\[
 L^tL=\begin{pmatrix}
 1&0&-1&0\\
 0&1&-1&1\\
 -1&-1&8&-2\\
 0&1&-2&4
 \end{pmatrix}
\]
has determinant $17$ and leading minor of order three equal to $6$.
Modulo $17$ the quotient by its radical is therefore three-dimensional
with nonsquare determinant, since $6$ is a nonsquare modulo $17$.

For such a projection $P$, take bases of $PR^8$ and $(I-P)R^8$,
which are free over the principal ideal domain $R$. Together they
form a basis of $R^8$ with block diagonal Gram matrix. The two Gram
determinants are positive units, hence powers of two. Both reduce
to nonzero squares since $6^2\equiv2\pmod{17}$. Express the basis
of $PR^8$ in the columns of $L$ and reduce modulo $17$. Its Gram
matrix is nonsingular, so the resulting subspace injects isometrically
into the three-dimensional quotient. Equality of dimensions would
contradict the determinant square classes.

\smallskip\noindent
\emph{Incidences among the rays.}
The isometry $Q$ preserves $W$. For the column of vectors
$(a_i,b_i,\sqrt2 c_i,d_i)^T$ the step to time $i+1$ is multiplication by
\[
 M=\frac1{\sqrt2}
 \begin{pmatrix}
 1&-1&0&0\\
 0&0&1&0\\
 0&0&0&2\\
 -1&-1&0&0
 \end{pmatrix}.
\]
Since $\sqrt2 M$ has determinant of absolute value four, it is
invertible over $R$. Thus $2^{i/2}a_i,2^{i/2}b_i\in R^8$ for every
integer $i$, and all projections in \eqref{eq:orbit-H} are dyadic.

By shifting both indices and exchanging the vectors it suffices
to study, for $X,Y\in\{a,b\}$ and $\epsilon=0,1$,
\[
 h_j=h_j(XY,\epsilon)
   =(\sqrt2)^\epsilon\langle X_0,Y_{2j+\epsilon}\rangle,\qquad j\ge0 .
\]
The characteristic polynomial of $M^2$ is
$(t-1)^2(t^2+3t/2+1)$. Since $M$ represents the action on a basis
of $W$ up to transpose, it is diagonalizable over $\CC$. Removing
the repeated factor gives the recurrence
\[
                 h_{j+3}=-h_{j+2}/2+h_{j+1}/2+h_j.
\]
The first three terms from the four starting vectors are
\[
\begin{array}{c|rrr|rrr}
 &\multicolumn{3}{c|}{\epsilon=0}&\multicolumn{3}{c}{\epsilon=1}\\
 XY&h_0&h_1&h_2&h_0&h_1&h_2\\ \hline
 aa&1&3/4&7/8&1&3/4&9/8\\
 ab&0&0&-1/4&-1/2&-1&-3/4\\
 ba&0&-1/4&1/8&-1&-3/4&-5/8\\
 bb&1&1/2&3/4&-1/2&-1&-1/4
\end{array}
\]
Let $v_2$ be the exponent of two, with $v_2(0)=+\infty$. In every
triple the last term has strictly smallest valuation. The term
$-h_2/2$ therefore determines the valuation of $h_3$. Repeating gives
\[
              v_2(h_j)=v_2(h_2)-(j-2)\qquad(j\ge2).
\]
Thus all zeros occur in the table. Coincidence of rays would require
$h_j=\pm1$ for even offsets or $\pm\sqrt2$ for odd offsets. The
table and valuation rule exclude every nontrivial coincidence.
The only orthogonal pairs are $\{a_i,b_i\}$ and $\{a_i,b_{i+2}\}$,
spanning $U_i$ and $U_{i-1}$, respectively.

\smallskip\noindent
\emph{The two splittings.}
A dyadic rank-one projection into $U_i$ has dyadic entries in
the orthonormal basis $a_i,b_i$ by the common scale $2^{i/2}$.
Writing its first row as $(p,q)$ gives
$(2p-1)^2+(2q)^2=1$. The only dyadic points on the unit circle
are the four signed coordinate vectors. Otherwise, clearing the
least power of two would give a sum of two squares divisible by
four with at least one odd summand. The four available rays are
therefore $a_i,b_i$ and the bisectors $a_{i+1},b_{i+3}=d_{i+1}$.
The indices of these four rays distinguish the planes.

For commuting projections with range in $W$, the join also has
range there and is dyadic. The rank restriction rules out two
distinct commuting planes and forces a commuting ray and plane to
be nested. Distinct commuting rays are orthogonal, and the plane
they span is listed whenever both rays are listed. On $U_{-n-1}$
only the bisectors occur in $I_n$, on $U_n$ only the original pair,
and on every intervening plane both pairs. Consequently $I_n$ is
closed under compatible joins, meets and relative differences.
This gives Boolean closure of $H_n$ and the character zero on $I_n$
and one on its complements.

Taking subprojections adds just the four missing rays
$a_{-n-1},b_{-n-1},a_{n+1},b_{n+3}$ at the ends.
Joining $a_{-n-1}$ with $b_{-n+1}$ and $a_{n+1}$ with $b_{n+1}$
gives $U_{-n-2}$ and $U_{n+1}$. These additions and their complements
exhaust $H_{n+1}$, already shown to be closed.
\end{proof}

\subsection{A model for each stage}

The character $\chi_n$ of $H_n$ vanishing on $I_n$ allows a
particularly simple construction. On the product $H_n\times\two$
the event $e_*=(0,1)$ is disjoint from every $(h,0)$. We want this
disjointness for $h\in I_n$ while retaining the trace state on the
whole of $\mathcal D$. Paste $\mathcal D$ and $H_n\times\two$ along
the graph of the character, identifying
\begin{equation}\label{eq:paste}
                 h\in\mathcal D\quad\text{with}\quad
                       (h,\chi_n(h)).
\end{equation}
Here $h$ runs through $H_n$. Let $Y_n$ be the union with this identification and with
compatibilities only from the two sides. The overlap inherits
the same operations and compatibility from both, and every
compatible family lies on one side. Thus $Y_n$ is a pBA.
Each side has LEP since $H_n$ inherits compatibility from
$\mathcal D$. As $\chi_{n+1}$ restricts to $\chi_n$, the inclusions
on the two sides induce a morphism $Y_n\to Y_{n+1}$ fixing $e_*$.

\begin{lemma}\label{lem:model}
Each $Y_n\to Y_{n+1}$ makes the exclusive pairs of $Y_n$ compatible.
For $\rho\in\Dens$, the state $h\mapsto\tr(\rho h)$ on $\mathcal D$
extends to $Y_n$ with value $p$ at $e_*$ exactly when
\begin{equation}\label{eq:cap}
               0\le p\le 1-\max_{h\in I_n}\tr(\rho h).
\end{equation}
\end{lemma}
\begin{proof}
A witness using just one side gives compatibility there by LEP.
A witness using both sides belongs to the overlap. After exchanging
the two events if necessary, write $x\le t$ in $\mathcal D$ and
$y\le\bar t$ in $H_n\times\two$. If $t\in I_n$,
Lemma~\ref{lem:orbitgeometry} puts $x$ in $I_{n+1}$. Its image
is now $(x,0)$ on the enlarged product side, where both comparisons
hold. Otherwise $\bar t\in I_n$ and $y=(h,0)$ for $h\le\bar t$.
Then $\chi_n(h)=0$, so $y$ already belongs to the overlap and the
two comparisons hold in $\mathcal D$.

Disjointness of $e_*$ from $I_n$ gives \eqref{eq:cap}. For sufficiency
we must keep the weight $\tr(\rho h)$ on $(h,\chi_n(h))$ while
assigning mass $p$ to $(0,1)$. Since $(h,1)=(h,0)\vee e_*$
disjointly, the only possible formula on the product is
\[
            (h,i)\longmapsto\tr(\rho h)+p\big(i-\chi_n(h)\big).
\]
This functional agrees on the overlap, is normalized and is additive
on disjoint pairs. If $\chi_n(h)=0$ it is nonnegative immediately.
If $\chi_n(h)=1$, apply \eqref{eq:cap} to $I-h\in I_n$ to obtain
$\tr(\rho h)\ge p$. This proves sufficiency.
\end{proof}

\section{The exact bound at each finite step}\label{sec:exactimage}

In $Y_n$ the upper bound on the probability of $e_*$ comes from
the projections in $I_n$. We now show that the very same bound holds
in $\mathcal F_{n+1}$. The shift by one occurs because it takes a
first step to obtain the presentation of $B$ with the four initial
disjointness relations.

\begin{theorem}\label{th:exactimage}
For each $n\ge0$ the map $(\rho,p)\mapsto\nu_{\rho,p}$ is an
affine homeomorphism onto $K^{n+1}(A)$ from the set
\begin{equation}\label{eq:exact}
 \left\{(\rho,p):\rho\in\Dens,\quad
       0\le p\le 1-\max_{h\in I_n}\tr(\rho h)\right\}.
\end{equation}
At $n=0$ the maximum is over the two planes $U_{-1},U_0$ and the
additional ray $b_1$. For $n\ge1$ it suffices to take the planes
$U_{-n-1},\ldots,U_n$.
\end{theorem}
\begin{proof}
\emph{Necessity.}
Write $e$ also for the successive images of the name event.
In $\mathcal F_{n+1}$ it is disjoint from every term in the list
\[
 A_i\ (-n\le i\le n),\qquad
 B_i\ (-n\le i\le n+2),\qquad
 L_i\ (-n-1\le i\le n).
\]
Indeed at $n=0$ the ray terms are the four initial events since
$B_1=C_0$ and $B_2=D_0$. By Lemma~\ref{lem:shift},
\[
                 L_{-1}=A_0\vee B_2,\qquad L_0=A_0\vee B_0 .
\]
For each join, the two summands and $e$ are pairwise compatible.
The conclusion follows in their joint Boolean algebra.

Suppose the list has been obtained at $n$. Each subevent of a listed
$L_i$ is exclusive to $e$, with witness $L_i$. Use the other splitting
at each end. In $\mathcal F_{n+2}$ it gives disjointness from
\[
                 A_{-n-1},\ B_{-n-1},\ A_{n+1},\ B_{n+3}.
\]
Two of the old rays, $B_{-n+1}$ and $B_{n+1}$, now allow us to form
the new joins disjoint from $e$,
\[
 L_{-n-2}=A_{-n-1}\vee B_{-n+1},\qquad
 L_{n+1}=A_{n+1}\vee B_{n+1}.
\]
This proves the induction. Pulling a state back to $B$ and applying
Lemma~\ref{lem:shift}, the probabilities of the listed terms are
precisely $\tr(\rho h)$ for the nonzero $h\in I_n$. Each is at
most $1-p$.

\smallskip\noindent
\emph{Sufficiency.}
Construct morphisms $\psi_n:\mathcal F_{n+1}\to Y_n$ preserving the
prescribed Pauli realization and sending $e$ to $e_*$. These data
give $\psi_0$ by the presentation, since the four rays lie in
$I_0$. If $\psi_n$ has been constructed, each exclusivity witness
maps to an exclusivity witness in $Y_n$. By Lemma~\ref{lem:model}
the composite with $Y_n\to Y_{n+1}$ makes every such pair compatible.
The one-step universal property therefore gives $\psi_{n+1}$.
Pulling back the state of Lemma~\ref{lem:model} along $\psi_n$
realizes every point in \eqref{eq:exact}. Both coordinate maps are
affine and continuous by the chart formulas in Section~\ref{sec:input}.

Finally, $\tr(\rho P_v)\le\tr(\rho P_U)$ whenever $v\in U$.
At $n=0$ only $b_1$ lies outside the listed planes. For $n\ge1$
the intervals of indices for $b_i\in U_i$ and $b_i\in U_{i-3}$
together cover the required range, and each $a_i$ belongs to $U_i$.
\end{proof}

\subsection{One slope for all the separating states}

To use a new plane to lower the bound on $p$, concentrate the state
on a line in that plane missed by all preceding planes. A generic
line works at each fixed step. There is also a single rational
slope that works at every step.
\begin{lemma}\label{lem:slope}
For every $n\ge0$ the unit vector
\[
                 v=\frac{a_{n+1}+2b_{n+1}}{\sqrt5}
\]
belongs to $U_{n+1}$ and to no range in $I_n$. Its projection has
rational entries.
\end{lemma}
\begin{proof}
Put $w=\sqrt5\,v$ and take $-n-1\le i\le n$. Write the positive
distance $n+1-i=2j+\epsilon$ with $\epsilon=0,1$, and form
\[
 \alpha=(\sqrt2)^\epsilon\langle a_i,w\rangle,\qquad
 \beta=(\sqrt2)^\epsilon\langle b_i,w\rangle .
\]
Both are dyadic by Lemma~\ref{lem:orbitgeometry}. Membership in
$U_i$ would imply $\alpha^2+\beta^2=5\cdot2^\epsilon$. The two
coordinates would then be integers, by the same reduction modulo
four as in the unit circle argument.

At distance one the pair $(0,-2)$ fails the equation. For $j=1$
the table gives $\alpha=3/4$ or $-5/4$. Finally, for $j\ge2$,
\[
 \alpha=h_j(aa,\epsilon)+2h_j(ab,\epsilon).
\]
The summands have valuations $-(j+1)$ and $-(j-1)$ respectively.
Their sum cannot be integral. This excludes every listed plane.
The remaining test at $n=0$ gives $|\langle b_1,v\rangle|^2=4/5$.
Since $2^{(n+1)/2}w$ has dyadic entries, its line has a rational
projection.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cycle}]
The construction in Section~\ref{sec:input} gives the size,
block bound and PEP assertion. For the first loss take
$\rho=P_{U_0}/2$ and $p=1/4$. The initial four ray probabilities
are at most $1/2$, so $\nu_{\rho,p}$ is a state on $A$.
Yet $\tr(\rho P_{U_0})=1$, forcing $p=0$ at the first step.

For $n\ge0$ take $v$ from Lemma~\ref{lem:slope} and set
\[
 \rho=vv^T,\qquad
 p=\tfrac12\left(1-\max_{h\in I_n}\|hv\|^2\right)>0 .
\]
Finiteness of the list gives strict positivity. Theorem~\ref{th:exactimage}
puts the state in $K^{n+1}(A)$, while $\tr(\rho P_{U_{n+1}})=1$
excludes it from $K^{n+2}(A)$.

Setting $p=0$ realizes every $\rho\in\Dens$ in the intersection.
Thus each positive-stage image, including the limit, maps affinely
onto $\Dens$. If any of these bounded images were polyhedral, its
projection would be a polytope, contrary to
Theorem~\ref{thm:pauli-density}. Elimination of finitely many auxiliary
variables from a finite linear system would still give a polyhedron.
\end{proof}

All these witnesses are rational by the dyadic projection formulas
and the chart equations. The two bounds below are for the same
matrix at stages $j$ and $j+1$. At $j=0$ the matrix has rank two.
\[
\begin{array}{rccc}
\toprule
j & \text{Upper bound at } j &p&\text{Upper bound at } j+1\\
\midrule
0&1/2&1/4&0\\
1&1/5&1/10&0\\
8&227/81920&227/163840&0\\
40&159691/671088640&159691/1342177280&0\\
\bottomrule
\end{array}
\]
The accompanying program \texttt{separator.py} computes these data
for any $j\ge0$ and checks the resulting probabilities on all
$11\,781$ blocks.

\section{Sharp inequalities and the limiting image}\label{sec:limits}

The matrix coordinate accounts for two rather different facts about
the images. Even a single supporting inequality of the positive
semidefinite cone may escape every finite additive proof. On the
other hand, the infinitely many plane tests on $p$ reduce in the
limit to two further positive semidefinite conditions.

\subsection{A boundary inequality without an additive certificate}

For an unsigned label $P$ write $x_P$ for its name event in $A$,
taking $x_I=1$. The brackets $[x_P]$ now denote additive classes
in $V_A$ as in Section~\ref{sec:cones}. For a unit vector $v$ put
\[
 g_v=\frac18\sum_{P\in\mathcal R_0}
         (v^TPv)\big(2[x_P]-u_A\big).
\]
In the coordinates of Theorem~\ref{th:exactimage} this is precisely
the test $v^T\rho v\ge0$, with $g_v$ giving its left side.

\begin{proposition}\label{prop:missing}
Let $f:A\to C$ be the canonical map to $\T^j A$ for any $j\ge1$,
or to $X(A)$. If $P_v=vv^T$ does not have dyadic entries, then
\[
                  g_v\in\overline{D_f}\setminus D_f .
\]
In particular for $v=(u_1+2u_2)/\sqrt5$ the vector $40g_v$ is an
integral combination of the original event classes. Its inequality is
valid on the state image at every positive stage. No positive multiple
of this combination is a finite nonnegative sum of events modulo
the additive relations in the target.
\end{proposition}
\begin{proof}
Theorem~\ref{th:exactimage} gives nonnegativity on the entire
state image, so $g_v\in\overline{D_f}$ by Section~\ref{sec:cones}.
To test membership in $D_f$ itself, take the concrete Pauli
realization and put $e=0$. The resulting map $A\to\mathcal D$
factors as $rf$ with $r:C\to\mathcal D$ because $\mathcal D$
has LEP. Disjoint projections add under joins, so
\[
             V_C\longrightarrow\operatorname{Sym}_8(\R),
                    \qquad [y]\longmapsto r(y)
\]
is linear. Composing with $V(f)$ sends $g_v$ to $P_v$ by the
orthogonal Pauli expansion. If $g_v\in D_f$, we would have
\[
                     P_v=\sum_k t_k r(y_k),\qquad t_k>0 .
\]
Testing on $v^\perp$ forces every summand to vanish there.
A nonzero orthogonal projection supported on the line of $v$ is
$P_v$ itself, contradicting the dyadic entries of $r(y_k)$.
For the stated $v$ the first diagonal entry of $P_v$ is $1/5$,
whereas $5v^TPv$ is integral for every Pauli label.
\end{proof}

By \eqref{eq:cone-slack} every $g_v+\varepsilon u_A$ with
$\varepsilon>0$ does admit a finite additive certificate.
No finite fragment of the additive equations and
positivity conditions can imply the exact inequality in
Proposition~\ref{prop:missing}. Otherwise Farkas' lemma would
express it as a nonnegative sum modulo those equations. To apply
the homogeneous form, include the complements of the finitely many
events and let the top coordinate vary. A solution with this
coordinate zero vanishes identically.

\subsection{Six original events suffice}

For $v=(u_1+2u_2)/\sqrt5$ we can display the same quadratic test
using just six probabilities. Write $r_a,r_b$ for the name events
of the two starting rays $a_0,b_0$ and let $\delta=100$ in binary,
so $u_1=e_0$ and $u_2=e_\delta$.

\begin{corollary}\label{cor:six}
Every state on $A$ extending through one step satisfies
\begin{equation}\label{eq:six}
 \nu(r_a)+4\nu(r_b)+\sum_{b\cdot\delta=0}\nu(x_{X^\delta Z^b})\ \ge\ 2.
\end{equation}
This bound is sharp. It has no exact finite additive certificate at
any positive stage or at the reflection. An original PEP state attains
$119/62$ on the left.
\end{corollary}
\begin{proof}
Let $w=u_1+2u_2$ and $v=w/\sqrt5$. The sum of the four characters
indexed by $\delta^\perp$ is four on $\{0,\delta\}$ and zero
elsewhere. Multiplication by the shift yields
\[
 \frac12\sum_{b\cdot\delta=0} X^\delta Z^b
       =2(u_1u_2^T+u_2u_1^T).
\]
Consequently, replacing the events by their projections and the
constant by $2I$, the excess in \eqref{eq:six} becomes
\[
 P_{u_1}+4P_{u_2}+2(u_1u_2^T+u_2u_1^T)=ww^T=5P_v .
\]
The excess on $\nu_{\rho,p}$ is $w^T\rho w\ge0$, with equality
for $\rho=P_{u_3},p=0$ even in the limit. Under the dyadic
realization with $e=0$ the same identity rules out an additive
certificate by the rank-one argument of Proposition~\ref{prop:missing}.

To violate the inequality on $A$ take the trace-one matrix
\[
                    \sigma=\frac{9I-10P_v}{62}.
\]
The eigenvalue along $v$ is $-1/62$. We claim that
$h\mapsto\tr(\sigma h)$ nevertheless gives nonnegative weights on
all original chart atoms in the realization with $e=0$. For rank
at least two use $9\tr h-10v^Thv\ge8$. The only rank-one images
are stabilizer rays. Indeed the first two lists have rank-two cells,
the third has stabilizer atoms, and the last has zero, a stabilizer
ray and its complement. Each comparison chart adds only zero and
the two sides of an existing mark.

A stabilizer cell is the group average weighted by its character.
Only the subgroup of zero shift contributes on the diagonal. By
character orthogonality each nonzero diagonal entry is the subgroup
order divided by eight. Hence the spanning unit vector has constant
absolute value on its support. Its squared overlap with $v$ is at
most $4/5$ for singleton support and at most
$(1+2)^2/(5\cdot2)=9/10$ otherwise. This proves the claim.
The chart weights therefore define a state, with PEP by
Lemma~\ref{lem:chartpep}. In the order $r_a,r_b$ followed by the
four sign events the probabilities are
\[
                   \frac1{62}(7,1,27,27,27,27).
\]
The left side is $119/62$, as claimed.
\end{proof}

\subsection{A finite semidefinite description of the limit}
Return to the second coordinate $p$. Intersecting
\eqref{eq:exact} over $n$ gives the image at the reflection by
Section~\ref{sec:iteration}. Every plane occurs, and the exceptional
ray $b_1$ at $n=0$ is contained in $U_1$. Thus
\[
 K^\infty(A)=\left\{\nu_{\rho,p}:\rho\in\Dens,\quad
   0\le p\le 1-\sup_{i\in\Z}\tr(\rho P_{U_i})\right\}.
\]
The supremum over the orbit can be taken over two circles. Indeed
the characteristic polynomial in Lemma~\ref{lem:orbitgeometry}
shows that $Q^2|_W$ fixes a plane pointwise and rotates its
orthogonal complement in $W$ through an angle $\alpha$ with
$2\cos\alpha=-3/2$. If $\alpha/\pi$ were rational, $2\cos\alpha$
would be a rational algebraic integer. Thus the powers are dense
in the rotations of the moving plane. Denote rotation there through
$t$, extended by the identity on its orthogonal complement in $\R^8$,
by $R_t$. Since $U_{2k+r}=Q^{2k}U_r\subset W$,
\[
 \sup_{i\in\Z}\tr(\rho P_{U_i})=
 \max_{r\in\{0,1\}}\ \max_{0\le t\le2\pi}
            \tr(\rho R_t P_{U_r} R_t^T).
\]
Each entry of $R_t$ is affine in $\cos t,\sin t$. The degree of
the trigonometric polynomial being maximized is therefore at most two.

\begin{corollary}\label{cor:sdp}
In the coordinates $(\rho,p)$ the limiting state image is a linear
projection of a set described by affine equations, $p\ge0$, one
positive semidefinite matrix of order eight and two of order three.
\end{corollary}
\begin{proof}
Impose $\rho\succeq0$, $\tr\rho=1$ and $p\ge0$. For $r=0,1$ put
\[
 q_r(x)=(1+x^2)^2
 \big(1-p-\tr(\rho R_{2\arctan x}P_{U_r}R_{2\arctan x}^T)\big).
\]
The half-angle substitution makes $q_r$ a polynomial of degree at
most four with coefficients affine in $\rho,p$. Nonnegativity
on $\R$ tests the whole circle except the angle $\pi$, which follows
by continuity. With $z=(1,x,x^2)^T$, the required condition is
equivalent to
\[
                     q_r(x)=z^T G_r z,\qquad G_r\succeq0.
\]
Indeed a nonzero nonnegative polynomial has positive leading
coefficient and real zeros of even multiplicity. Taking half the
multiplicity of each real zero and one member of each conjugate
pair of nonreal zeros, with multiplicity, realizes the polynomial
as the squared modulus of a complex polynomial of degree at most
two. The real and imaginary parts give two squares, hence a Gram
matrix. The zero case and the converse are immediate. Matching
five coefficients for each $r$ gives the affine equations.
\end{proof}

\subsection{A formula with no finite universal model}

The first step already has a consequence for propositional formulas
interpreted in pBAs. The algebra $\T A$ is infinite, since the state
space of a finite pBA and every coordinate projection of it are
polytopes. We describe a formula whose meaningful assignments of
value one are represented by this very algebra.

Introduce a variable $x_a$ for each $a\in A$. Form a conjunction
$\varphi$ of the equations for the bounds, complements and all
defined meets and joins of $A$, writing equality as Boolean
equivalence and using $\neg\top$ for the bottom constant.
For every exclusive pair $a,b$ include also the clause
\[
         t\vee\neg t,\qquad t=x_a\wedge x_b .
\]
Meaningfulness of the clause imposes exactly the required
compatibility. A meaningful equivalence has value one precisely
when its two arguments agree. In a meaningful conjunction of value
one, each conjunct has value one by descent through its binary
meets. Conversely, conjuncts of value one always form a meaningful
conjunction. The assignments in question are therefore exactly the
pBA morphisms from $A$ making its exclusive pairs compatible, or equivalently
the morphisms from $\T A$.

In the terminology of Dawar and Shah \cite[\S4]{ds}, this gives
$M_\varphi\cong\T A$. To justify the identification one needs to
track the variables as well as the value of the formula. In their
recursive construction, maps $F_\psi\to D$ correspond bijectively
to meaningful assignments in $D$ on the variables occurring in
$\psi$. This holds for the constant and variable algebras and is
unchanged by negation. At a binary connective, the coproduct gives
a pair of assignments. The free extension requires compatibility
of the two values, and the quotient identifies the copies of each
common subformula. This last condition is equivalent to agreement
on common variables, since evaluations then agree on all common
subformulas. The universal properties give uniqueness at each step.
Finally, imposing value one by the last quotient represents exactly
the assignments considered above.

It follows that the finiteness assertion for $M_\varphi$ in the
discussion following \cite[Proposition~4.3]{ds} fails in general.
Even if uniqueness of factorization is dropped, no finite pBA with a fixed satisfying
assignment can represent every satisfying assignment by postcomposition.
For such a model $D$, its assignment gives a map $\T A\to D$.
Factoring the canonical assignment in $\T A$ gives a map back,
and the composite fixes every named variable. By universality the
composite is the identity on $\T A$, forcing $\T A$ to be finite.
This argument concerns universality. It leaves undecided whether
each satisfiable formula has some finite satisfying model and gives
no complexity bound for the decision problem.

\subsection{Prescribing an independent finite sequence}
The finite sequences of Section~\ref{sec:flag} can be prescribed
independently of this infinite descent. For a sequence
$D_0\supseteq\cdots\supseteq D_b$ from Theorem~\ref{th:flag}
with $D_b\ne\varnothing$, choose a realizing algebra $B'$.
Identify just the bounds to form $A\amalg B'$. In fixed coordinates,
\[
 K^j(A\amalg B')\cong K^j(A)\times D_{\min(j,b)}
                    \qquad (0\le j<\omega).
\]
Each summand has states at every stage, so both remain nontrivial.
No pair of nonconstant events from different summands has a
common exclusivity witness. The one-step universal property therefore
acts separately on the two summands. Iterating, then restricting
the pairs of states to the original events, proves the formula.
The intersection gives $K^\infty(A)\times D_b$.

\section{Thirty Pauli blocks}\label{sec:stabilizer}

In $A_{\rm cyc}$ one name can occur in several charts. Its occurrences
remain distinct until the first step. To eliminate this source of
identifications, start with the actual projections and identify equal
matrices from the outset. We must still specify which measurements
are available. We allow precisely the joint tests obtained by measuring
a commuting family of Pauli signs and grouping its outcomes.

\subsection{Two positivity tests for one matrix}

Use the unsigned real Pauli labels of Section~\ref{sec:paulipres}.
On $V\oplus V$, where $V=\F_2^3$, let $q(a,b)=a\cdot b$ and use
its polar form for orthogonality of labels. A subspace $L$ on which
$q$ vanishes will be called singular. Such subspaces index the
commuting families of symmetric signs, with signs of matrices
ignored in the indices. Let $\mathcal B_L$ be the Boolean algebra
of projections generated by $(I+P)/2$ for labels in $L$. Put
\[
 S=\bigcup_{L\ {\rm singular}}\mathcal B_L,\qquad
 h\co k\quad\Longleftrightarrow\quad
 h,k\in\mathcal B_L\ \text{for some singular }L.
\]
Equality in $S$ is matrix equality. When no confusion can arise,
a label and its unsigned matrix are denoted by the same letter.

\begin{proposition}\label{prop:core}
The pBA $S$ has $6\,432$ elements in thirty maximal blocks of eight
atoms each. The canonical map $S\to X(S)$ is injective. In the
coordinates of \eqref{eq:pauli-density},
\[
\begin{aligned}
 \St(S)&\cong
 \{\rho\in\operatorname{Sym}_8(\R):\tr\rho=1,\
    v^T\rho v\ge0\ \text{for every real stabilizer ray }v\},\\
 K^j(S)&\cong \Dens\qquad(1\le j\le\infty),
\end{aligned}
\]
where a ray in a quadratic form is represented by a unit vector.
\end{proposition}
\begin{proof}
The same expansion in Pauli matrices determines the blocks and
their state coordinates. For a singular $L$ of dimension $d$, choose
signs for a basis of $L$. Expand the product of the $d$ spectral
projections for any choice of outcomes. Only the constant term
contributes to its trace, which is $8/2^d$. There are thus $2^d$
nonzero joint cells. Their real span is the span of the $2^d$ matrices
labelled by $L$, since every product of generating signs agrees up to
sign with one such matrix. A projection in this span acts as zero or
the identity on each cell. Thus
\[
 h\in\mathcal B_L\quad\Longleftrightarrow\quad
 \operatorname{supp}_{\rm P}(h):=\{P\in\mathcal R_0:\tr(hP)\ne0\}
                                     \ \subseteq L
\]
for any orthogonal projection $h$. For a pairwise compatible family
the union of the supports consists of mutually commuting symmetric
labels. Its span over $\F_2$ is singular, so one block contains the
family. Matrix operations agree on overlaps. The concrete injection
to $\mathcal D$ factors through $X(S)$.

To count the blocks, sum $(-1)^{q(v)}$ over all labels $v$. Summing
first over phase labels gives eight. Averaging this same sum over
translations by $u\in L$ replaces the summand by
$(-1)^{q(v)}\mathbf 1_{L^\perp}(v)$. Thus the number of singular
vectors in $L^\perp\setminus L$ is
\[
        \frac{2^{6-d}+8}{2}-2^d .
\]
Each singular extension of dimension $d+1$ accounts for $2^d$ of
these vectors. Conversely it contains $2^{d+1}-1$ hyperplanes.
Counting incident pairs, starting with the zero subspace, gives the
first row below. In particular the maximal singular subspaces all
have dimension three. By the support criterion their algebras are
exactly the blocks.
\[
\begin{array}{c|rrrr}
 d&0&1&2&3\\ \hline
 \text{singular spaces}&1&35&105&30\\
 \text{events per space with support spanning it}&2&2&8&184 .
\end{array}
\]
For the second row subtract from $2^{2^d}$ the contributions from
all proper subspaces. For instance in dimension three this leaves
$256-2-7\cdot2-7\cdot8=184$. Multiplying the rows and summing gives
$6\,432$.

The signed group average for a joint cell, as in
\eqref{eq:shiftprob}, determines its weight from the sign
expectations. Hence every event $h$ has weight $\tr(\rho h)$.
Conversely these weights give a state as soon as $\tr\rho=1$ and
they are nonnegative on the atoms of the maximal blocks. Those atoms
are precisely the stabilizer rays, giving the first positivity test.

The multiplication relations of the presentation of $B$ hold in
$S$. Each pair in \eqref{eq:masked-paulipres} has the witness
$(I+D)/2$ in $S$, so the remaining relations hold in $\T S$.
We obtain a morphism $B\to\T S$ carrying the generators to the
images of the corresponding sign events. Pulling a state back along
this morphism and applying Theorem~\ref{thm:pauli-density} gives
$\rho\succeq0$. Conversely each $\rho\in\Dens$ gives a state on
$\mathcal D$ by the trace formula. It pulls back through $X(S)$
and hence through every finite stage.
\end{proof}

The first step already forces a nonpolyhedral state image, and no
later step changes it. In particular $\T S$ is infinite, since
restriction from a finite algebra would give a polytope. For the
next construction we need to know how much positivity the original
finite list of rays supplies on its own.

\subsection{Completing an orthogonal family}

\begin{lemma}\label{lem:completion}
Every orthogonal family of real three-qubit stabilizer rays is
contained in an orthonormal basis of such rays. Consequently every
state of $S$ satisfies PEP.
\end{lemma}
\begin{proof}
The basis we seek may use rays from several blocks. We first put one
ray of a nonempty family in a standard position. The empty family
can be completed by the computational basis.

Let $U$ be the space of shifts of the eight signs fixing a stabilizer
vector. The diagonal subgroup has phase space $U^\perp$, by
commutation and the order of the kernel of the shift map. Its
equations restrict the support to a coset of $U$. The shifts act
transitively on this coset, so every entry there has the same
nonzero modulus. Each directional difference of the Boolean function
specifying the signs on the coset is affine, by the equation for
a fixing sign with that shift. Taking differences in coordinate
directions shows that its multilinear polynomial has degree at most
two. The converse was proved in Section~\ref{sec:shift}.

Affine permutations of $V$, quadratic diagonal signs and Hadamard
transforms on individual bits normalize the signed Pauli group.
Indeed, the first change the shift and dual phase coordinates, the
second have affine differences, and the last interchange $X$ and $Z$
on the chosen bit up to sign. Send the support of the first vector
to a coordinate subspace, remove its signs, and apply Hadamard
transforms to the free coordinates. Its ray is now that of $e_0$.

The remaining rays have supports on the seven nonzero binary
vectors. The possible supports are points, pairs and the four-sets
\[
                  H_l=\{x:l\cdot x=1\},\qquad l\ne0.
\]
Every sign pattern on these supports is allowed. Work with
unnormalized rows of signs. Let $d$ be the dimension of the span
of the labels $l$ of the four-element supports in use. Group the
seven columns according to the values of all these labels. A
singleton row must have all values zero. Both columns of a pair
belong to the same group, since an intersection of size one precludes
orthogonality. Distinct pair supports are disjoint for the same reason.

\smallskip\noindent\emph{Ranks zero and one.}
If $d=0$, complete each pair on its two columns and insert the unused
singletons. If $d=1$, this also treats the exterior of the unique
four-element support. On that support change column signs to make
one full row positive. With no pair present the other possible full
rows are the three balanced patterns up to sign, mutually orthogonal.
If a pair is present, put it first. Its entries are opposite. A second
full row must then be $(1,1,-1,-1)$ up to sign. These two full rows
and the opposite-sign pairs on columns $12$ and $34$ complete the
system, including any prescribed pairs.

\smallskip\noindent\emph{Rank two.}
The groups have sizes $1,2,2,2$. A four-element support is a union of
two doubletons. Two distinct such supports meet in one doubleton,
where their rows must restrict to perpendicular lines. This fixes
the line of restriction for each support on the intersection.
It fixes the line on the other doubleton too. Indeed, two rows on
the same support which agree on one doubleton must be opposite on
the other to have zero inner product. Complete each occupied support
to two rows by reversing the signs on just one doubleton. Fill the
unused lines with pair rows and add the remaining singleton. Every
prescribed pair already lies on one of the unused lines.

\smallskip\noindent\emph{Rank three.}
Now each group has size one and no column has all values zero.
Hence only four-element supports occur. We exhibit a reference system
with one row on each support. Order the seven columns cyclically by
the binary integers
\[
                         1,\ 2,\ 4,\ 5,\ 7,\ 3,\ 6
\]
and take all translates of $(-1,1,1,0,1,0,0)$. Each triple of zero
positions has binary sum zero and thus forms the nonzero part of a
plane through the origin. The seven supports are distinct, and the
dot products with translates by $1,2,3$ all vanish.

Choose three prescribed rows with independent labels and take these
labels as coordinates. Match the three rows to the reference rows
with those supports. First normalize their signs at $111$ to be
positive in both systems. Each pair has one other common column,
at which the two signs are opposite. Flipping that column if necessary
matches both. Each remaining column belongs to just one selected row,
so its sign can be matched independently. Such column changes
preserve the class of allowed rows.

There cannot be a second row on a selected support. The intersections
with the other two selected supports fix its signs on three positions
up to an overall sign, preventing orthogonality to the first row.
On any other support, join the two points of intersection with each
selected support by an edge. These three edges connect all four
points. For a label of weight two, two edges are disjoint and the
third joins them. For weight three the edges form a star at $111$.
Orthogonality fixes the ratio of the signs across each edge. Thus
the reference row is the only possible row up to sign, and the full
reference system completes the family. Undo the coordinate and
sign choices and normalize the rows.

Finally let $\nu$ be a state of $S$. Exclusive events give orthogonal
projections. Refine each nonzero event of an exclusive set into rays
in one of its blocks and complete the resulting orthogonal family.
All the basis weights are nonnegative by Proposition~\ref{prop:core},
and their sum is $\tr\rho=1$. The sum over the original events is
therefore at most one. This argument requires no joint block for the completed basis.
\end{proof}

\section{Strict descent without identifying original events}\label{sec:inject}

After one free step the sign expectations in $S$ determine a
density matrix. To make the orbit of planes visible we introduce
an event $e$ whose probability is a further coordinate. We want $e$
to become disjoint from four specified rays in $\T A$. If we make $e$ exclusive to
all four rays in $A$ itself, two triples containing $e$ already impose
conditions on a PEP state. Splitting $e$ at just one of the four
rays removes both triples.

\subsection{Two ways to attach a test}

Write $r_a,r_b,r_c,r_d$ for the four projections in $S$ with vectors
$a_0,b_0,c_0,d_0$ of Section~\ref{sec:shift}. Put $J=\{a,b,c,d\}$.
In an \emph{ordinary attachment} at $i$ use two Boolean blocks
specified by their atoms
\begin{equation}\label{eq:ordinary}
       E_i=(e,g_i,\bar z_i),\qquad F_i=(z_i,f_i,r_i).
\end{equation}
Thus $e\le z_i\le\bar r_i$. The event $e$ is common to the attachments.
The algebra $A^-$ uses \eqref{eq:ordinary} for all four indices.

For $A^+$ keep the ordinary attachments at $b,c,d$. At $a$ replace
the two blocks by the following four, called the \emph{split attachment}.
\begin{equation}\label{eq:split}
\begin{array}{ll}
 C=(x,y,\bar e),&D=(z_0,z_1,r_a),\\
 C_0=(x,g_0,\bar z_0),&C_1=(y,g_1,\bar z_1).
\end{array}
\end{equation}
Only the bounds, the indicated events and their complements are
shared. In particular the equalities $e=x\vee y$ and
$\bar r_a=z_0\vee z_1$ hold in different blocks.
The diagrams show the shared binary tests. Each node
denotes one block and each edge is labelled by the shared test.

\begin{center}
\begin{tikzpicture}[x=1.1cm,y=.72cm,
 block/.style={draw=deep,rounded corners=2pt,fill=deep!5,minimum width=23pt,minimum height=18pt},
 bit/.style={font=\small,inner sep=2pt,fill=white,text=jade}]
\node[block] (ei) at (0,0) {$E_i$};
\node[block] (fi) at (2,0) {$F_i$};
\draw[deep] (ei)--node[bit] {$z_i$} (fi);
\draw[deep] (-1,0)--node[bit] {$e$}(ei);
\draw[deep] (fi)--node[bit] {$r_i$}(3,0);
\node[block] (c) at (5.35,0) {$C$};
\node[block] (d) at (9.35,0) {$D$};
\node[block] (cu) at (7.35,1) {$C_0$};
\node[block] (cl) at (7.35,-1) {$C_1$};
\draw[deep] (c)--node[bit] {$x$}(cu)--node[bit] {$z_0$}(d);
\draw[deep] (c)--node[bit] {$y$}(cl)--node[bit] {$z_1$}(d);
\draw[deep] (4.35,0)--node[bit] {$e$}(c);
\draw[deep] (d)--node[bit] {$r_a$}(10.35,0);
\node[deep,font=\small] at (1,-1.86) {Ordinary attachment};
\node[deep,font=\small] at (7.35,-1.86) {Split attachment};
\end{tikzpicture}
\end{center}

Here is a check that both diagrams give pBAs with the indicated
blocks. Regard a nonconstant complementary pair as a vertex. A
vertex private to a block confines any clique containing it to that
block. Among shared vertices an ordinary attachment adds the path
$e$--$z_i$--$r_i$. The split attachment adds the two triangles
\[
                  (e,x,y),\qquad (r_a,z_0,z_1)
\]
and the two edges $x$--$z_0$, $y$--$z_1$. There are no other new
triangles. Each new vertex has at most one neighbor in $S$, and
neither triangle can be enlarged among shared vertices. Thus the
compatibility axiom holds. All overlaps carry the same Boolean
operations. Counting the new complementary pairs gives
\[
\begin{array}{c|cc}
 &\text{events}&\text{maximal blocks}\\ \hline
 A^-&6\,432+2+4\cdot6=6\,458&30+8=38\\
 A^+&6\,432+2+3\cdot6+12=6\,464&30+6+4=40 .
\end{array}
\]

\subsection{Separation by rational projections}

\begin{proposition}\label{prop:rational-injection}
Each of $A^-$ and $A^+$ admits an injective pBA morphism into
the orthogonal projections on $\R^8$ with rational entries.
The maps from the original algebra to every finite stage and to
its LEP reflection are injective. States extending to the reflection
separate all original events.
\end{proposition}
\begin{proof}
Keep the given projections on $S$. The four distinguished rays
span $W$. Its orthogonal complement has dimension four, enough to
place a two-dimensional $e$ and to vary the extra line in each
ordinary attachment. In the ordered $u$ basis take
\[
\begin{aligned}
 w&=u_6+u_7-2u_8,& k&=u_3-u_5,& h&=u_6-u_7,\\
 \ell&=3u_3-6u_4+3u_5+4(u_6+u_7+u_8).
\end{aligned}
\]
These vectors are mutually orthogonal and lie in $W^\perp$ by the
four formulas in Section~\ref{sec:shift}. For $v\ne0$ let
$P_v=vv^T/(v^Tv)$. Put $(m_a,m_b,m_c,m_d)=(4,1,2,3)$ and assign
\[
 e=P_w+P_k,\qquad
 g_i=P_{\ell+m_i h},\qquad z_i=e+g_i,\qquad
 f_i=I-r_i-z_i
\]
on the ordinary attachments. In the split attachment assign
\[
\begin{aligned}
 x&=P_{w+2k},& y&=P_{2w-3k},&
 g_0&=P_{u_2+2u_4},\\
 g_1&=I-e-r_a-g_0,& z_0&=x+g_0,& z_1&=y+g_1.
\end{aligned}
\]
Here $x+y=e$ since $\|w\|^2=6$ and $\|k\|^2=2$.
The displayed atoms of each added block are orthogonal and sum to
$I$, giving the morphism.

To separate the events, observe first that every entry of every
projection in $S$ lies in $\tfrac18\Z$ by the joint cell formula.
For each new complementary pair, choose the projection of smaller
rank, taking either in case of a tie. The table gives the third
diagonal entries of these representatives in the $u$ basis, with
$\lambda_i=9/(102+2m_i^2)$.
\[
\begin{array}{c|l|l}
\text{rank}&\text{events}&\text{third diagonal entries}\\ \hline
1 & g_i,\ x,\ y,\ g_0 & \lambda_i,\ 4/14,\ 9/42,\ 0\\
2 & e,\ z_0 &1/2,\ 4/14\\
3 & z_i,\ \bar z_1 &1/2+\lambda_i,\ 4/14\\
4 & \bar f_i,\ g_1 &1/2+\lambda_i+(r_i)_{33},\ 1/2 .
\end{array}
\]
The ordinary indices range only over the attachments present.
For the three entries needing another coordinate, $e$ has sixth
diagonal entry $1/6$, $g_0$ has second entry $1/5$, and $g_1$ has
second entry $4/5$. All the other displayed entries are nondyadic.
In rank four the entries for $\bar f_i$ are distinct and strictly
greater than $1/2$, using $(r_i)_{33}=0,0,1/8,1/4$ in order.
Their complements are strictly below $1/2$. The events $g_1,\bar g_1$ differ at the second entry. This proves all distinctions.

The projection algebra with rational entries satisfies LEP. Hence
the injective morphism factors through $X(A^\pm)$ and through
each finite stage. Distinct real symmetric matrices can be separated
by evaluation on unit vectors. Pulling back these vector states
proves the last assertion.
\end{proof}

Reflecting compatibility would make the source itself satisfy LEP.
Indeed a morphism preserves witnesses, and exclusive projections
are orthogonal. To study state extension we must therefore return to
the compatibility specified by the diagrams.

\subsection{Which original states satisfy PEP?}

Use the coordinates of Proposition~\ref{prop:core} on $S$, and put
\[
         \alpha_i=\tr(\rho r_i),\qquad p=\nu(e).
\]
An ordinary attachment adds exactly the choice
\begin{equation}\label{eq:armrange}
               p\le t_i=\nu(z_i)\le1-\alpha_i .
\end{equation}
The split attachment adds exactly the choices
\begin{equation}\label{eq:splitrange}
     0\le s=\nu(x)\le p,\qquad
     0\le q=\nu(g_0)\le 1-p-\alpha_a .
\end{equation}
Indeed the weights of $y,g_1,z_0,z_1$ are
$p-s,1-p-\alpha_a-q,s+q,1-\alpha_a-s-q$.
For either algebra the original $(\rho,p)$ range is
$\rho\in\St(S)$ in its matrix coordinates and
$0\le p\le1-\max_{i\in J}\alpha_i$. The extra coordinates give all
events affinely and can be read back from them.

\begin{proposition}\label{prop:pep-split}
Every state of $A^+$ satisfies PEP. A state of $A^-$ satisfies PEP
if and only if
\[
 p+\alpha_a+\alpha_b\le1,\qquad p+\alpha_a+\alpha_d\le1.
\]
\end{proposition}
\begin{proof}
A witness of incompatible exclusive events has a proper nonzero
subevent on each side of the cut. The rays $r_i$ are atoms in every
incident block, as are $x,y$. None can supply such a cut. Among
the remaining shared tests, each $z$ is split on opposite sides in
its two incident blocks. In $A^+$ we must also allow $e$, which
splits in $C$ while $\bar e$ splits in every $E_i$. Thus outside
$S$ the extra exclusive pairs are exactly the Cartesian products of
the two middle columns below.
\[
\begin{array}{c|c|c|l}
\text{witness}&\text{one side}&\text{other side}&\text{where}\\ \hline
 z_i& e,g_i&r_i,f_i&\text{ordinary attachments}\\
 z_0& x,g_0&z_1,r_a&A^+\\
 z_1& y,g_1&z_0,r_a&A^+\\
 e& x,y&g_i,\bar z_i&A^+\ (i=b,c,d)
\end{array}
\]
In $A^+$ these $32$ edges fit into three kinds of probability
partitions. The following table lists the blocks involved and the
cells of each partition. We use the cells only to compute weights,
without asserting that they are jointly testable.
\[
\begin{array}{c|l}
 \text{blocks}&\text{common probability partition}\\ \hline
 C,C_0,C_1,D& x,y,g_0,g_1,r_a\\
 C,E_i&x,y,g_i,\bar z_i\\
 E_i,F_i&e,g_i,f_i,r_i
\end{array}
\]
Consider a clique of nonzero exclusive events meeting the new part.
If it contains an event specific to the ordinary attachment $i$
(other than the shared $e,\bar e,r_i,\bar r_i$), the table of
witnesses confines it to $E_i,F_i$ unless it meets $x$ or $y$.
In that case the specific event is $g_i$ or $\bar z_i$, and neither
$x$ nor $y$ is exclusive to $r_i$ or $f_i$. The clique then lies in
$C,E_i$. In particular no two ordinary attachments can contribute
such specific events to the same clique.

Otherwise consider the split part, which meets $S$ at the binary
test $r_a$. Apart from edges incident with $r_a$ or its complement,
the only way out to $S$ is from $e$ to one of $r_b,r_c,r_d$.
These three rays are pairwise nonorthogonal. None is exclusive to
any other new event outside its own attachment, and $e$ is not
exclusive to $r_a$ or $\bar r_a$. Thus the only cliques still to
consider outside the split part are pairs, covered by the last
partition. On every row the block equations make the cell weights
nonnegative with sum one, and each exclusive pair consists of
disjoint unions of cells. Lemma~\ref{lem:completion} treats cliques
entirely in $S$. This proves PEP on $A^+$.

For $A^-$ there is no split part. The same inspection leaves just
the cliques consisting of $e$ and some of the four rays. Among the
rays the only orthogonal pairs are $(r_a,r_b)$ and $(r_a,r_d)$.
Both are exclusive in $S$. For the former use the computational
basis and for the latter use the first binary digit, which separates
$a_0$ from the support of $d_0$. The two triples give exactly the
claimed inequalities.
\end{proof}

\subsection{All stages in original coordinates}

Let $I_n$ be as in \eqref{eq:orbit-H}. For $n\ge0$ put
\[
 M_n(\rho)=\max_{h\in I_n}\tr(\rho h),\qquad
 M_\infty(\rho)=\sup_{i\in\Z}\tr(\rho P_{U_i}).
\]

\begin{theorem}\label{th:injective-exact}
For $A=A^-$ or $A^+$ the original state coordinates identify
$K^{n+1}(A)$, for every $n\ge0$, with
\begin{equation}\label{eq:injimage}
 \rho\in\Dens,\qquad 0\le p\le 1-M_n(\rho),
\end{equation}
together with \eqref{eq:armrange} on the ordinary attachments and
\eqref{eq:splitrange} in the split case. The same statement holds for
$K^\infty(A)$ with $M_\infty$. These identifications are affine
homeomorphisms.
\end{theorem}
\begin{proof}
The comparison with $A_{\rm cyc}$ works in one direction. Its
universal algebra maps to our first extension, giving the necessary
bounds. To prove that we have all the states we will go back to the
models $Y_n$ and vary the auxiliary probabilities one at a time.

\smallskip\noindent\emph{The common restrictions.}
The sign events in $\T A$ give a realization of $B$ by the argument
of Proposition~\ref{prop:core}. Its distinguished ray events are the
images of $r_i$, because they are the corresponding joint sign cells
already in $S$. Each ordinary attachment makes $e$ disjoint from
$r_i$ in $\T A$ via $z_i$. For the split attachment, $x$ and $y$
become disjoint from $r_a$ via $z_0$ and $z_1$ respectively.
The three events $x,y,r_a$ are now pairwise compatible. Their Boolean
algebra gives disjointness of $e=x\vee y$ from $r_a$.
The presentation in Section~\ref{sec:input} therefore gives
a morphism $\T A_{\rm cyc}\to\T A$ preserving the sign events
and $e$. Applying $\T^n$ and pulling states back shows that the
pair $(\rho,p)$ belongs to the image computed in
Theorem~\ref{th:exactimage}. This gives \eqref{eq:injimage}.
The other restrictions come from the original blocks.

\smallskip\noindent\emph{Independent choices of endpoints.}
Fix $(\rho,p)$ as in \eqref{eq:injimage}. On the $\mathcal D$ side
of $Y_0$ use the given copy of $S$. On the product side take
$e=e_*$. All four ray projections belong to $I_0$.
On each ordinary attachment independently choose
\[
             z_i=e_*\quad\text{or}\quad z_i=I-r_i
\]
on the product side, and take the prescribed differences for
$g_i,f_i$. In the split case put $R=\overline{e_*\vee r_a}$.
Choose $x$ to be $0$ or $e_*$ and $g_0$ to be $0$ or $R$,
independently. Use the complementary pieces in $e_*$ and $R$
for $y$ and $g_1$, respectively. The two required joins give
$z_0,z_1$. The choices preserve the block partitions. They also make
every original exclusive pair compatible. On $S$ this follows from
LEP in $\mathcal D$. For the remaining incompatible pairs use the
witness table in Proposition~\ref{prop:pep-split}. Both comparisons
of each row now take place on the product side, which has LEP.
In particular $x,y$ lie below $e_*$ and $g_i,\bar z_i$ below its
complement, regardless of the endpoint choices.

The resulting maps factor through $\T A$. Iterating
Lemma~\ref{lem:model} gives
\[
                 \T^{n+1}A\longrightarrow Y_n
\]
with the same original assignments. Pull back the state of that
lemma. Each ordinary $t_i$ is independently $p$ or $1-\alpha_i$.
In the split case $s$ is $0$ or $p$ and $q$ is $0$ or $1-p-\alpha_a$.
We have thus realized all sixteen or thirty-two endpoint choices,
allowing coincidences.

At fixed $(\rho,p)$ the remaining coordinates form a product of
intervals. A convex combination of the endpoint states realizes
every point of that product, also when an interval is a singleton.
The block equations recover all original probabilities affinely,
and the inverse reads off the sign expectations and the specified
events. This proves the affine homeomorphism. Taking intersections
and using Section~\ref{sec:iteration} gives the statement at infinity.
\end{proof}

\subsection{A uniform lower bound on the original probabilities}

There are two ways to witness a loss. A vector in the new plane
gives a state for which the new upper bound on $p$ is zero, as in
Section~\ref{sec:exactimage}. To keep every probability away from
zero, it is useful instead to put equal mass on the two directions
of that plane.

Fix $\rho\in\Dens$ and put $I_{-1}=\{r_a,r_b,r_c,r_d\}$.
For each of $A_{\rm cyc},A^-,A^+$ the upper bound on $p$
at this matrix and stage $j$ is
\[
           c_j(\rho)=1-\max_{h\in I_{j-1}}\tr(\rho h)
           \qquad(j\ge0).
\]
At $j=0$ this follows directly from the four ray constraints
in Sections~\ref{sec:input} and~\ref{sec:inject}. Here we consider
only original states with a positive semidefinite matrix.
At $j\ge1$ the formula follows from
Theorems~\ref{th:exactimage} and~\ref{th:injective-exact}.

\begin{lemma}\label{lem:uniform}
Fix an integer $j\ge0$. Let $P$ be a rational rank-two orthogonal
projection on $\R^8$ different from every plane projection in
$I_{j-1}$. For any rational
$0<\lambda<1/10$, there is a rational state in $K^j(A^\pm)$ with
\begin{equation}\label{eq:uniform}
 \rho=\lambda I+\frac{1-8\lambda}{2}P,\qquad
 p+\tr(\rho P)>1,
\end{equation}
whose value on each nonzero original event is at least $\lambda$.
\end{lemma}
\begin{proof}
The matrix has trace one. Its eigenvalues are $\lambda$ off the
plane and $1/2-3\lambda$ on it, so $\tr(\rho P)=1-6\lambda$.
Every other rank-two projection $h$ satisfies $\tr(Ph)<2$,
since equality would put its whole range in that of $P$.
In fact the loss in trace is
\[
  \tr(\rho P)-\tr(\rho h)
   =\frac{1-8\lambda}{2}\bigl(2-\tr(Ph)\bigr)>0 .
\]
A ray has weight at most $1/2-3\lambda<1-6\lambda$.
The list is finite, so $c_j(\rho)>6\lambda$.

Choose a rational $p$ with
\begin{equation}\label{eq:uniform-choice}
 6\lambda<p<\min\{c_j(\rho),\,1/2+\lambda\}.
\end{equation}
The second upper bound also exceeds $6\lambda$ since
$\lambda<1/10$. The residual mass
$1-p-\alpha_i$ is greater than $2\lambda$ for every $i$.
In each ordinary attachment divide this mass equally between
$g_i,f_i$. In the split attachment give $x,y$ equal shares of $p$
and $g_0,g_1$ equal shares of $1-p-\alpha_a$. These choices satisfy
\eqref{eq:armrange} and \eqref{eq:splitrange}. Every atom of a
new block has weight at least $\lambda$, as does every atom of $S$
by the lower eigenvalue bound. Every nonzero event contains such
an atom in one of its blocks. The original state description and
Theorem~\ref{th:injective-exact} prove membership in $K^j(A^\pm)$.
Finally all the entries of $\rho$ and all block probabilities are
rational.
\end{proof}

Taking $P=P_{U_j}$ gives a loss at every step. Indeed all the planes
are distinct by Lemma~\ref{lem:orbitgeometry}, and $P_{U_j}$ first
occurs in $I_j$. Thus \eqref{eq:uniform} violates a necessary
inequality for $K^{j+1}$. One can choose any fixed rational
$\lambda$ in the stated range for all the losses.

For comparison, the rank-one witnesses of Lemma~\ref{lem:slope}
also lift to these diagrams. At $j=0$ use $\rho_0=P_{U_0}/2$,
$p_0=1/4$. For $j\ge1$ take $\rho_j=P_{a_j+2b_j}$,
$p_j=c_j(\rho_j)/2$. In both cases set $t_i=p_j$ and, when
applicable, $s=p_j$, $q=0$. Let $\nu_j$ be this state and $\tau$
the normalized trace of the rational realization in
Proposition~\ref{prop:rational-injection}. Then
\[
           (1-p_j/2)\nu_j+(p_j/2)\tau
\]
is faithful and remains in $K^j$. The excess over one in the new
plane inequality is $p_j$ on $\nu_j$ and $-1/2$ on $\tau$, since
the latter assigns $1/4$ to $e$ and has matrix $I/8$. The mixture
therefore violates the inequality by $p_j(3/4-p_j/2)>0$. Here the
lower bound $p_j/16$ on the original nonzero probabilities depends
on $j$. Lemma~\ref{lem:uniform} removes this dependence.

\subsection{One inequality that requires the full limit}

The separating plane in Lemma~\ref{lem:uniform} can vary with $j$.
To separate the limit from \emph{every} finite stage with the same
inequality, we need a plane approached by the orbit but never visited.

\begin{proposition}\label{prop:limitplane}
Let $P_*$ be the projection onto $R_\pi U_0$, with $R_t$ as in
Section~\ref{sec:limits}. On each of $A_{\rm cyc},A^-,A^+$ the
rational inequality
\begin{equation}\label{eq:limitplane}
                         p+\tr(\rho P_*)\le1
\end{equation}
is sharp on $K^\infty$ and fails on every finite $K^j$. At all
finite stages the violations can be obtained by changing $p$ alone
in the independent coordinates, keeping
$\rho_* = I/16+P_*/4$. On $A^\pm$ every nonzero original event can
simultaneously have weight at least $1/16$.
\end{proposition}

\begin{proof}
On the fixed plane of $Q^2|_W$ the operator $Q^2+Q^{-2}$ acts
by $2$, and on the moving plane it acts by $2\cos\alpha=-3/2$.
Hence the half-turn has the following expression on $W$.
\[
                 R_\pi|_W=\left.\frac{4Q^2+4Q^{-2}-I}{7}\right|_W .
\]
Applying this formula to the first two columns of the $u$ basis
using the matrix of $\sqrt8\,Q$ gives
\[
 \begin{aligned}
 7R_\pi u_1&=(5,-1,1,-3,1,-2,-2,-2)^T,\\
 7R_\pi u_2&=(-1,3,4,2,4,-1,-1,-1)^T .
 \end{aligned}
\]
Thus $P_*$ has rational entries, with
\[
              (P_*)_{11}=\frac{25+1}{49}=\frac{26}{49}.
\]
Every $P_{U_i}$ has dyadic entries by
Lemma~\ref{lem:orbitgeometry}. Since $26/49$ is not dyadic,
$P_*$ differs from every $P_{U_i}$.
On the other hand $P_*$ is a limit of $P_{U_{2k}}$ by the density
of the even orbit on its circle. Passing to this limit proves
\eqref{eq:limitplane}. Since $\rho$ is a rational affine function
of the original sign probabilities by \eqref{eq:pauli-density},
the inequality has rational coefficients in the original events.

For $\rho_*$ the maximum trace over all rank-two projections is
$5/8$, attained only at $P_*$. Consequently
\[
             1-M_\infty(\rho_*)=3/8<c_j(\rho_*)\qquad(j\ge0).
\]
The even orbit approaches $P_*$ without attaining it.
Each $c_j(\rho_*)$ is rational, being one minus the maximum
of finitely many rational traces. For example the four original
ray weights are $(153,89,222,222)/784$, so $c_0(\rho_*)=281/392$.
At the first step the two planes and the additional ray $b_1$
give $c_1(\rho_*)=409/784$.

On $A^\pm$ fix $t_i=9/16$ and, in the split case, $s=q=1/8$.
These choices work throughout $3/8\le p\le1/2$, as far as the
original blocks are concerned. Indeed $1/16\le\alpha_i\le5/16$,
so $t_i-p$, $1-\alpha_i-t_i$, $p-s$ and $1-p-\alpha_a-q$
are all at least $1/16$ when applicable. The same lower bound holds
on the blocks of $S$. For $A_{\rm cyc}$ the sign expectations and
$p$ already determine the assignments under consideration.

Now $p=3/8$ gives equality in the limit. At stage $j$ take
\[
             p=\tfrac12\bigl(3/8+\min\{1/2,c_j(\rho_*)\}\bigr).
\]
This rational choice is allowed at that stage and violates
\eqref{eq:limitplane}. For $j=0$ we use the original block
assignments, and for $j>0$ the two exact image theorems.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Use the split diagram $A^+$. The block count follows from its
construction, injectivity from Proposition~\ref{prop:rational-injection},
and PEP from Proposition~\ref{prop:pep-split}. Apply
Lemma~\ref{lem:uniform} with $P=P_{U_j}$ and $\lambda=1/16$.
Proposition~\ref{prop:limitplane} gives the last assertion.

For any $\rho\in\Dens$ set $p=0$ and take all $t_i,s,q$ zero.
These assignments define an affine right inverse into $K^\infty$
and hence into all positive finite images. A polyhedral image would
project to a polyhedron, whereas the compact set $\Dens$ has infinitely
many extreme points. This also precludes a finite linear description
with auxiliary variables. The finite semidefinite descriptions
follow from \eqref{eq:injimage} and the interval conditions, using
Corollary~\ref{cor:sdp} at infinity.
\end{proof}

\subsection{An inequality already valid at the first step}

The inequality \eqref{eq:limitplane} fails at every finite stage.
For the six-event inequality \eqref{eq:six}, what fails at every
stage is the existence of a finite additive proof. The distinction
persists when all original events remain distinct. In $S$ take
$x_P=(I+P)/2$.

\begin{corollary}\label{cor:inj-six}
For each of $S,A^-,A^+$ the bound in \eqref{eq:six} is sharp on
every positive state image and at the reflection. At none of these
stages does it have an exact finite additive certificate.
Each algebra has a PEP state violating the inequality by $5/62$.
In particular
\[
\begin{aligned}
 K^0(A^-)&\supsetneq\St_{\rm PEP}(A^-)\supsetneq K^1(A^-),\\
 K^0(A^+)&=\St_{\rm PEP}(A^+)\supsetneq K^1(A^+).
\end{aligned}
\]
\end{corollary}
\begin{proof}
All positive images project onto $\Dens$, so validity and sharpness
follow from the rank-one identity of Corollary~\ref{cor:six}.
To test an additive certificate, retract each diagram to $S$ by
putting $e=0$ and every ordinary $z_i=0$. In the split attachment
take $x=y=g_0=z_0=0$ and $g_1=z_1=I-r_a$. Composing with the
inclusion of $S$ in $\mathcal D$ gives a morphism through every
stage. It sends the linearized excess in \eqref{eq:six} to $ww^T$
for $w=u_1+2u_2$. A finite additive certificate would express
$ww^T$ as a positive combination of dyadic projections, excluded
by Proposition~\ref{prop:missing}. Here it is essential that a
certificate would hold under \emph{every} morphism, including the
one that collapses the attachments.

The matrix $\sigma$ of Corollary~\ref{cor:six} is nonnegative on all
stabilizer rays by the overlap estimate there. It defines a PEP state
of $S$ by Lemma~\ref{lem:completion}. Pulling it back along either
retraction preserves PEP and leaves the six probabilities unchanged.
For the remaining strict inclusion on $A^-$ use $\rho=P_{U_0}/2$,
$p=1/4$ and $t_i=p$. Then $p+\alpha_a+\alpha_b=5/4$, contrary
to Proposition~\ref{prop:pep-split}.
\end{proof}

\section{What the original events record}

In \eqref{eq:first} the two experiments agree on the weight of the
witness $t$. At the first free step one can also add the probabilities
of the two pieces \emph{inside} a common test, as in
\eqref{eq:opening-slice}. For the Pauli examples the analogous sum
is the weight of a plane. Every new decomposition of that plane
allows the argument to be repeated. The four finite inputs below
separate this effect from the identification of original events.

\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Input & $A\to X(A)$ injective & All states satisfy PEP & Strict losses\\
\midrule
$S$ ($6\,432$) & yes & yes & first step only\\
$A^-$ ($6\,458$) & yes & no & every step\\
$A^+$ ($6\,464$) & yes & yes & every step\\
$A_{\rm cyc}$ ($43\,980$) & no & yes & every step\\
\bottomrule
\end{tabular}
\end{center}

The strict loss for $S$ follows from Corollary~\ref{cor:inj-six}.
The size bounds proved in Sections~\ref{sec:loc}--\ref{sec:squares}
concern the two original converses. We have no minimality result
for infinite descent.

\subsection{A rational interval without a finite basis}

In Corollary~\ref{cor:inj-six} the absence of a finite additive
certificate might seem to be a consequence of the curved boundary
of the state image. We can remove that curvature altogether.
The idea is to cut the matrix space down to a line on which a
singular density matrix still gives a faithful state on the dyadic
projections.

\begin{proposition}\label{prop:interval}
There is a pBA $A_\triangle$ with $9\,492$ events, all of whose
states satisfy PEP, such that the map to its LEP reflection is
injective. In a rational affine coordinate $t$ its state images are
\[
 K^0(A_\triangle)=[-1/12,1/8],\qquad
 K^j(A_\triangle)=K^\infty(A_\triangle)=[-1/16,1/8]
                  \quad(j\ge1).
\]
For each canonical map $f$ from $A_\triangle$ to a positive stage
or the reflection, $D_f$ is not closed. In particular, the first
step admits no finite basis in the sense of Section~\ref{sec:cones}.
\end{proposition}

\begin{proof}
In $S$ take the rays
\[
        d_i=P_{u_i},\qquad h_{ij}^{\pm}=P_{u_i\pm u_j}\quad(i<j).
\]
All are stabilizer rays, with supports of size one or two.
Use a fresh wire of Section~\ref{sec:flag} for each of the following
equalities of weights. Equate each $d_i$ for $i>1$ to $d_1$.
Equate $h_{ij}^+$ to $h_{ij}^-$ except on the three edges of the
triangle on $1,2,3$. On the triangle equate the weights of
$h_{13}^+$ and $h_{23}^+$ separately to that of $h_{12}^+$.
This uses $7+25+2=34$ wires. Each adds the $45$ nonterminal
atom symbols and their complements, giving $6\,432+34\cdot90$
events.

Each terminal is a ray and hence atomic in every incident block.
Within one wire the terminals have no common nonconstant compatible
neighbor. Thus the attachment argument of Section~\ref{sec:flag}
applies even to terminals already compatible in $S$. No incompatible
exclusive pair crosses a shared ray. An exclusive family of nonzero events
meeting the private part of a wire lies within it, and all families
contained in $S$ satisfy the bound by Lemma~\ref{lem:completion}.
This gives PEP.

Write $T$ for the symmetric matrix whose entries are one on the
six ordered edges of the triangle and zero elsewhere. By
Proposition~\ref{prop:core} the weights of $d_i$ are $\rho_{ii}$,
and those of $h_{ij}^{\pm}$ are
$(\rho_{ii}+\rho_{jj})/2\pm\rho_{ij}$. Thus the equations above
give precisely
\[
       \rho(t)=I/8+tT,\qquad t=\nu(h_{12}^+)-1/8 .
\]
Each wire has a unique state at a given terminal weight, so all
event probabilities are rational affine functions of $t$.

For a unit stabilizer vector $v$ with support of size $m$, let $k$
of its support points lie in the triangle and let $s$ be the sum
of their signs. Then
\[
               v^TTv=(s^2-k)/m,\qquad -1\le v^TTv\le 3/2 .
\]
Indeed $k\le m$, and for $k\le2$ the upper bound is at most one.
For $k=3$ the support has size at least four. Opposite signs on an
edge attain the minimum. Equal signs on the affine plane through
the three binary labels attain the maximum. Testing
$1/8+t v^TTv\ge0$ gives exactly the stated original interval.

Any state extending one step restricts on $S$ to a state extending
one step, by functoriality. Hence $\rho(t)$ must be positive
semidefinite. The nonzero eigenvalues of $T$ are $2,-1,-1$,
which give the smaller interval. Conversely, replace $S$ by
$\mathcal D$ and attach the same wires to the same rays. The
resulting pBA $M$ has LEP by the same atomic attachment argument,
and the original events remain distinct in $M$. For each $t$ in
the smaller interval the trace state on $\mathcal D$ with density
$\rho(t)$ agrees with the prescribed wire states at both ends of
every wire. The resulting state on $M$ pulls back through the
reflection. This proves both the image and injectivity assertions.

At $t=-1/16$ the kernel of $\rho(t)$ is the line spanned by
$u_1+u_2+u_3$. Its projection has an entry $1/3$. A projection of
weight zero would have range in this line, so the state is faithful
on $\mathcal D$. All terminal weights are strictly between zero and
one. The formula for the wire weights then gives faithfulness on
$M$ as well.

Finally, put $g=[h_{12}^+]-u_{A_\triangle}/16$. Its evaluation
$t+1/16$ is nonnegative on the smaller interval, so
$g\in\overline{D_f}$. If $g\in D_f$, a finite nonnegative
decomposition of $V(f)g$ would map to such a decomposition in $V_M$,
using the factorization of $A_\triangle\to M$ through $f$. Fix this factorization for both evaluations.
The faithful endpoint state forces every event with positive
coefficient in this last decomposition to be zero. But the state
on the same $M$ at $t=0$ gives $g$ the value $1/16$. This
contradiction proves nonclosedness, and Proposition~\ref{prop:basis}
rules out a finite basis.
\end{proof}

\subsection{Two questions}

Can a single finite algebra lose states at
every round while \emph{each} map $\mathcal F_j\to\mathcal F_{j+1}$
is injective? The rational realization separates the original events
but may identify new terms.

Which finite inputs have a
limiting image admitting a finite semidefinite representation?
For $A^+$ the decisive fact is that the supremum in
\eqref{eq:opening-plane} reduces to two one-variable maximizations.
The half-turn in Proposition~\ref{prop:limitplane} shows why even
here no finite list of rounds suffices.

\paragraph{Exact computations.}
The accompanying programs use Python 3.10 or later and its standard
library. In the directory \texttt{checks}, run
\texttt{python3 verify\_all.py} to check the finite diagrams and
rational witnesses. The option \texttt{--export tables} also writes
the three event tables and four states at $j=8$ to a new directory.
Each block lists global event numbers in local subset-mask order.
The bounds are $0,1$, and the complement of event $i$ has number
$i\mathbin{\mathrm{xor}}1$. The matrix entries in the state tables
use the $u$ basis. For example, \texttt{faithful.py} gives the
trace mixture on $A^+$, with least nonzero weight
$227/2\,621\,440$ at $j=8$. The program \texttt{check\_planes.py}
checks the uniformly positive witnesses and the half-turn for both
$A^-$ and $A^+$ at $j=0,1,2,8,40$. The same suite verifies
the two endpoints on stabilizer rays and the wire attachments
of Proposition~\ref{prop:interval}. The arguments for arbitrary
$j$ use the orbit
calculation and the maps into $Y_n$.

\clearpage
\appendix
\section{Projection maps and a qubit}\label{sec:composition}

We have used the freedom to test a proposed relation in any pBA by
any morphism. That same freedom poses an obstruction to the usual
tensor product of quantum systems. Question~32 of \cite{ab} asks for
a monoidal structure on $\PA$ making the projection functor strong
monoidal. The argument of \cite[\S6.2]{ab} for one particular tensor
product can be made independently of its construction.

\begin{proposition}\label{prop:no-tensor}
No monoidal structure on $\PA$ with all pBA morphisms admits
a strong monoidal functor from finite-dimensional complex Hilbert
spaces and unitaries sending $\CC^d$ to $P(\CC^d)$.
\end{proposition}
\begin{proof}
Put $P_d=P(\CC^d)$. There is a character $\chi:P_2\to\two$.
Choose one member of each complementary pair of rank-one projections
and give it value one. The Boolean algebras of these pairs have
only the bounds in common.

There is no character of $P_4$. For the Kochen--Specker obstruction
\cite{ks} in this dimension, use the Peres--Mermin square
\cite{mermin}, writing $XI=X\otimes I$ and similarly for the
other Pauli matrices.
\[
 \begin{array}{ccc}
 XI&IX&XX\\
 IZ&ZI&ZZ\\
 XZ&ZX&YY
 \end{array}
\]
In each row or column the three observables commute. Their product
is $I$ except in the last column, where it is $-I$. A character
selects one joint spectral cell in each context, so the value of
each sign must agree in its row and its column. Multiplying all six
product equations gives $1=-1$.

Even on this source category a strong monoidal functor would
identify the unit with $P_1\cong\two$.
Bifunctoriality would now give a character
\[
 P_4\ \cong\ P_2\boxtimes P_2
 \ \xrightarrow{\ \chi\boxtimes\chi\ }\ \two\boxtimes\two
 \ \cong\ \two .
\]
The same obstruction applies to any proposed functor on a larger
category that restricts to these spaces and unitaries.
\end{proof}

\subsection{Recovering multiplication}

Fix the spatial tensor product and its two factor embeddings.
How restrictive is it to require a projection map to act on the
first factor while leaving a single qubit untouched?
Write $\mathcal P(M)$ for the projections in a complex von Neumann
algebra $M$, with commutation as compatibility, and $D=M_2(\CC)$.

\begin{theorem}\label{th:qubit}
A pBA morphism $f:\mathcal P(M)\to\mathcal P(N)$ is the restriction
of a unique unital $*$-homomorphism $M\to N$ if and only if there
is a pBA morphism
$h:\mathcal P(M\bar\otimes D)\to\mathcal P(N\bar\otimes D)$
satisfying
\[
 h(p\otimes1)=f(p)\otimes1,\qquad h(1\otimes q)=1\otimes q
 \quad(p\in\mathcal P(M),\ q\in\mathcal P(D)).
\]
\end{theorem}

\begin{proof}
A unital $*$-homomorphism acts entrywise on two-by-two matrices,
giving $h$. Conversely the two prescribed images determine
$h(p\otimes q)=f(p)\otimes q$ by taking meets. The point of the
extra factor is that a symmetrized product of two matrices remembers
the two orders of multiplication in different entries.

Split $M$ by the central projections supporting its abelian summand
and the complementary summand. Their images under $f$ are orthogonal
with sum one. For each central unit $e$ work in the corner with
unit $f(e)$, omitting a zero corner. The required equations hold
in the corner by taking meets with $e\otimes1$. On the abelian
summand $f$ is Boolean. Refining finite partitions gives a
well-defined contractive $*$-homomorphism on simple elements, which
extends by spectral approximation.

On the remaining summand $M\bar\otimes D$ has no type $\mathrm I_2$
direct summand. Indeed such a summand would be supported by a
central projection $z\otimes1$. The equivalent projections
$z\otimes e_{11}$ and $z\otimes e_{22}$ sum to that unit, so
each would have fibre rank one. The first corner, isomorphic to
$zM$, would then be abelian. The projection map $h$ is bounded and
additive on orthogonal pairs. The vector-valued Mackey--Gleason
theorem of Bunce and Wright \cite[Theorem~A]{bw} thus gives a
bounded linear extension $J$ into $N\bar\otimes D$ (with the
corresponding corners understood). On a finite spectral resolution
$J$ preserves adjoints and squares of self-adjoint elements.
Norm approximation and polarization show that it preserves
$xy+yx$ for arbitrary $x,y$.

The span of projections is norm dense in $M$. Hence $J(a\otimes1)$
belongs to $N\otimes1$ and defines a bounded linear map $F$ by
$J(a\otimes1)=F(a)\otimes1$. The formula on elementary projections
then gives $J(a\otimes d)=F(a)\otimes d$ for every $d\in D$.
Take $x=a\otimes e_{12}$ and $y=b\otimes e_{21}$. We have
\[
 xy+yx=ab\otimes e_{11}+ba\otimes e_{22}.
\]
Reading the $11$ entry of $J(xy+yx)=J(x)J(y)+J(y)J(x)$ gives
$F(ab)=F(a)F(b)$. The two homomorphisms take values in orthogonal corners
of $N$. Their sum therefore preserves products and the identity,
even though the corner units need not be central in $N$. Density of the span of projections proves uniqueness.
\end{proof}

If we require preservation of arbitrary orthogonal sums, the
homomorphisms obtained this way are normal by the projection
criterion for normality. With the von Neumann algebras fixed as
part of the data, these restrictions form the largest class of such
morphisms admitting the usual spatial composites and natural factor
inclusions. Necessity follows by tensoring with the identity of $D$.
Conversely normal unital homomorphisms have spatial tensor products,
and their associativity and unit isomorphisms restrict to projections.

\subsection{An orientation test based at one ray}\label{sec:rays}

For type I factors one can detect the order of multiplication
using triples of rays. For rank-one projections $a,b,c$ put
\[
       \tau(a,b)=\operatorname{Tr}(ab),\qquad
       \beta(a,b,c)=\operatorname{Tr}(abc).
\]
Complex conjugation preserves $\tau$ but conjugates $\beta$. We
assume these two functions are supplied in Hilbert space
realizations. A bare pBA need not select an orientation.

Let $H,K$ be nonzero complex Hilbert spaces and let
$f:\mathcal P(B(H))\to\mathcal P(B(K))$ be a pBA morphism
preserving arbitrary orthogonal sums. Put $P_a=f(a)$.

\begin{proposition}\label{prop:ray-test}
Fix a ray $o$ of $H$. Then $f$ is induced by a normal unital
$*$-homomorphism if and only if
\[
 \begin{aligned}
 P_aP_bP_a&=\tau(a,b)P_a &&\text{for all rays }a,b,\\
 P_oP_aP_bP_o&=\beta(o,a,b)P_o
   &&\text{if }\tau(o,a)\tau(o,b)>0 .
 \end{aligned}
\]
These conditions can be tested from the projection order,
orthogonality and the two ray functions.
\end{proposition}
\begin{proof}
The rank-one identities give necessity. For the converse, take inner
products linear in the second variable. Choose a unit vector $u_o$
on $o$. On each ray $a$ with $\tau(o,a)>0$ choose the unit vector
$u_a$ satisfying $\langle u_o,u_a\rangle=\sqrt{\tau(o,a)}$.
Some $P_a$ is nonzero since the images of a complete orthogonal
family of rays sum to $I_K$. The first identity propagates
nonvanishing between nonorthogonal rays, and any two rays have a
ray nonorthogonal to both. Hence $E=P_oK$ is nonzero.

For the chosen rays put $U_a=P_a|_E/\sqrt{\tau(o,a)}$.
The first identity in both orders gives $U_a^*U_a=I_E$ and
$U_aU_a^*=P_a$. The second supplies the missing phase.
\[
 U_a^*U_b=\frac{\beta(o,a,b)}{\sqrt{\tau(o,a)\tau(o,b)}}I_E
                  =\langle u_a,u_b\rangle I_E .
\]
The Gram identity makes $u_a\otimes\xi\mapsto U_a\xi$ well defined
and isometric on a dense span, since a vector orthogonal to $u_o$
is the difference of two vectors having nonzero inner product
with $u_o$. It extends to an isometry
$W:H\otimes E\to K$ with $P_a=W(a\otimes I_E)W^*$ for these rays.

For any omitted ray $r$ let $a$ approach $r$ through the chosen
rays. The square of $P_r-P_a$ is block diagonal for $P_r$ and
$I-P_r$. Its first compression is $(1-\tau(r,a))P_r$, and for
the other we have
\[
 \|(I-P_r)P_a(I-P_r)\|=\|P_a(I-P_r)P_a\|=1-\tau(r,a).
\]
Thus $P_a\to P_r$ in norm. The formula for $P_a$ holds on all
rays. Summing over an orthonormal basis of $H$ gives $WW^*=I_K$,
and summing over a basis of any closed subspace gives the same
formula on its projection. This is the restriction of the normal
homomorphism $x\mapsto W(x\otimes I_E)W^*$.

To read the first condition in ray data, for each ray $t\le P_a$
sum $\tau(t,s)$ over an orthogonal ray basis of $P_b$ and compare
with $\tau(a,b)$. For the second, at $t\le P_o$ sum $\beta(t,s,r)$
over ray bases of $P_a,P_b$ and compare with $\beta(o,a,b)$.
Take the rectangular net of finite subsums. The finite projections
converge strongly, and their norms are at most one, so their products
also converge strongly. These tests give all diagonal matrix elements
of the compressions. Complex polarization recovers the two identities.
\end{proof}

\end{document}